\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{setspace}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\setlist{itemsep=0.25em,topsep=0.35em}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\IPR}{IPR}
\DeclareMathOperator{\HS}{HS}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Repart}{Re}
\DeclareMathOperator{\Impart}{Im}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\GRH}{\mathrm{GRH}}
\newcommand{\cX}{\mathcal X_N^{-}}
\newcommand{\CHI}{C_H^{(I)}}
\newcommand{\Creq}{C_{2,\mathrm{req}}}
\newcommand{\Phit}{\widetilde\Phi}
\title{Fourth Character Moments and Spectral Delocalization\\in a Conditional Framework for the Binary Goldbach Problem}
\author{Chunping Zeng}
\date{December 13, 2026}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!45!black,urlcolor=blue!55!black,bookmarks=true,bookmarksnumbered=true,unicode=true]{hyperref}
\hypersetup{pdftitle={Fourth Character Moments and Spectral Delocalization in a Conditional Framework for the Binary Goldbach Problem},pdfauthor={Chunping Zeng},pdfsubject={Analytic number theory and spectral analysis},pdfkeywords={Goldbach, Dirichlet characters, fourth moment, GRH, inverse participation ratio, spectral stability}}
\begin{document}
\maketitle
\begin{abstract}
We study the fourth character moments, inverse participation ratios, and inverse spectral moments arising in the Li--Liu conditional Goldbach framework and its Gram interface. First, for a fixed smooth weight, we prove exact second- and fourth-order identities for the odd-character projection and establish unconditionally
\[
P(N)=c_\varphi\log N+O_\varphi(\log\log N).
\]
Under the generalized Riemann hypothesis for the relevant moduli, a smoothed explicit formula yields
\[
\max_{\chi\in\cX}|P_\chi|\ll_\varphi\log N,
\qquad \CHI(N)\ll_\varphi\log N .
\]
At short support \(X=N^\alpha\), \(\alpha<1/2\), we prove unconditionally that the normalized fourth moment is \(2+o(1)\), including all additional matchings among powers of the same prime. We then give the exact factorization
\[
M_N\rho_N^{(2)}=A_N\,\CHI(N)\,\kappa_\lambda(N)
\]
and develop new criteria for the two factors not controlled by GRH. The full residual operator and its Riesz vector are identified explicitly in Fourier--Laplace coordinates, and the squared norm of the Riesz vector is shown to converge to an explicit nonzero constant. Eigenbasis delocalization is reformulated through atoms of the arithmetic spectral measure and through eigenfunction nonconcentration on a compact arithmetic frequency window. A direct supremum/\(L^2\) estimate controls \(\|\varepsilon_\mu\|_{L^\infty(J_N)}\) and the arithmetic coefficient integral by \(\mathfrak S_N/|\mu|\), where \(\mathfrak S_N\) is a pointwise residual row-kernel quantity. A supremum-to-average inequality further reduces this row quantity to integrated energy and differentiated-row energy, without proving their uniform smallness. A range restriction removes the zero mode without changing the arithmetic quadratic form, and the minimum collision quantity over all orthonormal eigenbases is computed exactly in every degenerate eigenspace. A cyclic reduction retains all relevant hidden components; forward arithmetic moments reconstruct every spectral atom and give a polynomial certificate for its size. Even arithmetic moments also give direct high-mode coefficient bounds: \(W_N(\mu)\leqslant m_{N,2k}|\mu|^{-2k}\), with \(m_{N,2}\) expressed by an exact residual-kernel energy integral retaining all arithmetic/diagonal/Beta-model cross terms. Most importantly, odd-character orthogonality gives the exact vector identity \(J_{PP}+J_{DD}-2\Repart J_{PD}=\|\mathcal O_N(s)/(1+s)\|_{H_N}^2\), where \(\mathcal O_N\) contains only off-diagonal prime pairs. Hence the diagonal energy cancels algebraically, and \(m_{N,2}\) is exactly the squared Hardy norm of the actual prime-pair discrepancy row minus its Beta-model row; no zero estimate is used for this cancellation. An adjacent-block complementary rearrangement further writes the off-diagonal row as a Goldbach Dirichlet polynomial subtracted from an antisymmetric long-variable row. The latter is orthogonal to the Riesz vector and splits exactly into complementary-prime fluctuations and smooth finite differences, giving a new orthogonal second-energy formula without claiming a uniform norm improvement. For every finite long-variable Gram truncation, the same-prime diagonal is proved unconditionally to be \(O_\varphi((\log N)^4/N)\). Thus a large tail cannot originate in that diagonal: it must come from signed correlations between distinct long variables, while boundary convergence of the truncations remains a separate issue. Moreover, same-residue off-diagonal energies are nonnegative; if they grow while the total energy stays bounded, cross-residue compensation is forced to have normalized correlation tending to \(-1\). A cutoff estimate makes the obstruction quantitative: after arithmetic weights are removed, the same-residue coefficient-scale sum diverges like \(\sum_{j'}j'^{-2x}\), so no absolute-value majorant extends to the infinite tail. Injecting the square-root sparsity of higher prime powers reduces the same-residue energy to genuine prime pairs with uniform error \(O_\varphi((\log N)^3N^{-1/2})\); the prime-supported short kernel has \(\ell^2\)-error \(O_\varphi((\log N)^2N^{-1/2})\) and second moment \(2c_\varphi\log N+O_\varphi(\log\log N)\). Thus prime powers are not the obstruction, but sharp-truncation prime-pair correlation remains unproved. Under GRH, full-character orthogonality proves that the completed same-residue Gram energy is \(O_\varphi((\log N)^4/N)\); consequently the completed cross-residue part equals \(\|\mathsf u_N\|^2+O_\varphi((\log N)^4/N)\) and cannot furnish non-negligible negative compensation. This completed-vector estimate is not asserted for sharp finite truncations. The higher-prime-power row itself has Hardy energy \(O_\varphi((\log N)^6/N)\), so strong convergence of the original and prime-supported truncations is equivalent for every exhaustion. Finally, for every fixed \(A>0\), \(m_{N,2}=O_\varphi((\log N)^A)\) is equivalent to the same bound for the prime-supported nonscalar energy, with an \(O_\varphi((\log N)^{9/2}N^{-1/2})\) exact-formula error; no such improvement is claimed. Every fixed prime-pair block now has a uniform sieve-controlled Hardy-energy envelope, with an additional \(k^{-1}\) saving for its model part. An explicit positive monomial pairing kernel controls every cross-block inner product, with a scale-ratio saving \(r_{k,\ell}^{1+\alpha_N}\) and absolute summability in \(\ell\) for each fixed \(k\), although the full double majorant remains divergent. The \(k=1\) Goldbach-scale block has energy \(O_\varphi(\mathfrak S(N)^2)\), while its model part has the sharp asymptotic \(\mathfrak S(N)^2(C_1(\varphi)+o(1))\) with \(C_1(\varphi)>0\). Hence any \(o(\mathfrak S(N)^2)\) improvement forces asymptotically complete arithmetic--model correlation. A scalar Riesz projection now separates the two mechanisms exactly: the higher-multiplicity tail is orthogonal to \(v_N\), and \(m_{N,2}=m_{N,1}^2/Q_N+\|(I-P_{v_N})\mathsf r_{1,N}+\mathsf q_N\|^2\). Unconditionally \(m_{N,1}=O_\varphi(\mathfrak S(N))=O_\varphi(\log\log N)\), so at every fixed polynomial-logarithmic scale the second-energy problem is equivalent to bounding only the nonscalar vector energy. Thus \(m_{N,2}=o(\mathfrak S(N)^2)\) itself implies \(G(N)=c_\varphi\mathfrak S(N)+o(\mathfrak S(N))\); internal \(k=1\) cancellation is not a weaker preliminary target, while a large \(k=1\) block forces normalized cross-block correlation tending to \(-1\) in \(v_N^\perp\). Positivity of the character correlation also yields \(J_{PP}\leqslant P(N)\|T_{P,N}\|\) and the uniform coarse bound \(m_{N,2}=O_\varphi((\log N)^3)\), without estimating any prime-pair discrepancy. The ratio \(J_{PP}/P(N)\) is identified exactly as the arithmetic spectral mean on the actual Gram eigenbasis, and a bound \(O_\varphi((\log N)^B)\) for this mean implies \(m_{N,2}=O_\varphi((\log N)^{B+1})\) for \(1\leqslant B\leqslant2\). Exact arithmetic orthogonality of the coefficient vector to the flat character direction sharpens the Rayleigh bound to the norm of the corresponding flat-projected Gram compression. The trace of this compression is evaluated exactly as the averaged character-row trace minus the squared Hardy norm of the difference between the complete \(+1\) and \(-1\) residue rows, giving an explicit trace-slack upper bound for \(J_{PP}\). A general support-localized Fourier compression rewrites this trace as a sum of squared differences of completed residue rows over the nonflat classes. More strongly, the exact prime-power support of the arithmetic coefficient vector gives a compression annihilating every unsupported coefficient direction, with rank \(O(N/\log N)\) and an exact supported-residue trace bound for \(J_{PP}\). This logarithmic rank reduction is proved, but no corresponding supported-energy reduction is assumed. The supported trace is then split exactly into a same-character diagonal and an off-diagonal bilinear form indexed by nontrivial even characters. The diagonal is \(O((\log N)\log\log N)\); any larger obstruction must be positive off-diagonal correlation. An \(O((\log N)\log\log N)\) off-diagonal estimate would imply \(m_{N,2}=O_\varphi((\log N)^2\log\log N)\), but this estimate remains unproved. Its supported character coefficients are further decomposed exactly into ordinary prime-power character sums and a Goldbach-overlap correction, whose cardinality is bounded unconditionally by the Selberg sieve and higher-prime-power sparsity. Under \(\GRH(N)\), every nontrivial even supported coefficient is bounded uniformly by \(O_\varphi(N^{1/2}(\log N)^2+N\mathfrak S(N)(\log N)^{-2})\). This is genuine coefficient-wise arithmetic cancellation, but inserting it into the bilinear form coefficient by coefficient still does not improve the supported-trace or second-energy exponents. An exact even-character Plancherel identity instead isolates a mean-square joint correlation criterion: square-root cancellation in the total nonprincipal even-character mean square would imply \(m_{N,2}=O_\varphi(L^{5/2}(\log\log N)^{1/2})\), and a further fixed power-of-logarithm gain would recover \(O_\varphi(L^2\log\log N)\). This mean-square input remains unproved. An exact completed-row Parseval identity further gives \(\mathcal B_{N,*}^2=(M A_N^{\mathrm{odd}})^2(\mathcal D_N-1)\): the uniform \(A_N^{\mathrm{odd}}=O(L^2)\) input and bounded completed-row delocalization yield the first conditional exponent, while the second requires \(\mathcal D_N=1+O(L^{-1})\) by this route. A symmetric Hardy-truncation argument then separates equal and unequal Dirichlet coordinates in the joint form. The equal-coordinate series is bounded unconditionally by \(O((\log N)\log\log N)\), using the uniform Selberg sieve for prime pairs \(q,jN\pm q\), the averaged singular series, and higher-prime-power sparsity. Consequently, both the supported trace and its off-diagonal character part are equal to one signed unequal-coordinate limit up to \(O((\log N)\log\log N)\); this limit, rather than the equal-coordinate term or any negative same-character contribution, is the remaining obstruction. We also identify the supported high Gram spectrum with an explicit residue-pairing kernel. Its second spectral moment splits into a nonnegative same-pair sector and a signed unequal-pair quadruple remainder. Positivity of every two-by-two monomial pairing kernel bounds the entire same-pair sector, including its off-diagonal terms, by the square of the equal-coordinate diagonal; every larger high Gram peak therefore forces a corresponding positive unequal-pair contribution. Nevertheless, an alternating-sign positive-Gram saturation example respects both normalized coordinate fourth-order coherence \(1\) and this flat orthogonality, while retaining the largest compressed eigenvalue. Hence neither fourth-order coordinate data nor flat projection alone can improve the \(L^3\) envelope; the missing input is control of the actual high Gram spectrum or signed cancellation after square completion. One-step Hardy representatives also turn the character cross terms into explicit zero--diagonal and zero--model pairings, with approximation error \(O_\varphi(N^{-1/2}(\log N)^5)\), and identify \(J_{PP}\) with a normalized Gram quadratic form. A paired-Hadamard residue calculation evaluates the diagonal pairing exactly as a smooth boundary term plus an absolutely convergent two-zero kernel, and separates its diagonal and off-diagonal zero correlations. A zero-free-region approximation then reduces the two-zero part, with error \(O_\varphi((\log N)^{-1})\), to an explicit smooth form truncated at heights \(\log N\) and \((\log N)^4\). Its equal-ordinate terms have no oscillation, while distinct ordinates carry the phase \(\exp(i(\log N)(\lambda_\chi-\gamma_\chi))\). The smooth main sum then factors exactly into two one-zero sums, so the reduction itself requires no zero-pair correlation hypothesis. The second one-zero sum has an exact arithmetic dual whose odd-character average is a signed prime form supported on \(n\equiv\pm m\pmod N\), together with explicit pole and left-contour corrections and a controlled truncation error. Consequently, the complete smooth double-zero main term is a congruence-form contribution minus a pole average, up to \(O_\varphi((\log N)^{-2})\). Moreover, averaging the outer one-zero factor in \(\ell^2\) over characters improves the uniform envelope for the entire double-zero correlation to \(J_{PD}^{\mathrm{zz}}=O_\varphi((\log N)^{5/2})\). A unified Hardy--Cauchy--Schwarz argument then controls the complete prime--diagonal pairing by \(J_{PD}=O_\varphi((\log N)^{5/2})\) and the zero--model pairing by \(J_{PK}=O_\varphi(\mathfrak S(N)(\log N)^2)\). The complete secondary inner zero sum is evaluated as \(-Z_\chi^{\mathrm H}(-1)\), leaving only a single-zero contribution. Euler inversion also gives the exact real-kernel formula \(b_k(s)=O_s(k^{-3/2})\) for the Beta coefficients; consequently the full \(k\)-series, including its generally nonzero \(k\geqslant2\) tail, converges absolutely on the Hardy boundaries and can be inserted termwise into the model pairing. Non-stationary phase and a uniform singular-series mean estimate further give \(J_{KK}\ll_\varphi(\log N)(\log\log N)^2\). In addition, \(J_{DD}\) is reduced to an explicit Mellin energy integral with error \(O_\varphi((\log N)^{-2})\), and \(J_{DK}\ll_\varphi(\log N)(\log\log N)\); consequently the complete diagonal--model contribution is explicit apart from \(O_\varphi(\mathfrak S(N)^2\log N)\). These zero-coordinate calculations complement the more direct prime-pair discrepancy identity, but their remaining bilinear estimates are not required for the algebraic diagonal cancellation itself. We also obtain a boundary-resolvent formula for the collision quantity, exact resolvent integrals for inverse spectral moments, and a low-spectral-mass/kernel splitting estimate, which replaces individual lower bounds for all small eigenvalues by a single aggregate resolvent estimate. A quantitative atomless-scaling criterion bounds the largest spectral atom by the L\'evy discrepancy and the interval modulus of the limiting arithmetic spectral measure. At the natural Hilbert--Schmidt scale, however, the scaled second moment is \(O_\varphi((\log N)^{-1})\), so every weak limit is \(\delta_0\) and the atomless hypothesis cannot hold; a nondegenerate scale must carry a positive proportion of the arithmetic second energy. Conversely, a rank-one test using the same Riesz vector saturates the general window and Hilbert--Schmidt estimates while having collision quantity \(1\), even when its operator norm tends to zero; residual-specific arithmetic input is therefore indispensable. The basis-rotation factor splits into Fourier and Gram-eigenbasis stages and is stable under perturbations measured in the \(2\to4\) operator norm. Direct Gram-energy bounds control the second-stage matrix elements through \(y^*G_N^{2k}y\), separately from low-eigenvalue mass. The inverse-spectrum factor is expressed as an \(\ell^1/\ell^2\) ratio of a reweighted coefficient distribution; we prove bulk--tail and relative-spectrum stability estimates. A separate supremum-norm criterion controls the largest eigenbasis coefficient directly. For the exponential convolution kernel on an interval, we also give the exact Robin--Sturm--Liouville diagonalization, prove that the inverse spectral moment constant tends to \(25/9\), and establish rank-two translation identities and finite-rank truncation bounds. Model spectra are not identified with the spectrum of the full arithmetic operator, and low-rank perturbation alone is not treated as eigenvector delocalization. The paper therefore provides a conditional reduction and rigorously proved components, not a proof of the binary Goldbach conjecture from GRH alone.
\end{abstract}
\tableofcontents
\section{Introduction and main results}
The preprint of Li and Liu represents a smoothed Goldbach discrepancy as a quadratic form of a compact self-adjoint Hilbert--Schmidt operator. In that framework, the generalized Riemann hypothesis is used to construct an arithmetic residual operator, while an operator-norm bound requires additional spectral input \cite{LiLiu2026}. Zeng's reduction subsequently expresses the positivity conclusion as an inverse-participation threshold for a Riesz vector in the operator eigenbasis and supplies a finite-dimensional Gram interface \cite{ZengA4}. We use these inputs without implicitly including any additional spectral hypothesis in \(\GRH\).

Our results have six layers. First, Section \ref{sec:projection} fixes the second-moment normalization, and Section \ref{sec:fourth} writes the fourth moment as the multiplicative convolution energy of an antisymmetrized vector. Second, under \(\GRH(N)\), the smoothed explicit formula and arbitrary-order Mellin decay give \(\CHI(N)\ll_\varphi\log N\), without zero-spacing assumptions, fourth-order zero correlations, or a Hardy--Littlewood prime-pair asymptotic. Third, we prove two independent model theorems: the short-support fourth-moment theorem \ref{thm:short}, and the exact spectral and moment theorems \ref{thm:SL} and \ref{thm:moment} for an exponential kernel. Fourth, Theorem \ref{thm:factor} factorizes the Goldbach coherence threshold into arithmetic, basis-rotation, and inverse-spectrum factors. Fifth, Section \ref{sec:operator-id} identifies the full residual operator and its Riesz vector in explicit Fourier--Laplace coordinates and proves the fixed nonzero limit of the vector normalization. It expresses eigenbasis weights through an arithmetic scalar resolvent, reconstructs every spectral atom from forward moments on the canonical cyclic subspace, and gives polynomial and resolvent criteria for the full collision quantity. Fixed even moments yield high-mode bounds \(W_N(\mu)\leqslant m_{N,2k}|\mu|^{-2k}\); in particular, \(m_{N,2}\) has an exact residual-kernel formula that preserves all cross-term cancellation. Theorem \ref{thm:arithmetic-diagonal-cancellation} then cancels the diagonal term before any zero expansion: \(J_{PP}+J_{DD}-2\Repart J_{PD}\) is exactly the squared Hardy norm of an off-diagonal prime-pair row, and \(m_{N,2}\) is the squared norm of its discrepancy from the Beta model. This is an exact identity, not a uniform prime-pair asymptotic. Theorem \ref{thm:adjacent-complement} then pairs the \(j\)-th difference family with the \((j+1)\)-st sum family. It isolates an antisymmetric short-variable kernel, separates complementary-long-variable fluctuations from smooth finite differences, and proves that the resulting long-variable row is orthogonal to \(v_N\). The associated orthogonal energy formula identifies precisely where signed cross-block cancellation must occur, but does not assert a uniform norm improvement. Proposition \ref{prop:long-diagonal} then evaluates every finite same-long-variable Gram diagonal unconditionally: it is \(O_\varphi(L^4/N)\), so no positive \(O(1)\) main term arises from arithmetic-progression diagonal counts. Large energy can therefore come only from signed distinct-long-variable correlations, with Hardy-boundary convergence of the truncations still requiring a separate argument. Corollary \ref{cor:cross-residue-cancellation} further shows that same-residue off-diagonal energy is nonnegative: if it grows under a bounded total-energy hypothesis, cross-residue compensation must have normalized correlation tending to \(-1\). Proposition \ref{prop:residue-cutoff} gives the corresponding finite-\(J\) estimate and proves that its arithmetic-free coefficient majorant diverges as \(J\to\infty\), through the critical scale \(\sum_{j'}j'^{-2x}\). Proposition \ref{prop:prime-supported-residue} then injects the actual prime support: square-root sparsity of higher prime powers reduces the same-residue energy to genuine prime pairs with uniform error \(O_\varphi(L^3N^{-1/2})\), and the forced \(-1\) cross-residue correlation persists for this prime-supported energy. Corollary \ref{cor:prime-short-normalization} also removes higher prime powers from the short kernel with \(\ell^2\)-error \(O_\varphi(L^2N^{-1/2})\), while the prime number theorem and the Selberg sieve give its second-moment normalization \(2c_\varphi L+O_\varphi(\log\log N)\). Thus prime powers are quantitatively negligible. Lemma \ref{lem:full-character-residue} then orthogonalizes the completed residue vectors over the full character group, and Theorem \ref{thm:completed-same-residue} proves that the completed same-residue Gram energy is \(O_\varphi(L^4/N)\). The completed cross-residue part therefore equals \(\|\mathsf u_N\|^2+O_\varphi(L^4/N)\) and is bounded below by \(-O_\varphi(L^4/N)\): non-negligible negative completed compensation is excluded. Sharp finite truncations are deliberately not covered by this completed-vector estimate. Theorem \ref{thm:prime-hardy-truncation} also controls the entire higher-prime-power row by \(O_\varphi(L^6/N)\) in squared Hardy norm and proves that original and prime-supported sharp truncations have the same strong-convergence problem for every exhaustion. Corollary \ref{cor:prime-fixed-log-scales} reduces every fixed logarithmic scale \(m_{N,2}=O_\varphi(L^A)\), \(A>0\), exactly to the corresponding prime-supported nonscalar-energy bound, with error \(O_\varphi(L^{9/2}N^{-1/2})\) in the exact energy formula. The sharp-truncation correlation, strong Hardy convergence, and improved energy itself remain open. Proposition \ref{prop:k1-block-energy} gives a uniform energy envelope for every fixed \(k\), with an additional \(k^{-1}\) saving in the model component, and in particular bounds the \(k=1\) Goldbach-scale block by \(O_\varphi(\mathfrak S(N)^2)\). Theorem \ref{thm:cross-block-kernel} evaluates every cross-block pairing by an explicit positive monomial kernel and proves the additional scale-ratio factor \(r_{k,\ell}^{1+\alpha_N}\); for each fixed \(k\), the cross terms are absolutely summable in \(\ell\). The double majorant is nevertheless divergent, so the remaining obstruction is precisely the accumulated signed cross-correlation rather than a lack of pairwise control. Proposition \ref{prop:k1-forced-cancellation} evaluates the model part sharply as \(\mathfrak S(N)^2(C_1(\varphi)+o(1))\), \(C_1(\varphi)>0\), and proves that any further \(o(\mathfrak S(N)^2)\) improvement requires asymptotically complete arithmetic--model correlation. Theorem \ref{thm:scalar-block-projection} then proves that the tail is orthogonal to \(v_N\) and gives the exact decomposition \(m_{N,2}=m_{N,1}^2/Q_N+\|(I-P_{v_N})\mathsf r_{1,N}+\mathsf q_N\|^2\). Corollary \ref{cor:scalar-polynomial-reduction} adds the unconditional scalar bound \(m_{N,1}=O_\varphi(\mathfrak S(N))=O_\varphi(\log\log N)\) and proves that, for every fixed \(A>0\), the estimate \(m_{N,2}=O((\log N)^A)\) is equivalent to the corresponding bound for the nonscalar vector energy alone. Consequently, small total energy implies the scalar weighted Goldbach asymptotic; internal \(k=1\) model cancellation is therefore not a weaker preliminary goal, whereas any large \(k=1\) block must be cancelled by correlation tending to \(-1\) in \(v_N^\perp\). Proposition \ref{prop:coarse-second-energy} also gives \(J_{PP}\leqslant P(N)\|T_{P,N}\|\) and \(m_{N,2}=O_\varphi((\log N)^3)\) under \(\GRH(N)\), independently of the unresolved discrepancy tail. Proposition \ref{prop:P-spectral-mean} expresses \(J_{PP}/P(N)\) as the arithmetic spectral mean in the actual Gram eigenbasis and transfers every \(O_\varphi(L^B)\) bound for that mean to \(m_{N,2}=O_\varphi(L^{B+1})\) when \(1\leqslant B\leqslant2\). Lemma \ref{lem:flat-character-orthogonality} proves exact orthogonality to the flat character direction, yielding the sharper flat-projected Gram bound \eqref{eq:flat-projected-JPP}. Proposition \ref{prop:flat-trace-slack} evaluates the compressed trace exactly as an averaged character-row trace minus the squared norm of the difference between the complete \(+1\) and \(-1\) residue rows, and gives the explicit bound \eqref{eq:flat-trace-JPP}. Proposition \ref{prop:support-localized-Gram} develops this into a general support-localized compression and proves the exact nonflat-residue form \eqref{eq:flat-trace-nonflat-residues}. Theorem \ref{thm:prime-support-compression} then uses the actual support of \(u_r\): the arithmetic vector is annihilated by every coefficient direction outside its prime-power support, the compressed rank is \(O(N/L)\), and \(J_{PP}\) is bounded by the corresponding exact supported-residue trace. The rank reduction does not itself prove a smaller trace or operator norm. Theorem \ref{thm:prime-trace-diagonal-split} separates the same-character diagonal from off-diagonal correlations. The diagonal is only \(O(L\log\log N)\), while the remainder is an explicit bilinear form whose coefficients are prime-support sums of nontrivial even characters. An \(O(L\log\log N)\) bound for this remainder would give \(m_{N,2}=O_\varphi(L^2\log\log N)\); no such bound is currently asserted. Proposition \ref{prop:prime-character-Goldbach-overlap} writes every supported character coefficient as twice an ordinary prime-power character sum minus a Goldbach-overlap sum, and bounds the overlap cardinality unconditionally by \(O_\varphi(N\mathfrak S(N)L^{-2}+N^{1/2}L)\). Corollary \ref{cor:GRH-supported-character-coefficient} adds the uniform GRH bound \(O_\varphi(N^{1/2}L^2+N\mathfrak S(N)L^{-2})\) for every nontrivial even supported coefficient. This is a new arithmetic input for each coefficient, but taking absolute values coefficient by coefficient still loses the Hardy--Gram character average and gives no improvement of \(m_{N,2}=O_\varphi(L^3)\). Proposition \ref{prop:even-mean-square-improvement} gives the exact even-character Plancherel identity and a joint mean-square alternative: the case \(A=2\) of its hypothesis would yield \(m_{N,2}=O_\varphi(L^{5/2}(\log\log N)^{1/2})\), while \(A=3/2\) would yield \(O_\varphi(L^2\log\log N)\). The required total mean-square gain remains unproved. Proposition \ref{prop:completed-row-fourth-duality} makes this gain exact through \(\mathcal B_{N,*}^2=(M A_N^{\mathrm{odd}})^2(\mathcal D_N-1)\), where \(\mathcal D_N\) is the normalized inverse participation ratio of the completed residue-row energies. Thus the uniform \(A_N^{\mathrm{odd}}=O(L^2)\) input and \(\mathcal D_N=O_\varphi(1)\) would give \(A=2\); reaching \(A=3/2\) by this route requires \(\mathcal D_N=1+O_\varphi(L^{-1})\). Neither delocalization statement is proved. Theorem \ref{thm:equal-coordinate-sieve-closure} then treats the joint form itself. GRH gives strong Hardy convergence of symmetric odd-character Dirichlet truncations, while the equal-coordinate series is bounded unconditionally by \(O(L\log\log N)\) through the uniform Selberg sieve and higher-prime-power sparsity. Hence \(\operatorname{tr}G_{N,\Lambda}\) and \(R_{N,\Lambda}\) both equal the signed unequal-coordinate limit \(X_{N,\Lambda}^{\neq}\) up to \(O(L\log\log N)\). The remaining problem is therefore exactly an \(O(L\log\log N)\) estimate for that limit; no absolute convergence of its double series is assumed. Theorem \ref{thm:high-Gram-residue-fourth} further writes the supported Gram spectrum in the explicit residue-pairing basis and splits its second spectral moment into a same-pair sector and a signed unequal-pair quadruple remainder. Two-by-two positivity of the monomial pairing kernel bounds the whole same-pair sector by an equal-coordinate square. This gives direct arithmetic control on both high-eigenvalue counts and high Gram peaks, together with the exact residue-kernel Rayleigh quotient for \(J_{PP}\). Proposition \ref{prop:P-Rayleigh-saturation} shows that normalized coordinate fourth-order coherence \(1\), even together with the same flat orthogonality, is still compatible with saturation at the largest compressed Gram eigenvalue. Thus coordinate fourth-order estimates and flat projection alone cannot lower the present \(L^3\) bound. One-step Hardy representatives also give explicit zero--diagonal and zero--model pairings with error \(O_\varphi(N^{-1/2}(\log N)^5)\), and identify the character energy as \(J_{PP}=\mathsf p_N^*G_N\mathsf p_N/M\). The paired Hadamard expansion then yields an exact smooth-plus-two-zero decomposition of the diagonal pairing, with an explicitly computed quadratic-decay kernel and an exact diagonal/off-diagonal split. Theorem \ref{thm:smooth-double-zero} replaces the diagonal Dirichlet polynomial by its prime-number-theorem main term and reduces the two-zero part to a smooth truncated zero-spacing form with error \(O_\varphi((\log N)^{-1})\). Equal ordinates carry no oscillation, distinct ordinates carry \(\exp(i(\log N)(\lambda_\chi-\gamma_\chi))\), and the full secondary inner zero sum is exactly \(-Z_\chi^{\mathrm H}(-1)\). Proposition \ref{prop:smooth-zero-factorization} factors the smooth main sum into two one-zero sums and rewrites its outer factor through \(P_\chi\), so no zero-pair correlation hypothesis is needed for the reduction itself. Proposition \ref{prop:B-arithmetic-dual} gives the second one-zero sum an exact arithmetic dual and identifies the signed congruence conditions \(n\equiv\pm m\pmod N\) (equivalently \(m^{-1}n\equiv\pm1\pmod N\)), while retaining all pole, contour, and truncation terms. Corollary \ref{cor:smooth-main-arithmetic} then writes the complete smooth double-zero main term as a congruence form minus a pole average, up to \(O_\varphi(L^{-2})\). Proposition \ref{prop:JPDzz-improved} additionally proves \(J_{PD}^{\mathrm{zz}}=O_\varphi(L^{5/2})\) by using the character-averaged \(\ell^2\)-norm of the outer one-zero factor. Proposition \ref{prop:cross-energy-character-average} unifies and extends this input to \(J_{PD}=O_\varphi(L^{5/2})\) and \(J_{PK}=O_\varphi(\mathfrak S(N)L^2)\); sharper congruence, pole, and cancellation estimates remain open. For the model component, Euler inversion proves \(b_k(s)=O_s(k^{-3/2})\) through an exact real-kernel formula, so the entire higher-row Beta tail converges absolutely on the Hardy boundaries and enters the pairing term by term. Non-stationary phase upgrades this to the uniform model-row energy bound \(J_{KK}\ll_\varphi(\log N)(\log\log N)^2\). Proposition \ref{prop:diagonal-model-energy} further reduces \(J_{DD}\) to an explicit Mellin energy, proves \(J_{DK}\ll_\varphi\mathfrak S(N)\log N\), and hence removes an independent diagonal--model oscillatory problem from \(m_{N,2}\). A zero-free range reduction preserves the arithmetic quadratic form, while an exact optimization over orthonormal eigenbases resolves all degenerate-eigenspace contributions. A low-spectral-mass/kernel splitting theorem controls the basis-independent envelope without requiring a separate lower bound for every small eigenvalue. A supremum-window theorem directly bounds \(\|\varepsilon_\mu\|_{L^\infty(J_N)}\) and the arithmetic coefficient integral by a residual row-kernel quantity divided by \(|\mu|\); a supremum-to-average inequality expresses the remaining pointwise quantity through integrated row and differentiated-row energies. The scaled arithmetic spectral measures have a quantitative atomless-limit criterion, but at the Hilbert--Schmidt scale their second moments tend to zero and force the unique weak limit \(\delta_0\), so that particular atomless route is vacuous. A rank-one test separately proves that small operator norm and the general window estimates cannot suffice without residual-specific arithmetic information. Sixth, Section \ref{sec:beyond} develops new quantitative tools for the latter two factors: a two-stage rotation identity, direct Gram-energy matrix-element bounds using \(y^*G_N^{2k}y\), rotation stability in the \(2\to4\) norm, an exact reweighted \(\ell^1/\ell^2\) formula for \(\kappa_\lambda\), bulk--tail and relative-spectrum stability bounds, and a supremum-norm route to the coherence threshold.

Throughout, \(N\) is even. The symbols \(\varphi(x)\) and \(\varphi(N)\) denote respectively a smooth weight and Euler's totient; the meaning will be clear from the context. Put
\[
M=M_N=\frac{\varphi(N)}2,\qquad L=\log N,
\]
and let \(\cX\) be the set of odd Dirichlet characters modulo \(N\), extended by zero at nonunits. For a nonzero vector \(x\in\mathbb C^d\), define
\[
\IPR(x):=\frac{\|x\|_4^4}{\|x\|_2^4}
=\frac{\sum_j|x_j|^4}{(\sum_j|x_j|^2)^2},
\qquad d^{-1}\leqslant \IPR(x)\leqslant1 .
\]
An implicit constant subscripted by \(\varphi\) may depend only on the fixed weight and finitely many of its derivatives.

\section{Odd-character projection and the second moment}\label{sec:projection}
\subsection{The finite projection}
Fix a nonnegative, nonzero \(\varphi\in C_c^\infty(0,1)\), and write
\[
c_\varphi=\int_0^1\varphi(x)^2\,\dd x>0,\qquad
\Phi(x)=\sqrt x\,\varphi(x),\qquad
\Phit(s)=\int_0^\infty\Phi(x)x^{s-1}\,\dd x .
\]
Define
\[
a_n=\frac{\Lambda(n)\varphi(n/N)}{\sqrt N}\mathbf 1_{(n,N)=1},
\qquad
P_\chi=\sum_{n\geqslant1}a_n\chi(n)
=\frac1{\sqrt N}\sum_{n\geqslant1}\Lambda(n)\chi(n)\varphi(n/N).
\]
Also define the diagonal term, the Goldbach cross term, and their difference by
\begin{align}
D(N)&=\frac1N\sum_{(n,N)=1}\Lambda(n)^2\varphi(n/N)^2,\\
G(N)&=\frac1N\sum_{\substack{n+m=N\\(n,N)=1}}\Lambda(n)\Lambda(m)
       \varphi(n/N)\varphi(m/N),\\
P(N)&=D(N)-G(N).
\end{align}
Since \(0<n,m<N\) on the support of the weight, \(n\equiv m\pmod N\) is equivalent to \(n=m\), while \(n\equiv-m\pmod N\) is equivalent to \(n+m=N\).

\begin{lemma}[Odd-character orthogonality]\label{lem:odd-orth}
For any integers \(n,m\) coprime to \(N\),
\[
\sum_{\chi\in\cX}\chi(n)\overline{\chi(m)}
=M\left(\mathbf 1_{n\equiv m\pmod N}
-\mathbf 1_{n\equiv-m\pmod N}\right).
\]
\end{lemma}
\begin{proof}
There are \(2M\) characters modulo \(N\), equally divided between even and odd characters. Insert \(\mathbf 1_{\chi\ \mathrm{odd}}=(1-\chi(-1))/2\) and apply orthogonality for the full character group.
\end{proof}

\begin{proposition}[Exact second moment]\label{prop:second}
For every even \(N>2\),
\[
\sum_{\chi\in\cX}|P_\chi|^2=M P(N),\qquad
\frac1M\sum_{\chi\in\cX}|P_\chi|^2=P(N).
\]
\end{proposition}
\begin{proof}
Expand \(|P_\chi|^2\) and apply Lemma \ref{lem:odd-orth}. The support of the weight turns the two congruences into \(n=m\) and \(n+m=N\), whose contributions are exactly \(D(N)\) and \(G(N)\).
\end{proof}

\subsection{An unconditional asymptotic for the second moment}
We normalize the Goldbach singular series by
\[
\mathfrak S(N)=2C_2\prod_{\substack{p\mid N\\p>2}}
\frac{p-1}{p-2},\qquad
C_2=\prod_{p>2}\left(1-\frac1{(p-1)^2}\right).
\]
For even \(N\), \(1\ll\mathfrak S(N)\ll\log\log N\). The proof below uses only the prime number theorem and the Selberg upper-bound sieve, not any lower bound for prime pairs.

\begin{theorem}[Second-moment asymptotic]\label{thm:P-asymptotic}
For a fixed weight \(\varphi\) as above, as \(N\to\infty\) through even integers,
\[
D(N)=c_\varphi\log N+O_\varphi(1),
\]
and
\[
\boxed{\quad P(N)=c_\varphi\log N+O_\varphi(\log\log N).\quad}
\]
In particular, \(P(N)\asymp_\varphi c_\varphi\log N\) for all sufficiently large \(N\).
\end{theorem}
\begin{proof}
Partial summation for the prime number theorem gives the scale \(\sum_{n\leqslant x}\Lambda(n)^2=x\log x+O(x)\); more precisely, the classical prime number theorem and partial summation yield
\[
\frac1N\sum_{n\geqslant1}\Lambda(n)^2\varphi(n/N)^2
=c_\varphi\log N+O_\varphi(1).
\]
Higher prime powers contribute \(O_\varphi(N^{-1/2}(\log N)^2)\), and deleting terms with \((n,N)>1\) also changes only a lower-order quantity. This proves the first formula.

On the other hand, the Selberg upper-bound sieve gives, for even \(N\),
\[
\sum_{n+m=N}\Lambda(n)\Lambda(m)\ll N\mathfrak S(N),
\]
see \cite{MontgomeryVaughan1973,IwaniecKowalski2004}. After normalizing the fixed weight so that \(0\leqslant\varphi\leqslant1\), we obtain
\[
0\leqslant G(N)\ll_\varphi\mathfrak S(N)\ll_\varphi\log\log N.
\]
The conclusion follows from \(P(N)=D(N)-G(N)\).
\end{proof}

\begin{remark}
Only a nonnegative upper bound for \(G(N)\) is needed. The proof does not assume \(G(N)\sim c_\varphi\mathfrak S(N)\), and therefore does not use the desired Goldbach main term as an input.
\end{remark}
\section{The fourth-order convolution identity and GRH bounds}\label{sec:fourth}
\subsection{Antisymmetrization and multiplicative convolution}
Let \(H=(\mathbb Z/N\mathbb Z)^\times\). Regard \(a_n\) as a real function on \(H\), and define its antisymmetrization by
\[
u_r=a_r-a_{-r}\qquad(r\in H),
\]
where \(a_{-r}\) is the coefficient at \(N-r\). Then \(u_{-r}=-u_r\), and the proof of Proposition \ref{prop:second} gives
\[
P_\chi=\frac12\sum_{r\in H}u_r\chi(r)
\quad(\chi\in\cX),\qquad
\|u\|_2^2=2P(N).
\]
Define multiplicative convolution on \(H\) by
\[
(u*u)(r)=\sum_{\substack{a,c\in H\\ac\equiv r\pmod N}}u_au_c .
\]
The substitution \(a\mapsto-a\) shows that \((u*u)(-r)=-(u*u)(r)\).

Define the arithmetic fourth-order coherence by
\[
\CHI(N):=M\IPR((P_\chi)_{\chi\in\cX})
=\frac{M\sum_{\chi\in\cX}|P_\chi|^4}
{(\sum_{\chi\in\cX}|P_\chi|^2)^2}
=\frac{\sum_{\chi\in\cX}|P_\chi|^4}{M P(N)^2}.
\]
We also introduce the signed fourth-order energies
\[
E^\pm=\sum_{a,b,c,d\in H}u_au_bu_cu_d\,
\mathbf 1_{ab\equiv\pm cd\pmod N}.
\]

\begin{theorem}[Exact fourth-order identities]\label{thm:four-identities}
With the notation above,
\begin{align}
E^+&=\|u*u\|_2^2,&E^-&=-\|u*u\|_2^2,\label{eq:Epm}\\
\sum_{\chi\in\cX}|P_\chi|^4
&=\frac{M}{16}(E^+-E^-)
 =\frac{M}{8}\|u*u\|_2^2,\label{eq:four-conv}
\end{align}
and consequently
\[
\boxed{\quad \CHI(N)=\frac{E^+-E^-}{16P(N)^2}
=\frac{\|u*u\|_2^2}{8P(N)^2}.\quad}
\]
Moreover,
\begin{equation}\label{eq:four-pointwise}
\CHI(N)\leqslant\frac{\max_{\chi\in\cX}|P_\chi|^2}{P(N)}.
\end{equation}
\end{theorem}
\begin{proof}
By the definition of convolution,
\[
\|u*u\|_2^2
=\sum_{a,b,c,d\in H}u_au_bu_cu_d\,\mathbf 1_{ab\equiv cd\pmod N}
=E^+.
\]
Since \(u*u\) is odd,
\[
E^-=\sum_{r\in H}(u*u)(r)(u*u)(-r)=-\|u*u\|_2^2,
\]
which proves \eqref{eq:Epm}. Next expand
\[
|P_\chi|^4=\frac1{16}\sum_{a,b,c,d}u_au_bu_cu_d\,
\chi(ab)\overline{\chi(cd)}
\]
and use Lemma \ref{lem:odd-orth} to obtain \eqref{eq:four-conv}. Finally,
\[
\sum_\chi|P_\chi|^4
\leqslant\bigl(\max_\chi|P_\chi|^2\bigr)\sum_\chi|P_\chi|^2
=\bigl(\max_\chi|P_\chi|^2\bigr)M P(N),
\]
and division by \(M P(N)^2\) gives \eqref{eq:four-pointwise}.
\end{proof}

If
\[
\Delta(N)=\|u*u\|_2^2-4\|u\|_2^4,
\]
then \(\|u\|_2^2=2P(N)\) immediately gives
\[
\CHI(N)=2+\frac{\Delta(N)}{8P(N)^2}.
\]
This separates diagonal pairings from genuine noncongruent cancellation; it assumes neither Gaussian nor random-matrix behavior.

\subsection{The smoothed explicit formula}
Here \(\GRH(N)\) means that every primitive Dirichlet \(L\)-function whose conductor divides \(N\) has all its nontrivial zeros on \(\Repart s=1/2\). For the primitive character \(\chi^*\) inducing \(\chi\), write its nontrivial zeros as \(1/2+i\gamma_\chi\), counted with multiplicity.

\begin{lemma}[Zero expansion of a smoothed character polynomial]\label{lem:smooth-explicit}
Fix \(\varphi\in C_c^\infty(0,1)\) and assume \(\GRH(N)\). For every \(\chi\in\cX\),
\[
P_\chi=-\sum_{\gamma_\chi}N^{i\gamma_\chi}\Phit(i\gamma_\chi)
+O_\varphi\!\left(N^{-1/2}(\log N)^2\right),
\]
and the zero sum is absolutely convergent.
\end{lemma}
\begin{proof}
For \(\Repart s>1/2\),
\[
-\frac{L'}{L}\left(\frac12+s,\chi^*\right)
=\sum_{n\geqslant1}\Lambda(n)\chi^*(n)n^{-1/2-s}.
\]
Mellin inversion and movement to a fixed line \(0<\sigma<1/2\) give
\[
P_{\chi^*}=-\frac1{2\pi i}\int_{(\sigma)}
N^s\Phit(s)\frac{L'}{L}\left(\frac12+s,\chi^*\right)\dd s .
\]
Move the contour to \(\Repart s=-3/4\). Under \(\GRH(N)\), the crossed nontrivial zeros give simple poles at \(s=i\gamma_\chi\), whose residues produce the displayed zero sum. For odd \(\chi^*\), no trivial zero is crossed on this path. The integral on the new line is controlled by compact support and the factor \(N^{-3/4}\).

Since \(\Phi\in C_c^\infty(0,\infty)\), integration by parts gives, for every fixed \(r\geqslant1\),
\[
\Phit(s)\ll_{\Phi,r}(1+|s|)^{-r}
\]
in vertical strips. Hence the shifted integral and the residue series converge absolutely, justifying the exchange of summation and integration. Standard logarithmic estimates for Dirichlet \(L\)-functions on a fixed vertical line bound the shifted integral by \(O_\varphi(N^{-3/4}\log N)\).

An imprimitive character differs from its primitive inducing character only through Euler factors at primes dividing \(N\). We may compare the finite sums directly: only terms with \(p\mid N\) and \(p^k\leqslant N\) occur, and their total contribution is
\[
\ll_\varphi N^{-1/2}\log N\,\omega(N)
\ll_\varphi N^{-1/2}(\log N)^2,
\]
where \(\omega(N)\) is the number of distinct prime factors of \(N\). If one instead moves the contour for the imprimitive \(L\)-function, the logarithmic derivatives of the additional Euler factors have poles on \(\Repart s=-1/2\); their residues represent this same correction. They must not be conflated with nontrivial zeros or with trivial zeros of an odd character. Combining the estimates proves the lemma.
\end{proof}

\begin{lemma}[Weighted zero sum]\label{lem:zero-sum}
Assume \(\GRH(N)\), and put
\[
I_1(\Phi)=\int_{\mathbb R}|\Phit(it)|\,\dd t,
\qquad
I_2(\Phi)=\int_{\mathbb R}|\Phit(it)|\log(|t|+2)\,\dd t .
\]
There is an absolute constant \(C_0\) such that, for every \(\chi\in\cX\),
\[
\sum_{\gamma_\chi}|\Phit(i\gamma_\chi)|
\leqslant C_0\left(I_1(\Phi)\log N+I_2(\Phi)\right).
\]
\end{lemma}
\begin{proof}
The standard zero count for Dirichlet \(L\)-functions gives
\[
\#\{\rho:T\leqslant\Im\rho<T+1\}
\ll\log\bigl(d_\chi(|T|+2)\bigr)
\leqslant\log\bigl(N(|T|+2)\bigr),
\]
where \(d_\chi\mid N\) is the primitive conductor; see \cite{Davenport2000,IwaniecKowalski2004}. Partition \(\gamma_\chi\) into unit intervals and perform a Stieltjes partial summation against a smooth majorant of \(|\Phit(it)|\), separately on the negative and positive half-lines. Finiteness of \(I_1,I_2\) follows from the arbitrary-order Mellin decay in Lemma \ref{lem:smooth-explicit}.
\end{proof}

\begin{theorem}[Pointwise and fourth-order bounds under \texorpdfstring{$\GRH$}{GRH}]\label{thm:GRH-four}
Fix \(\varphi\), and suppose that \(N\) is sufficiently large and \(\GRH(N)\) holds. There is an effective constant \(K_\varphi\), depending only on \(\varphi\), such that
\[
\boxed{\quad \max_{\chi\in\cX}|P_\chi|
\leqslant K_\varphi\log N.\quad}
\]
Consequently,
\[
\boxed{\quad \CHI(N)\leqslant
\left(\frac{K_\varphi^2}{c_\varphi}+o(1)\right)\log N
\ll_\varphi\log N.\quad}
\]
\end{theorem}
\begin{proof}
Lemmas \ref{lem:smooth-explicit} and \ref{lem:zero-sum} give
\[
|P_\chi|\leqslant C_0I_1(\Phi)\log N+C_0I_2(\Phi)
+O_\varphi(N^{-1/2}(\log N)^2).
\]
Divide by \(\log N\) for \(N\geqslant N_0\). We may take
\[
K_\varphi=C_0I_1(\Phi)+\frac{C_0I_2(\Phi)}{\log N_0}
+O_\varphi\!\left(\frac{N_0^{-1/2}(\log N_0)^2}{\log N_0}\right),
\]
with the last term understood as a finite effective constant after \(N_0\) is fixed. The second assertion follows immediately from Theorem \ref{thm:P-asymptotic} and \eqref{eq:four-pointwise}.
\end{proof}

\begin{remark}
The proof uses an absolute sum of smoothed zeros for each character, not fourth-order zero correlations. The pointwise step \eqref{eq:four-pointwise} discards any additional cancellation in the fourth-order family average, so Theorem \ref{thm:GRH-four} does not assert \(\CHI(N)=O(1)\).
\end{remark}
\section{Unconditional fourth moment at short support}\label{sec:short}
We now consider a truncation of length \(X=N^\alpha\), where \(0<\alpha<1/2\). In this regime, product congruences cannot yet wrap around modulo \(N\), and the diagonal pairings can be evaluated completely. Fix \(w\in C_c^\infty(0,1)\), and put
\[
b_n=\frac{\Lambda(n)w(n/X)}{\sqrt X}\mathbf 1_{(n,N)=1},
\qquad
P_{\chi,X}=\sum_{n\geqslant1}b_n\chi(n),
\qquad
P_X=\sum_{n\geqslant1}b_n^2 .
\]
The prime number theorem gives \(P_X=c_w\log X+O_w(1)\), where \(c_w=\int w^2\). Define
\[
C_{H,X}^{(I)}:=\frac{\sum_{\chi\in\cX}|P_{\chi,X}|^4}{M P_X^2}.
\]

\begin{lemma}[Bound for cross-matchings at a fixed prime]\label{lem:prime-power-cross}
Let \(\mathcal R_X\) be the weighted contribution of ordered quadruples in the integer equation \(n_1n_2=n_3n_4\), excluding the two trivial pairings, for which all four entries are prime powers not exceeding \(X\). Then
\[
\mathcal R_X\ll(\log X)^4X^{-2}
\sum_{p\leqslant X}\ \sum_{1\leqslant s\leqslant2\log X/\log p}s^2 ,
\]
and consequently
\[
\mathcal R_X\ll_w\frac{(\log X)^3}{X}.
\]
\end{lemma}
\begin{proof}
If \(n_1=p^a,n_2=p^b,n_3=p^c,n_4=p^d\), a nontrivial pairing requires
\(a+b=c+d=:s\). For fixed \(p,s\), there are at most \(s+1\) choices for each of \((a,b)\) and \((c,d)\), hence at most \(O(s^2)\) quadruples. Each has weight
\[
X^{-2}\prod_{j=1}^4\Lambda(n_j)w(n_j/X)
\ll_w(\log X)^4X^{-2},
\]
which gives the first estimate. Also
\[
\sum_{s\leqslant2\log X/\log p}s^2
\ll\left(1+\frac{\log X}{\log p}\right)^3.
\]
For \(j=0,1,2,3\), the prime number theorem and partial summation, with small primes contributing \(O_j(1)\), give
\[
\sum_{p\leqslant X}(\log p)^{-j}
\ll_j\frac{X}{(\log X)^{j+1}}+O_j(1).
\]
Expanding the cube and multiplying the \(j\)-th term by \((\log X)^j\), we obtain
\[
\sum_{p\leqslant X}\left(1+\frac{\log X}{\log p}\right)^3
\ll(\log X)^3+\frac{X}{\log X}
\ll\frac{X}{\log X},
\]
where the first term absorbs small primes and bounded \(X\). Multiplication by \((\log X)^4X^{-2}\) completes the proof.
\end{proof}

\begin{theorem}[Fourth moment below the support threshold]\label{thm:short}
Fix \(0<\alpha<1/2\) and \(w\), and let \(X=N^\alpha\). Unconditionally,
\[
\boxed{\quad
C_{H,X}^{(I)}=2-\frac{\sum_nb_n^4}{P_X^2}
+O_w\!\left(\frac{(\log X)^3}{X}\right)
=2+o(1).\quad}
\]
More precisely, \(\sum_nb_n^4/P_X^2=O_w(\log X/X)\).
\end{theorem}
\begin{proof}
Expand the fourth moment and apply Lemma \ref{lem:odd-orth}. It remains to consider
\[
n_1n_2\equiv n_3n_4\pmod N,
\qquad
n_1n_2\equiv-n_3n_4\pmod N .
\]
Since \(2X^2=2N^{2\alpha}<N\) for sufficiently large \(N\), the second congruence is impossible for positive integers, and the first forces the integer equality \(n_1n_2=n_3n_4\).

If \(n_1,n_2\) are powers of distinct primes, unique factorization permits only \((n_3,n_4)=(n_1,n_2)\) or \((n_2,n_1)\). Powers of the same prime create only the additional cross-matchings estimated in Lemma \ref{lem:prime-power-cross}. The two trivial pairings contribute \(2P_X^2-\sum_nb_n^4\). Thus
\[
\sum_{\chi\in\cX}|P_{\chi,X}|^4
=M\left(2P_X^2-\sum_nb_n^4+O(\mathcal R_X)\right),
\]
and division by \(M P_X^2\), followed by Lemma \ref{lem:prime-power-cross}, gives the first formula.

Finally, partial summation for the prime number theorem yields
\[
\sum_nb_n^4\ll_w\frac{(\log X)^4}{X^2}
\sum_{\substack{p^k\leqslant X\\(p,N)=1}}1
\ll_w\frac{(\log X)^3}{X}.
\]
Since \(P_X^2\asymp_w(\log X)^2\), the normalized term is \(O_w(\log X/X)\), smaller than the displayed main error \(O_w((\log X)^3/X)\).
\end{proof}

\begin{remark}
The decisive restriction is \(2X^2<N\). When \(\alpha\geqslant1/2\), product congruences can wrap around modulo \(N\), and off-diagonal quadruples need not disappear. This agrees with the Fourier-support threshold for fourth moments in low-lying linear statistics; see \cite{HughesRudnick2003,ChandeeLee2020} for related background. Our theorem, however, is proved entirely on the prime side and requires no zero-correlation hypothesis.
\end{remark}
\section{Exact factorization of the coherence threshold}\label{sec:threshold}
\subsection{Three factors in the Gram interface}
We use the \((A1')\) interface of \cite{ZengA4}. For fixed \(N\), let \(\lambda_1,\ldots,\lambda_M>0\), let \(R_N\) be unitary, and let \(P_N\in\mathbb C^M\) be a nonzero arithmetic vector. Theorem \ref{thm:P-asymptotic} ensures that the corresponding \(\CHI(N)\) is positive for all sufficiently large \(N\) in our setting. Put
\[
q_N=\sqrt M\,R_NP_N.
\]
We write \(R_N\) for the matrix denoted by \(U_N^*F_N\) in the cited interface; the prefactor \(\sqrt M\) does not affect any inverse participation ratio. The Gram interface gives
\[
\rho_N^{(2)}
=\frac{\sum_j(|q_{N,j}|^2/\lambda_j)^2}
{(\sum_j|q_{N,j}|^2/\lambda_j)^2},
\qquad
\kappa_\lambda(N):=\frac{\rho_N^{(2)}}{\IPR(q_N)} .
\]
Define
\[
C_H(N):=M\IPR(q_N),\qquad
A_N:=\frac{C_H(N)}{\CHI(N)}
=\frac{\IPR(R_NP_N)}{\IPR(P_N)} .
\]
Here \(\CHI(N)=M\IPR(P_N)\) agrees with Section \ref{sec:fourth}, since scalar multiplication does not change \(\IPR\).

\begin{theorem}[Exact factorization and threshold]\label{thm:factor}
Whenever the above interface holds,
\[
\boxed{\quad M\rho_N^{(2)}
=C_H(N)\kappa_\lambda(N)
=A_N\,\CHI(N)\,\kappa_\lambda(N).\quad}
\]
Consequently, if
\[
X(N):=A_N\,\CHI(N)\,\kappa_\lambda(N)
<\Creq(N):=M\rho_{\mathrm{req}}(N),
\]
then \(\rho_N^{(2)}<\rho_{\mathrm{req}}(N)\), which is the pointwise coherence condition \((A4)\) of \cite{ZengA4}.

In particular, under \(\GRH(N)\), Theorem \ref{thm:GRH-four} gives
\[
X(N)\leqslant
\left(\frac{K_\varphi^2}{c_\varphi}+o(1)\right)
(\log N)\,A_N\kappa_\lambda(N).
\]
Beyond the arithmetic estimate, it remains to control \(A_N\kappa_\lambda(N)\), rather than the Hilbert--Schmidt norm alone.
\end{theorem}
\begin{proof}
By definition,
\[
M\rho_N^{(2)}
=M\IPR(q_N)\kappa_\lambda(N)
=C_H(N)\kappa_\lambda(N).
\]
The first formula follows from \(C_H(N)=A_N\CHI(N)\). The threshold assertion is a direct substitution, and the last inequality uses Theorem \ref{thm:GRH-four}.
\end{proof}

\begin{proposition}[Trace form of the Hilbert--Schmidt envelope]\label{prop:trace-HS}
Let \(G\) be a finite positive-semidefinite Gram matrix with eigenvalues \(\lambda_j\). Then
\[
\sum_j\lambda_j=\operatorname{tr}G.
\]
More generally, if \(G=B^*B\), this common value is \(\|B\|_{\HS}^2\). In particular, for self-adjoint \(T_N\), when \(G=T_N^2\) and \(\lambda_j=\mu_j^2\), an estimate
\(\|T_N\|_{\HS}\leqslant C_{\HS}(\log N)^2\) is equivalent to
\[
\boxed{\quad \sum_j\lambda_j\leqslant C_{\HS}^2(\log N)^4.\quad}
\]
This forward trace condition is separate from the inverse-spectral control required for \(\kappa_\lambda\).
\end{proposition}
\begin{proof}
The eigenvalue sum of a positive-semidefinite matrix equals its trace. If \(G=B^*B\), then \(\operatorname{tr}G=\operatorname{tr}(B^*B)=\|B\|_{\HS}^2\). For a self-adjoint \(T_N\), take \(B=T_N\). The final assertion is the definition of \(\kappa_\lambda\) contrasted with this forward first moment: the former contains \(\lambda_j^{-1}\) and \(\lambda_j^{-2}\), whereas the trace contains only \(\lambda_j\).
\end{proof}

When \((A1),(A2),(A5)\) of \cite{ZengA4} hold, condition \((A4)\), together with the finite-range computation, yields the binary Goldbach conclusion. The range \(N\leqslant4\times10^{18}\) has been verified by Oliveira e Silva, Herzog, and Pardi \cite{OSHP2014}. The additional information established here is that GRH controls \(\CHI\), whereas reaching the threshold still requires sufficiently strong independent estimates for \(A_N\kappa_\lambda(N)\).

\subsection{A monotonicity criterion for extension from one scale}
The following proposition concerns only explicit functions and uses no numerical extrapolation.

\begin{proposition}[Single-scale criterion]\label{prop:single-scale}
Let \(N_0\geqslant e\), and let \(F(N)>0\) be continuously differentiable on \([N_0,\infty)\), with
\[
\Creq(N)\geqslant F(N),\qquad
\frac{\dd\log F(N)}{\dd\log N}\geqslant\eta>0 .
\]
Suppose that, for some \(m\geqslant0\), \(X\) satisfies the relative growth envelope
\[
0<X(N)\leqslant X(N_0)
\left(\frac{\log N}{\log N_0}\right)^m
\qquad(N\geqslant N_0),
\]
and that
\[
m<\eta\log N_0,\qquad X(N_0)<F(N_0).
\]
Then \(X(N)<\Creq(N)\) for every \(N\geqslant N_0\).
\end{proposition}
\begin{proof}
Integrating the lower bound for the logarithmic derivative of \(F\) gives
\[
\frac{F(N)}{F(N_0)}
\geqslant\left(\frac N{N_0}\right)^\eta .
\]
Now write \(r=N/N_0\) and \(a=\log N_0\geqslant1\). Then
\[
\frac{\log N}{\log N_0}
=1+\frac{\log r}{a}\leqslant e^{(\log r)/a}=r^{1/a}.
\]
Since \(m/a<\eta\),
\[
\left(\frac{\log N}{\log N_0}\right)^m
\leqslant r^{m/a}\leqslant r^\eta
=\left(\frac N{N_0}\right)^\eta ,
\]
with the second inequality strict when \(N>N_0\). It follows that
\[
\frac{X(N)}{F(N)}
\leqslant\frac{X(N_0)}{F(N_0)}
\left(\frac{\log N}{\log N_0}\right)^m
\left(\frac N{N_0}\right)^{-\eta}
\leqslant\frac{X(N_0)}{F(N_0)}<1.
\]
Finally, use \(\Creq(N)\geqslant F(N)\).
\end{proof}

The proposition separates the relative growth condition from the initial numerical condition. If one knows only a uniform envelope \(X(N)\leqslant C(\log N)^m\), the initial condition must be strengthened to \(C(\log N_0)^m<F(N_0)\); the inequality \(X(N_0)<F(N_0)\) alone is insufficient. The proposition does not itself prove any growth envelope.

\subsection{Two structural inputs that cannot be omitted}
The following finite-dimensional examples show why aggregate spectral data and low-rank perturbation data do not automatically control the product in Theorem \ref{thm:factor}.

\begin{proposition}[Spectral data do not control basis-rotation amplification]\label{prop:rotation-example}
In \(\mathbb C^M\), there exist a unit vector \(P\) and a unitary matrix \(R\) such that
\[
\IPR(P)=1/M,\qquad \IPR(RP)=1,\qquad A=M .
\]
These quantities are independent of any preassigned operator spectrum \(\{\mu_j\}\) and its Hilbert--Schmidt norm.
\end{proposition}
\begin{proof}
Take \(P=M^{-1/2}(1,\ldots,1)^T\), and choose a Householder unitary \(R\) sending \(P\) to \(e_1\). Then \(\IPR(P)=1/M\) and \(\IPR(RP)=1\), hence \(A=M\). Since \(R\) can be chosen independently of the operator spectrum, the assertion follows.
\end{proof}

\begin{proposition}[Low-rank perturbation does not exclude inverse-spectrum saturation]\label{prop:outlier-example}
Let \(B=\diag(j^{-2})_{1\leqslant j\leqslant n}\), and alter its first diagonal entry by a rank-one perturbation to obtain
\[
B_\eta=\diag(\eta,2^{-2},\ldots,n^{-2}),\qquad\eta>0 .
\]
If \(\lambda_j\) are the squares of the corresponding diagonal entries and
\[
\kappa_n=n\frac{\sum_j\lambda_j^{-2}}{(\sum_j\lambda_j^{-1})^2},
\]
then \(\kappa_n\to n\) as \(\eta\downarrow0\).
\end{proposition}
\begin{proof}
Here \(\lambda_1^{-1}=\eta^{-2}\). As \(\eta\to0\), this term dominates both \(\sum_j\lambda_j^{-1}\) and \(\sum_j\lambda_j^{-2}\), so \(\kappa_n/n\to1\). The perturbation remains rank one throughout; rank alone therefore cannot exclude saturation caused by one nearly zero eigenvalue.
\end{proof}

Accordingly, any use of a spectral model to control \(\kappa_\lambda\) for the full arithmetic operator must rule out an isolated inverse-spectral spike at a nearly zero eigenvalue. Likewise, control of \(A_N\) requires matrix-element information between the actual eigenbasis and the arithmetic vector. Neither requirement can be replaced by formal similarity to a model spectrum.
\section{Identification of the full arithmetic operator and its eigenbasis}\label{sec:operator-id}
Throughout this section we use the Li--Liu realization under \(\GRH(N)\), with \(N>e^{10}\). The essential point is to retain the full residual operator, rather than only the positive odd-character correlation component. Put
\[
\alpha=\alpha_N=\frac1{\log N},\qquad \beta=\frac18,\qquad
w_H(\tau)=e^{2\alpha\tau}+e^{2\beta\tau},
\]
and let \(\Gamma_N=(\alpha+i\mathbb R)\sqcup(\beta+i\mathbb R)\), with positive arc length. The Fourier--Laplace map
\[
(U_H\psi)(s)=\frac1{\sqrt{2\pi}}\int_{\mathbb R}\psi(\tau)e^{s\tau}\,\dd\tau
\]
is unitary from \(L^2(\mathbb R,w_H(\tau)\dd\tau)\) onto the Hardy space \(H_N\), with
\(\langle\psi,\eta\rangle_{w_H}=\int\psi\overline\eta\,w_H\,\dd\tau\); see \cite{LiLiu2026}.

\subsection{The full residual kernel and the Riesz vector}
Write the weighted residual kernel as
\[
\mathfrak E_N(s,\bar z)=
\frac{E_N(s,\bar z)}{(1+s)(1+\bar z)},
\qquad E_N=P_N-D_N-K_N,
\]
and define its two-boundary Laplace transform
\begin{equation}\label{eq:A-kernel}
A_N(\tau,\xi):=\frac1{2\pi}
\int_{\Gamma_N}\int_{\Gamma_N}
\mathfrak E_N(s,\bar z)e^{z\tau+\bar s\xi}\,|dz|\,|ds|.
\end{equation}
The boundary majorant for \(\mathfrak E_N\) makes this integral absolutely convergent.

\begin{theorem}[Unitary identification of the full arithmetic operator]\label{thm:full-identification}
Under \(U_H\), the full Li--Liu operator \(T_N\) becomes the operator \(\widehat T_N\) on \(L^2(w_H)\) given by
\begin{equation}\label{eq:T-hat}
\boxed{\quad
(\widehat T_N\psi)(\xi)
=\frac1{w_H(\xi)}\int_{\mathbb R}A_N(\tau,\xi)\psi(\tau)\,\dd\tau .\quad}
\end{equation}
Moreover,
\begin{equation}\label{eq:A-hermitian}
A_N(\tau,\xi)=\overline{A_N(\xi,\tau)},
\end{equation}
so \eqref{eq:T-hat} is self-adjoint on \(L^2(w_H)\). This formula involves no quadrature, discretization, or replacement of \(T_N\) by its odd-character correlation component.
\end{theorem}
\begin{proof}
For \(\psi,\eta\in L^2(w_H)\), insert the Fourier--Laplace representations of \(U_H\psi\) and \(U_H\eta\) into the boundary quadratic form of \(T_N\). Fubini's theorem gives
\[
\langle T_NU_H\psi,U_H\eta\rangle_{H_N}
=\int_{\mathbb R}\int_{\mathbb R}
\psi(\tau)A_N(\tau,\xi)\overline{\eta(\xi)}\,\dd\tau\,\dd\xi .
\]
On the other hand, the right side of \eqref{eq:T-hat}, call it \(\widehat T_N\psi\), satisfies
\[
\langle\widehat T_N\psi,\eta\rangle_{w_H}
=\int_{\mathbb R}\int_{\mathbb R}
A_N(\tau,\xi)\psi(\tau)\overline{\eta(\xi)}\,\dd\tau\,\dd\xi .
\]
This proves the unitary identification. For \eqref{eq:A-hermitian}, conjugate \(A_N(\xi,\tau)\), interchange the dummy variables \(s\) and \(z\), and use
\(\mathfrak E_N(s,\bar z)=\overline{\mathfrak E_N(z,\bar s)}\).
\end{proof}

The representing vector can also be written explicitly. Let
\begin{equation}\label{eq:V-weight}
V(u):=\Phi(u)-u\Phi'(u),\qquad
\mathcal V_N(\tau):=
\frac{V(e^{-\tau}/N)}{\sqrt{2\pi}\,w_H(\tau)} .
\end{equation}
Since \(\Phi\) is real, \(V\) is real and compactly supported in \((0,1)\).

\begin{proposition}[Explicit Riesz vector and eigenbasis coefficients]\label{prop:explicit-v}
The Li--Liu Riesz vector is \(v_N=U_H\mathcal V_N\), and
\begin{equation}\label{eq:Q-explicit}
Q_N=\|v_N\|^2
=\frac1{2\pi}\int_{\mathbb R}
\frac{|V(e^{-\tau}/N)|^2}{w_H(\tau)}\,\dd\tau .
\end{equation}
If \(\varepsilon\) is a normalized eigenfunction of \(\widehat T_N\), then its arithmetic spectral weight is
\begin{equation}\label{eq:W-integral}
\boxed{\quad
|\langle\varepsilon,\mathcal V_N\rangle_{w_H}|^2
=\frac1{2\pi}\left|
\int_{\mathbb R}\varepsilon(\tau)V(e^{-\tau}/N)\,\dd\tau
\right|^2 .\quad}
\end{equation}
For a higher-dimensional eigenspace, one sums these squared coefficients over an orthonormal basis of that eigenspace.
\end{proposition}
\begin{proof}
Integration by parts gives \((1+s)\widetilde\Phi(s)=\widetilde V(s)\). For a compactly supported density \(\psi\), substitution of \(U_H\psi\) into \(\ell_N\) and Mellin inversion yield
\[
\ell_N(U_H\psi)
=\frac1{\sqrt{2\pi}}\int_{\mathbb R}
\psi(\tau)V(e^{-\tau}/N)\,\dd\tau .
\]
Both sides extend continuously to \(L^2(w_H)\). Comparing this with
\(\langle\psi,\mathcal V_N\rangle_{w_H}\) proves \(v_N=U_H\mathcal V_N\), and \eqref{eq:Q-explicit} is immediate. Finally,
\(\overline{\mathcal V_N}\,w_H=V(e^{-\tau}/N)/\sqrt{2\pi}\), which gives \eqref{eq:W-integral}.
\end{proof}

The normalization has a fixed nonzero limit, independently of any spectral hypothesis.

\begin{proposition}[Asymptotic normalization of the arithmetic vector]\label{prop:Q-limit}
Put
\[
Q_\infty:=\frac{e^2}{2\pi}\int_0^\infty |V(u)|^2\,\frac{\dd u}{u}.
\]
Then \(0<Q_\infty<\infty\) and
\begin{equation}\label{eq:Q-limit}
Q_N=Q_\infty+O_\Phi\!\left(\frac1{\log N}\right).
\end{equation}
\end{proposition}
\begin{proof}
The substitution \(u=e^{-\tau}/N\) in \eqref{eq:Q-explicit} gives
\[
Q_N=\frac1{2\pi}\int_0^\infty |V(u)|^2
\frac{(Nu)^{2\alpha}}{1+(Nu)^{-2(\beta-\alpha)}}\,\frac{\dd u}{u}.
\]
On the fixed compact support of \(V\), one has
\((Nu)^{2\alpha}=e^2u^{2/\log N}=e^2(1+O_\Phi((\log N)^{-1}))\).
The second factor in the denominator differs from \(1\) by
\(O_\Phi(N^{-2(\beta-\alpha)})\), uniformly on that support. This proves
\eqref{eq:Q-limit}. Positivity follows because \(V\) is not identically zero,
and finiteness follows from its compact support in \((0,1)\).
\end{proof}

Thus the full operator, the Riesz vector, and every eigenbasis coefficient are expressed in one arithmetic coordinate system. The remaining delocalization problem is not an ambiguity in the definition of these objects; it is the problem of estimating the integrals \eqref{eq:W-integral}.

\subsection{Spectral-measure atoms and the zero-mode correction}
Let \(E_N(\mu)\) be the spectral projection of \(T_N\) at an eigenvalue \(\mu\), including \(\mu=0\), and define
\[
W_N(\mu):=\|E_N(\mu)v_N\|^2,\qquad
\rho_{N,\mathrm{full}}^{(2)}:=
\frac{\sum_{\mu}W_N(\mu)^2}{Q_N^2},
\qquad Q_N=\sum_\mu W_N(\mu).
\]
The scalar resolvent of the arithmetic vector is
\begin{equation}\label{eq:scalar-resolvent}
\mathcal R_N(z):=\langle(z-T_N)^{-1}v_N,v_N\rangle
=\sum_\mu\frac{W_N(\mu)}{z-\mu},
\qquad
W_N(\mu)=\operatorname*{Res}_{z=\mu}\mathcal R_N(z).
\end{equation}
Consequently smallness of these spectral-measure atoms gives a basis-independent delocalization estimate. The precise relation with a collision quantity computed in a chosen eigenbasis, including degenerate eigenspaces, is settled in Theorem \ref{thm:basis-optimization} below. If
\(a_N:=Q_N^{-1}\max_\mu W_N(\mu)\), then
\begin{equation}\label{eq:atom-collision}
\boxed{\quad a_N^2\leqslant\rho_{N,\mathrm{full}}^{(2)}
\leqslant a_N.\quad}
\end{equation}
In particular, \(a_N<\rho_{\mathrm{req}}(N)\) implies the full pointwise coherence bound.

The collision quantity itself has a boundary-resolvent formula; no enumeration of eigenvectors is needed.

\begin{proposition}[Resolvent formula for the full collision quantity]\label{prop:resolvent-collision}
For the compact self-adjoint full residual operator,
\begin{equation}\label{eq:resolvent-collision}
\boxed{\quad
\rho_{N,\mathrm{full}}^{(2)}
=\lim_{\eta\downarrow0}\frac{\eta}{\pi Q_N^2}
\int_{\mathbb R}|\mathcal R_N(x+i\eta)|^2\,\dd x .\quad}
\end{equation}
More generally, for every real \(\mu\),
\begin{equation}\label{eq:atom-imaginary}
W_N(\mu)=-\lim_{\eta\downarrow0}\eta\,\Impart\mathcal R_N(\mu+i\eta).
\end{equation}
\end{proposition}
\begin{proof}
Equation \eqref{eq:atom-imaginary} follows from
\[
-\eta\,\Impart\mathcal R_N(\mu+i\eta)
=\sum_\lambda W_N(\lambda)
\frac{\eta^2}{(\lambda-\mu)^2+\eta^2}
\]
and dominated convergence. For \eqref{eq:resolvent-collision}, expand the squared resolvent and integrate in \(x\). For two eigenvalues \(\lambda,\nu\),
\[
\frac{\eta}{\pi}\int_{\mathbb R}
\frac{\dd x}{(x+i\eta-\lambda)(x-i\eta-\nu)}
\longrightarrow \mathbf 1_{\lambda=\nu}
\qquad(\eta\downarrow0),
\]
where the value is \(1\) when \(\lambda=\nu\), and tends to zero otherwise. The scalar integrals are uniformly bounded, so dominated convergence over the finite spectral measure yields
\(\sum_\lambda W_N(\lambda)^2\). Division by \(Q_N^2\) completes the proof.
\end{proof}

The zero eigenspace must be included in this statement. A finite formula using only positive numbers \(\lambda_j\) and inverse weights \(\lambda_j^{-1}\) describes only the nonzero-range contribution. It is an exact formula for the full vector only after proving \(W_N(0)=0\), or after adding the zero-mode term and retaining its mass in \(Q_N\). By \eqref{eq:W-integral}, if the original vector is retained, the corresponding zero-mode orthogonality is the explicit condition
\begin{equation}\label{eq:zero-mode}
\int_{\mathbb R}\varepsilon(\tau)V(e^{-\tau}/N)\,\dd\tau=0
\qquad\text{for every }\varepsilon\in\ker\widehat T_N .
\end{equation}
This is a separate arithmetic check for the particular pair \((T_N,v_N)\), not a consequence of Hilbert--Schmidt control. It is not, however, an unavoidable obstruction in the spectral realization itself, as the next two results show.

\subsection{Range reduction and optimization over eigenbases}
First, the zero eigenspace can be removed without changing the arithmetic quadratic form. Put
\[
H_N^\sharp:=\overline{\operatorname{ran}T_N}=(\ker T_N)^\perp,
\qquad T_N^\sharp:=T_N|_{H_N^\sharp},
\qquad v_N^\sharp:=(I-E_N(0))v_N .
\]

\begin{proposition}[Zero-free spectral realization]\label{prop:range-reduction}
With \(Q_N^\sharp:=\|v_N^\sharp\|^2=Q_N-W_N(0)\), one has
\begin{equation}\label{eq:range-reduction}
\langle T_N^\sharp v_N^\sharp,v_N^\sharp\rangle
=\langle T_Nv_N,v_N\rangle=r(N),
\qquad
\|T_N^\sharp\|_{\HS}=\|T_N\|_{\HS},
\qquad Q_N^\sharp\leqslant Q_N .
\end{equation}
The operator \(T_N^\sharp\) has trivial kernel, and every nonzero spectral weight
\(W_N(\mu)\), \(\mu\neq0\), is unchanged. If \(Q_N^\sharp=0\), then \(r(N)=0\); otherwise
the reduced projection collision quantity is
\begin{equation}\label{eq:reduced-collision}
\rho_{N,\sharp}^{(2)}
:=\frac{\sum_{\mu\neq0}W_N(\mu)^2}{(Q_N^\sharp)^2}.
\end{equation}
In particular, inverse spectral formulas can always be applied after this reduction, without proving the zero-mode orthogonality \eqref{eq:zero-mode}. The collision quantity need not decrease under renormalization, but its change is exactly \eqref{eq:reduced-collision}.
\end{proposition}
\begin{proof}
The spectral decomposition gives
\[
\langle T_Nv_N,v_N\rangle
=\langle T_N(I-E_N(0))v_N,(I-E_N(0))v_N\rangle,
\]
because the zero projection and all cross terms vanish after applying \(T_N\). The nonzero spectrum and its eigenvectors are unchanged by restriction to
\((\ker T_N)^\perp\), and the zero eigenspace contributes nothing to the Hilbert--Schmidt norm. This proves all identities. Finally, \(Q_N^\sharp=0\) means \(v_N\in\ker T_N\), hence \(r(N)=0\).
\end{proof}

Second, we resolve the basis dependence that occurs when an eigenspace has dimension greater than one. Let \(\mathcal B\) be an orthonormal eigenbasis compatible with the eigenspace decomposition, and define
\[
\rho_{N,\mathcal B}^{(2)}
:=\frac1{Q_N^2}\sum_{e\in\mathcal B}|\langle v_N,e\rangle|^4,
\qquad d_{N,\mu}:=\dim\operatorname{ran}E_N(\mu).
\]
For a nonzero eigenvalue of a compact operator, \(d_{N,\mu}\) is finite; \(d_{N,0}\) may be finite or infinite.

\begin{theorem}[Exact optimization over eigenbases]\label{thm:basis-optimization}
For every compatible orthonormal eigenbasis \(\mathcal B\),
\begin{equation}\label{eq:basis-upper}
\rho_{N,\mathcal B}^{(2)}\leqslant\rho_{N,\mathrm{full}}^{(2)}.
\end{equation}
Moreover, the infimum over all such bases is
\begin{equation}\label{eq:basis-minimum}
\boxed{\quad
\inf_{\mathcal B}\rho_{N,\mathcal B}^{(2)}
=\frac1{Q_N^2}\left(
\sum_{\mu\neq0}\frac{W_N(\mu)^2}{d_{N,\mu}}
+\delta_{N,0}\right),\quad}
\end{equation}
where
\[
\delta_{N,0}:=
\begin{cases}
W_N(0)^2/d_{N,0},&d_{N,0}<\infty,\\
0,&d_{N,0}=\infty.
\end{cases}
\]
For each finite-dimensional eigenspace the corresponding term is attained by a basis in which all coordinates of the projected vector have equal modulus. In an infinite-dimensional zero eigenspace, the contribution can be made arbitrarily small, although it need not vanish in any one fixed basis.
\end{theorem}
\begin{proof}
Fix \(\mu\), and let \(w_e=|\langle v_N,e\rangle|^2\) for basis vectors in that eigenspace. Then \(\sum_e w_e=W_N(\mu)\) and
\(\sum_e w_e^2\leqslant(\sum_e w_e)^2=W_N(\mu)^2\). Summing over \(\mu\) proves \eqref{eq:basis-upper}.

If \(d=d_{N,\mu}\) is finite, Cauchy--Schwarz gives
\(\sum_e w_e^2\geqslant W_N(\mu)^2/d\). Equality is attainable: map the normalized projected vector to the vector
\(d^{-1/2}(1,\ldots,1)\) by a unitary change of basis, and read its coordinates in the new orthonormal basis. All basis weights then equal \(W_N(\mu)/d\).

If \(d_{N,0}=\infty\), for every integer \(r\geqslant1\) choose a basis in which the normalized zero-mode projection has coordinates
\(r^{-1/2}\) in the first \(r\) positions and zero in all remaining positions. Its collision contribution is \(W_N(0)^2/r\), which tends to zero. Combining these independent eigenspace choices proves \eqref{eq:basis-minimum}.
\end{proof}

Thus \(\rho_{N,\mathrm{full}}^{(2)}\) is the projection-valued, basis-independent upper envelope, whereas the primitive coherence condition asks only for a suitable eigenbasis. After optimizing the basis, an infinite-dimensional zero eigenspace presents no collision obstruction at all. The remaining unreduced terms are the nonzero-mode quantities
\(W_N(\mu)^2/d_{N,\mu}\), together with their normalization by \(Q_N\).

\subsection{Cyclic reduction and reconstruction from arithmetic moments}
The odd-character correlation span is not invariant under the full residual operator. There is, however, a canonical reducing subspace that loses none of the spectral information needed here. Define the cyclic subspace and the forward arithmetic moments by
\begin{equation}\label{eq:cyclic-moments}
\mathcal C_N:=\overline{\operatorname{span}\{T_N^kv_N:k\geqslant0\}},
\qquad
m_{N,k}:=\langle T_N^kv_N,v_N\rangle_{H_N}\quad(k\geqslant0).
\end{equation}
All these moments are finite because \(T_N\) is bounded. They are scalar matrix elements of the explicitly identified kernel, rather than moments of the odd-character Gram matrix.

\begin{proposition}[Exact cyclic reduction]\label{prop:cyclic-reduction}
The subspace \(\mathcal C_N\) is invariant under \(T_N\), contains \(v_N\), and the restriction \(T_{N,\mathrm{cyc}}:=T_N|_{\mathcal C_N}\) has exactly the same scalar resolvent and arithmetic spectral weights \(W_N(\mu)\) as the full operator. Every eigenspace of the restriction is at most one-dimensional. More precisely,
\begin{equation}\label{eq:cyclic-eigenspaces}
\ker\bigl(T_{N,\mathrm{cyc}}-\mu I\bigr)
=\operatorname{span}\{E_N(\mu)v_N\},
\end{equation}
with the right side understood as \(\{0\}\) when \(E_N(\mu)v_N=0\). Thus every spectral atom, including the zero mode, is at most simple after cyclic reduction.
\end{proposition}
\begin{proof}
Invariance and containment follow directly from the definition. Since \(v_N\in\mathcal C_N\), the resolvent of the restriction applied to \(v_N\) agrees with the full resolvent, which proves equality of all spectral weights.

Fix \(\mu\), choose \(R>2\|T_N\|\), and put
\(p_r(x)=(1-(x-\mu)^2/R^2)^r\). Then \(p_r(\mu)=1\), while \(p_r(x)\to0\) for every other point \(x\) in the spectrum. The spectral theorem gives
\(p_r(T_N)v_N\to E_N(\mu)v_N\). Because \(p_r(T_N)v_N\in\mathcal C_N\), the projection \(E_N(\mu)v_N\) belongs to \(\mathcal C_N\).

Now let \(x\in\mathcal C_N\cap\ker(T_N-\mu I)\). Self-adjointness and \(\mu\in\mathbb R\) give
\(\langle x,T_N^kv_N\rangle=\mu^k\langle x,v_N\rangle\) for every \(k\geqslant0\). If \(\langle x,v_N\rangle=0\), then \(x\) is orthogonal to every vector generating \(\mathcal C_N\), and hence \(x=0\). Thus \(x\mapsto\langle x,v_N\rangle\) is injective on this eigenspace. If \(E_N(\mu)v_N=0\), every such \(x\) satisfies \(\langle x,v_N\rangle=\langle x,E_N(\mu)v_N\rangle=0\), and therefore \(x=0\). If the projection is nonzero, it is itself an eigenvector in \(\mathcal C_N\) and spans that one-dimensional space.
\end{proof}

The next theorem reconstructs every atom, including a possible zero atom, from the scalar sequence \eqref{eq:cyclic-moments}. It also turns delocalization into a polynomial approximation problem.

\begin{theorem}[Moment reconstruction and polynomial atom certificate]\label{thm:moment-reconstruction}
Let \(r_N=\|T_N\|\), and fix \(R>2r_N\). For every eigenvalue \(\mu\) of \(T_N\),
\begin{equation}\label{eq:moment-atom}
\boxed{\quad
W_N(\mu)
=\lim_{k\to\infty}\big\langle p_k(T_N)v_N,v_N\big\rangle_{H_N}
=\lim_{k\to\infty}\sum_{j=0}^{k}\binom{k}{j}
\Big(-\frac1{R^{2}}\Big)^{j}\,\widetilde m_{N,2j}(\mu),\quad}
\end{equation}
where
\[
p_k(x):=\Bigl(1-\frac{(x-\mu)^2}{R^2}\Bigr)^{k},\qquad
\widetilde m_{N,2j}(\mu)
:=\big\langle(T_N-\mu I)^{2j}v_N,v_N\big\rangle_{H_N}
=\sum_{i=0}^{2j}\binom{2j}{i}(-\mu)^{2j-i}m_{N,i}.
\]
Equivalently,
\begin{equation}\label{eq:polynomial-atom}
\boxed{\quad
W_N(\mu)=\inf_{\substack{p\in\mathbb C[x]\\p(\mu)=1}}
\|p(T_N)v_N\|^2 .\quad}
\end{equation}
In particular,
\begin{equation}\label{eq:moment-zero}
W_N(0)=\lim_{k\to\infty}\sum_{j=0}^{k}\binom{k}{j}
\big(-R^{-2}\big)^{j}\,m_{N,2j},
\end{equation}
and the complete moment sequence \((m_{N,k})_{k\geqslant0}\) determines all spectral atoms and \(\rho_{N,\mathrm{full}}^{(2)}\).
\end{theorem}
\begin{proof}
For \(x,\mu\) in the spectrum, \(|x-\mu|\leqslant2r_N<R\). The na\"ive
power \(\|(T_N-\mu I)^kv_N\|^2=\sum_\lambda W_N(\lambda)(\lambda-\mu)^{2k}\)
cannot detect the atom at \(\mu\), since the eigenvalue-\(\mu\) component is
annihilated by \((T_N-\mu I)^k\). The correct detector is the polynomial
\(p_k(x)=(1-(x-\mu)^2/R^2)^k\), which equals \(1\) at \(x=\mu\), while for
every other spectral point \(x\) one has
\((x-\mu)^2/R^2\leqslant(2r_N/R)^2<1\), so \(p_k(x)\to0\). Hence
\[
\big\langle p_k(T_N)v_N,v_N\big\rangle
=\sum_\lambda W_N(\lambda)\,p_k(\lambda)
\]
tends to \(W_N(\mu)\) by dominated convergence, and expanding \(p_k\)
binomially gives the second line of \eqref{eq:moment-atom}.

For any polynomial \(p\) with \(p(\mu)=1\), spectral orthogonality gives
\(\|p(T_N)v_N\|^2\geqslant W_N(\mu)\). Conversely, the admissible polynomials
\(p_k(x)=(1-(x-\mu)^2/R^2)^k\) satisfy
\(\|p_k(T_N)v_N\|^2\to W_N(\mu)\) by the same calculation. This proves
\eqref{eq:polynomial-atom}. Taking \(\mu=0\) gives \eqref{eq:moment-zero}, and the final assertion follows because every atom is reconstructed by \eqref{eq:moment-atom}.
\end{proof}

The first two moments already have direct arithmetic meanings:
\[
m_{N,0}=Q_N,\qquad
m_{N,1}=\langle T_Nv_N,v_N\rangle
=c_\varphi\mathfrak S(N)-G(N).
\]
Higher moments are obtained by iterating the kernel \eqref{eq:T-hat} on the compactly supported density \(\mathcal V_N\). Thus cyclic reduction supplies a complete scalar interface for the full operator: no hidden component is discarded, and the zero-mode test is the explicit moment limit \eqref{eq:moment-zero}. What remains open is the quantitative estimation of this interface, not its existence.

\subsection{Forward arithmetic energies and high-mode coefficients}
The even forward moments also give direct upper bounds for eigenbasis coefficients. Unlike the limiting reconstruction in Theorem \ref{thm:moment-reconstruction}, these bounds require only one fixed moment and are therefore suitable for a bulk--low-mode splitting.

\begin{theorem}[Arithmetic-energy bound for spectral weights]\label{thm:energy-weight}
For every nonzero eigenvalue \(\mu\) and every integer \(k\geqslant1\),
\begin{equation}\label{eq:energy-atom}
\boxed{\quad
W_N(\mu)\leqslant\frac{m_{N,2k}}{|\mu|^{2k}}
=\frac{\|T_N^kv_N\|^2}{|\mu|^{2k}} .\quad}
\end{equation}
Consequently, for every \(\eta>0\),
\begin{equation}\label{eq:energy-split}
\rho_{N,\mathrm{full}}^{(2)}
\leqslant\frac{m_{N,2k}}{Q_N\eta^{2k}}+q_N(\eta)^2,
\qquad
a_N\leqslant\frac{m_{N,2k}}{Q_N\eta^{2k}}+q_N(\eta).
\end{equation}
The same bounds majorize the optimized eigenbasis collision quantity.
\end{theorem}
\begin{proof}
Let \(\varepsilon\) be any unit vector in the eigenspace at \(\mu\). The eigenspace variational formula and \(T_N^k\varepsilon=\mu^k\varepsilon\) give
\begin{align*}
|\langle\varepsilon,v_N\rangle|
&=|\mu|^{-k}|\langle T_N^k\varepsilon,v_N\rangle|\\
&=|\mu|^{-k}|\langle\varepsilon,T_N^kv_N\rangle|
\leqslant|\mu|^{-k}\|T_N^kv_N\|.
\end{align*}
Taking the supremum over \(\varepsilon\) and squaring proves \eqref{eq:energy-atom}. For \(|\mu|>\eta\), the normalized atom \(z_\mu=W_N(\mu)/Q_N\) is at most \(m_{N,2k}/(Q_N\eta^{2k})\). The high-mode collision sum is bounded by this quantity times \(\sum_{|\mu|>\eta}z_\mu\leqslant1\), while the low-mode sum is at most \(q_N(\eta)^2\). The maximum-atom bound follows in the same way, and Theorem \ref{thm:basis-optimization} gives the optimized-basis assertion.
\end{proof}

The case \(k=1\) isolates the first genuinely new arithmetic input:
\[
\mathcal E_N:=\frac{m_{N,2}}{Q_N}
=\frac{\|T_Nv_N\|^2}{\|v_N\|^2}.
\]
On the bulk scale \(|\mu|\asymp(\log N)^2\), the bound \(\mathcal E_N\eta^{-2}\) reaches the required \((\log N)^{-4}\) order precisely when \(\mathcal E_N\) is bounded. Thus the second residual energy, rather than the full Hilbert--Schmidt norm, is a sharp bulk target at this scale. Smaller choices of \(\eta\) relax that requirement but transfer more work to the low-mass term.

Most importantly, \(m_{N,2}\) has an exact residual-kernel formula. Equations \eqref{eq:T-hat} and \eqref{eq:V-weight} give
\begin{equation}\label{eq:m2-residual}
\boxed{\quad
m_{N,2}=\frac1{2\pi}\int_{\mathbb R}\frac1{w_H(\xi)}
\left|
\int_{\mathbb R}A_N(\tau,\xi)
\frac{V(e^{-\tau}/N)}{w_H(\tau)}\,\dd\tau
\right|^2\dd\xi .\quad}
\end{equation}
Write \(A_N=A_N^{(P)}-A_N^{(D)}-A_N^{(K)}\), where the three transforms are defined by replacing \(\mathfrak E_N\) in \eqref{eq:A-kernel} with the corresponding weighted arithmetic, diagonal, and Beta-model kernels. For \(X\in\{P,D,K\}\), put
\[
u_{X,N}(\xi):=\int_{\mathbb R}A_N^{(X)}(\tau,\xi)
\frac{V(e^{-\tau}/N)}{w_H(\tau)}\,\dd\tau,
\qquad
J_{XY}(N):=\frac1{2\pi}\int_{\mathbb R}
\frac{u_{X,N}(\xi)\overline{u_{Y,N}(\xi)}}{w_H(\xi)}\,\dd\xi .
\]
Then \eqref{eq:m2-residual} has the exact residual expansion
\begin{equation}\label{eq:m2-cross}
\boxed{\quad
m_{N,2}=J_{PP}+J_{DD}+J_{KK}
-2\Repart J_{PD}-2\Repart J_{PK}
+2\Repart J_{DK} .\quad}
\end{equation}
Here \(J_{PP}\) comes from the finite odd-character correlation, \(J_{DD}\) from the diagonal Dirichlet series, and \(J_{KK}\) from the continued Beta model. The cross terms pair the character-zero sums with the diagonal and model contributions. In particular, the three row contributions must not first be separated by the triangle inequality: the required improvement over \(\|T_N\|_{\HS}^2\) lies precisely in \(J_{PD}\), \(J_{PK}\), and \(J_{DK}\). Equivalently, \(T_Nv_N\) is the Riesz representer of the one-step residual functional
\[
h\longmapsto\ell_N(T_Nh),
\]
and \(m_{N,2}\) is the squared norm of that functional. This is a vector-specific residual estimate, not a bound on the whole kernel.

\subsection{One-step Hardy representatives and oscillatory cross terms}
The six energy terms can be evaluated without first passing through the two-variable Laplace transform. For \(X\in\{P,D,K\}\), let \(T_{X,N}\) be the Hardy operator associated with the corresponding kernel, and write \(X_N(s,z)\) for its holomorphic two-variable form, with \(D_N(s,z)=D_N(s+z)\). Define
\begin{equation}\label{eq:one-step-H}
\mathcal H_{X,N}(s):=\frac1{2\pi i}\int_{(\sigma)}
N^z\Phit(z)X_N(s,z)\,\dd z,
\qquad
\mathfrak h_{X,N}(s):=\frac{\mathcal H_{X,N}(s)}{1+s},
\end{equation}
where \(\alpha_N<\sigma<\beta\). The continued kernels are understood by analytic continuation, as in the scalar residual evaluation.

\begin{proposition}[One-step Hardy representatives]\label{prop:one-step-hardy}
For every \(X\in\{P,D,K\}\),
\begin{equation}\label{eq:one-step-vector}
(T_{X,N}v_N)(s)=\mathfrak h_{X,N}(s),
\qquad
J_{XY}(N)=\langle\mathfrak h_{X,N},\mathfrak h_{Y,N}\rangle_{H_N}.
\end{equation}
In particular,
\begin{align}
\mathcal H_{P,N}(s)
&=-\frac1M\sum_{\chi\in\cX}\overline{P_\chi}\,g_\chi(s),
\label{eq:HP-explicit}\\
\mathcal H_{D,N}(s)
&=\sum_{(n,N)=1}\frac{\Lambda(n)^2}{n}
\Phi(n/N)n^{-s}.
\label{eq:HD-explicit}
\end{align}
Moreover, if \(G_N\) is the Gram matrix of
\(f_\chi=g_\chi/(\sqrt M(1+s))\), then
\begin{equation}\label{eq:JPP-gram}
\boxed{\quad J_{PP}(N)=\|T_{P,N}v_N\|^2
=\frac1M\,\mathsf p_N^*G_N\mathsf p_N .\quad}
\end{equation}
\end{proposition}
\begin{proof}
Let \(k_s\) be the evaluation vector at \(s\). Self-adjointness and the Riesz identity give
\[
(T_{X,N}v_N)(s)
=\langle T_{X,N}v_N,k_s\rangle
=\overline{\ell_N(T_{X,N}k_s)} .
\]
Applying \(\ell_N\) in the second kernel variable, conjugating, and using reality and symmetry of \(X_N\) prove the first identity in \eqref{eq:one-step-vector}. Uniqueness of the Fourier--Laplace representation then identifies \(\mathfrak h_{X,N}\) with the vector whose transform was previously denoted by \(u_{X,N}\), which proves the formula for \(J_{XY}\).

For the character component, Mellin inversion gives
\[
\frac1{2\pi i}\int_{(\sigma)}N^z\Phit(z)g_{\bar\chi}(z)\,\dd z
=-P_{\bar\chi}=-\overline{P_\chi},
\]
which proves \eqref{eq:HP-explicit}. For the diagonal component, expand the Dirichlet series and use
\[
\frac1{2\pi i}\int_{(\sigma)}(N/n)^z\Phit(z)\,\dd z=\Phi(n/N).
\]
This proves \eqref{eq:HD-explicit}. Finally,
\(T_{P,N}=\sum_\chi f_\chi\langle\,\cdot\,,f_\chi\rangle\) and
\(\langle f_\chi,v_N\rangle=-P_\chi/\sqrt M\). Hence
\(T_{P,N}v_N=-M^{-1/2}\sum_\chi\overline{P_\chi}f_\chi\), whose squared norm is \eqref{eq:JPP-gram}.
\end{proof}

The diagonal term can be cancelled arithmetically before any zero expansion. Define the off-diagonal Dirichlet series
\begin{align}
\mathcal O_N(s):={}&\frac1{\sqrt N}
\sum_{k\geqslant1}\sum_{\substack{m\geqslant1\\(m,N)=1}}
\Lambda(m)\Lambda(m+kN)\varphi(m/N)(m+kN)^{-1/2-s}
\notag\\
&-\frac1{\sqrt N}
\sum_{k\geqslant1}\sum_{\substack{1\leqslant m<kN\\(m,N)=1}}
\Lambda(m)\Lambda(kN-m)\varphi(m/N)(kN-m)^{-1/2-s}.
\label{eq:off-diagonal-series}
\end{align}
Both series converge absolutely for \(\Repart s>1/2\), because \(\varphi(m/N)\) restricts \(m\) to a fixed finite interval.

\begin{theorem}[Exact diagonal cancellation and prime-pair discrepancy form]
\label{thm:arithmetic-diagonal-cancellation}
For \(\Repart s>1/2\),
\begin{equation}\label{eq:HP-minus-HD}
\boxed{\quad
\mathcal H_{P,N}(s)-\mathcal H_{D,N}(s)=\mathcal O_N(s).\quad}
\end{equation}
Consequently, under \(\GRH(N)\), the function
\(\mathcal O_N-\mathcal H_{K,N}\) continues holomorphically to
\(\Repart s>0\), and
\begin{align}
(T_Nv_N)(s)
&=\frac{\mathcal O_N(s)-\mathcal H_{K,N}(s)}{1+s},
\label{eq:one-step-off-diagonal}\\
J_{PP}+J_{DD}-2\Repart J_{PD}
&=\left\|\frac{\mathcal O_N(s)}{1+s}\right\|_{H_N}^2,
\label{eq:PD-square}\\
m_{N,2}
&=\left\|\frac{\mathcal O_N(s)-\mathcal H_{K,N}(s)}{1+s}
\right\|_{H_N}^2 .
\label{eq:m2-off-diagonal}
\end{align}
Thus the diagonal contribution cancels exactly at the vector level; it is not an independent \(L^2\)-sized obstruction to be removed by zero estimates.

More explicitly, define finite signed measures on \((0,1)\) by
\begin{align}
\dd\Delta_{k,N}^{+}(u)
&:=\frac1N\sum_{\substack{m\geqslant1\\(m,N)=1}}
\Lambda(m)\Lambda(m+kN)\,\delta_{m/N}(u)
-\mathfrak S(kN)\,\dd u,
\label{eq:pair-discrepancy-plus}\\
\dd\Delta_{k,N}^{-}(u)
&:=\frac1N\sum_{\substack{1\leqslant m<kN\\(m,N)=1}}
\Lambda(m)\Lambda(kN-m)\,\delta_{m/N}(u)
-\mathfrak S(kN)\,\dd u .
\label{eq:pair-discrepancy-minus}
\end{align}
Then, again for \(\Repart s>1/2\),
\begin{equation}\label{eq:pair-discrepancy-row}
\boxed{\begin{aligned}
\mathcal H_{P,N}(s)-\mathcal H_{D,N}(s)-\mathcal H_{K,N}(s)
=N^{-s}\sum_{k\geqslant1}\int_0^1\varphi(u)\Big(&
(k+u)^{-1/2-s}\,\dd\Delta_{k,N}^{+}(u)\\
&-(k-u)^{-1/2-s}\,\dd\Delta_{k,N}^{-}(u)\Big).
\end{aligned}}
\end{equation}
No prime-pair asymptotic has been inserted: the measures
\(\Delta_{k,N}^{\pm}\) retain the entire discrepancy between the actual
prime-pair counts and their local-density models.
\end{theorem}

\begin{proof}
Take \(\Repart s>1/2\). Expanding the logarithmic derivatives in
\eqref{eq:HP-explicit} and using
\(\overline{P_\chi}=N^{-1/2}\sum_m\Lambda(m)\varphi(m/N)\overline{\chi(m)}\)
give
\[
\mathcal H_{P,N}(s)=\frac1{\sqrt N}
\sum_{\substack{n,m\geqslant1\\(nm,N)=1}}
\frac{\Lambda(n)\Lambda(m)\varphi(m/N)}{n^{1/2+s}}
\bigl(\mathbf 1_{n\equiv m\pmod N}
-\mathbf 1_{n\equiv-m\pmod N}\bigr).
\]
Odd-character orthogonality and absolute convergence justify this
rearrangement. The relation \(n=m\) gives exactly
\(\mathcal H_{D,N}(s)\), since
\(\Phi(m/N)=\sqrt{m/N}\,\varphi(m/N)\). The relation \(m=n+kN\) is
incompatible with \(m<N\) on the support of \(\varphi\). The remaining
relations are \(n=m+kN\) and \(n+m=kN\), which give
\eqref{eq:off-diagonal-series}. This proves
\eqref{eq:HP-minus-HD}. Under \(\GRH(N)\), both sides of
\(\mathcal H_{P,N}-\mathcal H_{D,N}-\mathcal H_{K,N}\) continue to
\(\Repart s>0\), and Proposition \ref{prop:one-step-hardy} yields
\eqref{eq:one-step-off-diagonal}. Taking squared norms proves
\eqref{eq:PD-square} and \eqref{eq:m2-off-diagonal}.

For the last formula, substituting \(u=m/N\) into
\eqref{eq:off-diagonal-series} gives its two arithmetic terms as the
corresponding integrals against the discrete parts of
\(\Delta_{k,N}^{\pm}\), multiplied by \(N^{-s}\). On the other hand,
\eqref{eq:HK-k-series} and \eqref{eq:bk-real} give
\[
\mathcal H_{K,N}(s)=N^{-s}\sum_{k\geqslant1}\mathfrak S(kN)
\int_0^1\varphi(u)\left((k+u)^{-1/2-s}-(k-u)^{-1/2-s}\right)\dd u .
\]
Subtracting this model term proves \eqref{eq:pair-discrepancy-row}.
\end{proof}

Theorem \ref{thm:arithmetic-diagonal-cancellation} reduces the second-energy
question to a uniform Hardy-space estimate for the actual prime-pair
discrepancy row. It also shows why the scalar support calculation is not
enough: after only one Mellin inversion, all difference and sum families
with \(k\geqslant1\) remain visible. The zero expansions below provide an
alternative analytic parametrization, but are no longer needed to perform
the algebraic cancellation of the diagonal term.

The off-diagonal series also admits a complementary rearrangement which
pairs adjacent blocks before any absolute values are taken. For
\(0<r<N\) and \((r,N)=1\), define the signed short-variable kernel
\begin{equation}\label{eq:short-complement-kernel}
\omega_N(r):=\Lambda(r)\varphi(r/N)
-\Lambda(N-r)\varphi(1-r/N),
\qquad
\omega_N(N-r)=-\omega_N(r).
\end{equation}
Let the Goldbach Dirichlet polynomial and the complementary long-variable
series be
\begin{align}
\mathcal G_N(s)
&:=\frac1{\sqrt N}
\sum_{\substack{0<r<N\\(r,N)=1}}
\Lambda(r)\Lambda(N-r)\varphi(r/N)(N-r)^{-1/2-s},
\label{eq:goldbach-dirichlet-polynomial}\\
\mathcal U_N(s)
&:=\frac1{\sqrt N}
\sum_{j\geqslant1}\sum_{\substack{0<r<N\\(r,N)=1}}
\Lambda(jN+r)\omega_N(r)(jN+r)^{-1/2-s} .
\label{eq:long-complement-series}
\end{align}
Both converge absolutely for \(\Repart s>1/2\): the first is finite, and
the second has only finitely many \(r\)'s and a convergent Dirichlet
series in \(j\) for each \(r\).

\begin{theorem}[Adjacent-block complementary rearrangement]
\label{thm:adjacent-complement}
For \(\Repart s>1/2\),
\begin{equation}\label{eq:adjacent-rearrangement}
\boxed{\quad
\mathcal O_N(s)=\mathcal U_N(s)-\mathcal G_N(s),
\qquad
\mathcal U_N(s)=\mathcal H_{P,N}(s)-\mathcal H_{D,N}(s)
+\mathcal G_N(s).\quad}
\end{equation}
Moreover, with \(n_{j,r}=jN+r\) and \(q_{j,r}=(j+1)N-r\),
\begin{equation}\label{eq:antisymmetric-long-row}
\boxed{\quad
\mathcal U_N(s)=\frac1{2\sqrt N}
\sum_{\substack{0<r<N\\(r,N)=1}}\omega_N(r)
\sum_{j\geqslant1}
\left(\frac{\Lambda(n_{j,r})}{n_{j,r}^{1/2+s}}
-\frac{\Lambda(q_{j,r})}{q_{j,r}^{1/2+s}}\right).\quad}
\end{equation}
Equivalently, each summand in the inner sum splits as
\begin{equation}\label{eq:complement-fluctuation-smooth}
\bigl(\Lambda(n_{j,r})-\Lambda(q_{j,r})\bigr)n_{j,r}^{-1/2-s}
+\Lambda(q_{j,r})
\bigl(n_{j,r}^{-1/2-s}-q_{j,r}^{-1/2-s}\bigr).
\end{equation}
Thus the first part isolates the fluctuation between the two
complementary long variables, while the second contains only a smooth
finite difference of Dirichlet weights.

Under \(\GRH(N)\), put
\[
\mathsf u_N:=\frac{\mathcal U_N}{1+s},
\qquad
\mathsf h_N:=\frac{\mathcal G_N+\mathcal H_{K,N}}{1+s}.
\]
These formulas define vectors in \(H_N\) by analytic continuation, and
\begin{equation}\label{eq:long-row-orthogonal}
\boxed{\quad
T_Nv_N=\mathsf u_N-\mathsf h_N,
\qquad
\langle\mathsf u_N,v_N\rangle_{H_N}=0,
\qquad
\langle\mathsf h_N,v_N\rangle_{H_N}=-m_{N,1}.\quad}
\end{equation}
Consequently, if
\(\mathsf h_N^\perp:=(I-P_{v_N})\mathsf h_N\), then
\begin{equation}\label{eq:long-row-energy}
\boxed{\quad
m_{N,2}=\frac{m_{N,1}^2}{Q_N}
+\left\|\mathsf u_N-\mathsf h_N^\perp\right\|_{H_N}^2 .\quad}
\end{equation}
Hence the complementary long-variable row can cancel only in
\(v_N^\perp\); it cannot cancel the scalar Goldbach discrepancy.
\end{theorem}

\begin{proof}
On the support of \(\varphi\), every short variable in
\eqref{eq:off-diagonal-series} lies between \(0\) and \(N\). In the
difference family, write \(n=kN+m=jN+r\), with \(j=k\) and \(r=m\). In
the sum family, the \(k=1\) terms are exactly
\(-\mathcal G_N(s)\). For \(k\geqslant2\), put \(j=k-1\) and \(r=N-m\).
Then the long variable is again
\[
kN-m=(j+1)N-(N-r)=jN+r,
\]
and its short-variable coefficient is
\(-\Lambda(N-r)\varphi(1-r/N)\). Combining it with the difference term
having the same \(j,r\) gives \(\omega_N(r)\). Absolute convergence
justifies this bijective rearrangement and proves the first identity in
\eqref{eq:adjacent-rearrangement}; the second follows from
\eqref{eq:HP-minus-HD}.

For \eqref{eq:antisymmetric-long-row}, apply \(r\mapsto N-r\) to
\eqref{eq:long-complement-series}. Since
\(\omega_N(N-r)=-\omega_N(r)\) and \(jN+N-r=q_{j,r}\), the transformed
series is the negative of the second expression inside the average.
Averaging the original and transformed forms gives
\eqref{eq:antisymmetric-long-row}. The algebraic split
\eqref{eq:complement-fluctuation-smooth} is immediate.

Under \(\GRH(N)\), the second identity in
\eqref{eq:adjacent-rearrangement} expresses \(\mathcal U_N\) as the sum
of the continued row \(\mathcal H_{P,N}-\mathcal H_{D,N}\) and a finite
Dirichlet polynomial. Thus \(\mathcal U_N\) continues to
\(\Repart s>0\), and division by \(1+s\) defines an element of \(H_N\).
The displayed series on the Hardy boundaries is not assumed to converge
termwise; the vector is defined by this continuation.

For the scalar pairing, work first in the absolute-convergence domain
and use \((1+s)^{-1}=\int_0^\infty e^{-(1+s)y}\,\dd y\). A term carrying
\(n^{-s}/(1+s)\) has Laplace support contained in
\(\tau\leqslant-\log n\). Every long variable in
\eqref{eq:long-complement-series} satisfies \(n=jN+r>N\). On the support
of \(V(e^{-\tau}/N)\) one has \(0<e^{-\tau}/N<1\), whereas the Laplace
support just displayed forces \(e^{-\tau}/N\geqslant(n/N)e^y>1\) for
\(y>0\). The scalar support functional therefore annihilates every term.
Absolute convergence justifies summation, and analytic continuation of
the continued Hardy vector gives
\(\langle\mathsf u_N,v_N\rangle=0\) on the boundary. The vector identity
in \eqref{eq:long-row-orthogonal} follows from
\eqref{eq:one-step-off-diagonal} and
\eqref{eq:adjacent-rearrangement}. Taking its pairing with \(v_N\) and
using \(m_{N,1}=\langle T_Nv_N,v_N\rangle\) give the last pairing.

Finally, the orthogonal projection formula yields
\[
\mathsf h_N=-\frac{m_{N,1}}{Q_N}v_N+\mathsf h_N^\perp,
\qquad
T_Nv_N=\frac{m_{N,1}}{Q_N}v_N
+(\mathsf u_N-\mathsf h_N^\perp).
\]
The second vector is orthogonal to \(v_N\), because both
\(\mathsf u_N\) and \(\mathsf h_N^\perp\) are. Taking squared norms
proves \eqref{eq:long-row-energy}.
\end{proof}

The value of this rearrangement is that it retains signs between
adjacent arithmetic blocks. In particular, the finite difference in
\eqref{eq:complement-fluctuation-smooth} supplies an extra smooth
long-variable comparison, but the complementary-prime fluctuation in
the first part has not been estimated uniformly in \(N\). Accordingly,
\eqref{eq:antisymmetric-long-row}--\eqref{eq:long-row-energy} identify
the signed cancellation mechanism precisely; they do not by themselves
improve the uniform bound \(m_{N,2}=O_\varphi(L^3)\).

The model row has a useful arithmetic series. Put
\[
\mathbb S_N(w):=\sum_{k\geqslant1}\mathfrak S(kN)k^{-w},
\]
and let
\[
K_-(s,z)=B(1/2-s,s+z)+B(1/2-z,s+z)-B(1/2-s,1/2-z),
\]
where \(B\) is Euler's Beta function. The continued-model definition gives
\[
\mathcal H_{K,N}(s)=\frac{N^{-s}}{2\pi i}
\int_{(\sigma)}\Phit(z)\mathbb S_N(s+z)K_-(s,z)\,\dd z .
\]
Moving the contour in \(w=s+z\) to \(\Repart w>1\) and expanding \(\mathbb S_N\) give the pre-continuation series
\begin{equation}\label{eq:HK-k-series}
\boxed{\quad
\mathcal H_{K,N}(s)=\sum_{k\geqslant1}\mathfrak S(kN)(kN)^{-s}b_k(s),
\qquad
b_k(s):=\frac1{2\pi i}\int_{(\sigma)}
\Phit(z)k^{-z}K_-(s,z)\,\dd z ,\quad}
\end{equation}
in the domain where \(\Repart(s+z)>1\) and the Beta factors satisfy the same absolute-convergence conditions. The coefficients have a real Euler-integral form which supplies the additional decay needed on the Hardy boundary itself.

\begin{theorem}[Euler inversion and absolute Beta-tail convergence]\label{thm:beta-tail}
For every \(k\geqslant1\), the coefficient \(b_k\) extends to an entire function and satisfies
\begin{equation}\label{eq:bk-real}
\boxed{\quad
b_k(s)=k^{-1/2}\int_{0}^{\infty}\varphi(u)
\left((1+u/k)^{-1/2-s}-(1-u/k)^{-1/2-s}\right)\,\dd u .\quad}
\end{equation}
The integrand is supported on \(u\in[1/3,2/3]\). Uniformly for \(0\leqslant\Repart s\leqslant1/8\),
\begin{equation}\label{eq:bk-bound}
|b_k(s)|\leqslant C_\varphi(1+|s|)k^{-3/2},
\end{equation}
and, more precisely,
\begin{equation}\label{eq:bk-asymptotic}
b_k(s)=-(1+2s)c_{\varphi,1}k^{-3/2}
+O_\varphi\!\left((1+|s|)^3k^{-7/2}\right),
\qquad c_{\varphi,1}:=\int_0^\infty\varphi(u)u\,\dd u .
\end{equation}
Consequently, the series in \eqref{eq:HK-k-series} converges absolutely and locally uniformly for \(0<\Repart s\leqslant1/8\), including both Hardy boundaries \(s=x+it\), \(x\in\{\alpha_N,\beta\}\). Thus it represents the continued model row there by ordinary absolute convergence.
\end{theorem}
\begin{proof}
Use Euler's integrals for the three Beta factors and invert the \(z\)-Mellin transform term by term. The first difference family contributes
\[
\int_0^\infty r^{-1/2-s}(1+r)^{-1/2}\Phi(k(1+r))\,\dd r,
\]
which is zero because \(k(1+r)\geqslant1\), whereas \(\Phi\) is supported in \([1/3,2/3]\). The second difference family and the sum family give, respectively,
\[
\int_0^\infty r^{-1/2}(1+r)^{-1/2-s}\Phi(kr)\,\dd r,
\qquad
\int_0^1 r^{-1/2}(1-r)^{-1/2-s}\Phi(kr)\,\dd r ,
\]
after putting \(r=1-x\) in the latter. On their common support \(kr\leqslant2/3\), the two integrals combine as
\[
b_k(s)=\int_0^1r^{-1/2}\Phi(kr)
\left((1+r)^{-1/2-s}-(1-r)^{-1/2-s}\right)\,\dd r .
\]
The substitution \(u=kr\), together with \(u^{-1/2}\Phi(u)=\varphi(u)\), gives \eqref{eq:bk-real}. Its right side is entire in \(s\).

For \(a=1/2+s\) and \(0\leqslant r\leqslant2/3\), write
\[
(1+r)^{-a}-(1-r)^{-a}
=-a\int_{-r}^{r}(1+y)^{-a-1}\,\dd y .
\]
When \(0\leqslant\Repart s\leqslant1/8\), the integrand has modulus at most \(C|a|\), which proves \eqref{eq:bk-bound}. Taylor expansion at \(r=0\) gives the same difference as \(-2ar+O((1+|a|)^3r^3)\), and substitution into \eqref{eq:bk-real} proves \eqref{eq:bk-asymptotic}.

Finally, multiplicativity of the singular series and Mertens' product estimate give
\[
\mathfrak S(kN)\ll \mathfrak S(N)\log\log(k+3)
\ll(\log\log N)\log\log(k+3).
\]
Combining this with \eqref{eq:bk-bound} majorizes the \(k\)-th summand in \eqref{eq:HK-k-series} by a constant times
\[
(1+|s|)(\log\log N)\log\log(k+3)k^{-3/2-\Repart s},
\]
whose sum over \(k\) converges uniformly on the stated strip.
\end{proof}

\begin{corollary}[Uniform model-row energy]\label{cor:model-energy}
For \(x\in\{\alpha_N,\beta\}\) and \(t\in\mathbb R\),
\begin{equation}\label{eq:HK-vertical}
\mathcal H_{K,N}(x+it)
\ll_\varphi \mathfrak S(N)N^{-x}(1+|t|)^{1/2-x}.
\end{equation}
Consequently,
\begin{equation}\label{eq:JKK-uniform}
\boxed{\quad
J_{KK}(N)=\|\mathfrak k_N\|_{H_N}^2
\ll_\varphi \mathfrak S(N)^2\log N
\ll_\varphi(\log N)(\log\log N)^2 .\quad}
\end{equation}
\end{corollary}
\begin{proof}
For fixed \(x\in[0,1/8]\), write the two summands in \eqref{eq:bk-real} as integrals of
\[
\varphi(u)(1\pm u/k)^{-1/2-x}e^{-it\log(1\pm u/k)} .
\]
The amplitudes and all their \(u\)-derivatives are bounded uniformly in \(k\), while the phase derivatives have size comparable to \(k^{-1}\) on \(1/3\leqslant u\leqslant2/3\). Non-stationary phase therefore gives, for every fixed integer \(A\geqslant2\),
\begin{equation}\label{eq:bk-nonstationary}
|b_k(x+it)|\ll_A k^{-1/2}(k/|t|)^A
\qquad(|t|\geqslant1).
\end{equation}
Use \eqref{eq:bk-nonstationary} for \(k\leqslant|t|\) and \eqref{eq:bk-bound} for \(k\geqslant|t|\).

The local Euler factors of the singular series also give the uniform mean-value estimate
\begin{equation}\label{eq:singular-mean}
\sum_{k\leqslant K}\mathfrak S(kN)\ll \mathfrak S(N)K .
\end{equation}
Indeed, \(\mathfrak S(kN)/\mathfrak S(N)\) is a multiplicative function whose value at a prime power is either \(1\) or \((p-1)/(p-2)\); expanding its local factors as a divisor sum and summing over \(k\) proves \eqref{eq:singular-mean}. Partial summation with exponents \(A-1/2-x\) and \(-3/2-x\), respectively, now yields
\[
\sum_{k\leqslant|t|}\mathfrak S(kN)k^{-x}|b_k(x+it)|
\ll_A\mathfrak S(N)|t|^{1/2-x}
\]
and
\[
\sum_{k\geqslant|t|}\mathfrak S(kN)k^{-x}|b_k(x+it)|
\ll\mathfrak S(N)|t|^{1/2-x}.
\]
The range \(|t|\leqslant1\) follows directly from \eqref{eq:bk-bound}. Including the factor \(N^{-x}\) proves \eqref{eq:HK-vertical}.

Finally, the two-boundary Hardy formula gives
\[
J_{KK}\ll_\varphi\mathfrak S(N)^2
\sum_{x\in\{\alpha_N,\beta\}}N^{-2x}
\int_{\mathbb R}(1+|t|)^{-1-2x}\,\dd t
\ll_\varphi\mathfrak S(N)^2(\alpha_N^{-1}+\beta^{-1}),
\]
which is \eqref{eq:JKK-uniform}.
\end{proof}

In particular, the higher-row tail is generally nonzero, as shown by \eqref{eq:bk-asymptotic}, but its analytic continuation is now completely explicit. Termwise insertion into the Hardy pairing is also justified: for every odd \(\chi\),
\begin{equation}\label{eq:k-coefficient-series}
\boxed{\quad
\mathfrak k_\chi(N)=
\sum_{k\geqslant1}\mathfrak S(kN)
\sum_{x\in\{\alpha_N,\beta\}}(kN)^{-x}
\int_{\mathbb R}\frac{g_\chi(x+it)(kN)^{it}
\overline{b_k(x+it)}}{|1+x+it|^2}\,\dd t .\quad}
\end{equation}
Indeed, \eqref{eq:bk-bound}, the bound \(g_\chi(x+it)\ll\log^2(N(|t|+2))\), and the singular-series majorant make the iterated \(k\)-sum and \(t\)-integral absolutely convergent. Hence \(\mathfrak k_\chi=\mathfrak k_{\chi,1}+\mathfrak k_{\chi,\geqslant2}\) is an ordinary absolutely convergent decomposition, with no uncontrolled continuation tail.

We now insert the actual zero phases. Under \(\GRH(N)\), define the absolutely convergent sums
\[
Z_{\chi,N}:=\sum_{\gamma_\chi}N^{i\gamma_\chi}\Phit(i\gamma_\chi),
\qquad
\mathcal Z_N(s):=\frac1M\sum_{\chi\in\cX}
\overline{Z_{\chi,N}}\,g_\chi(s),
\]
and put
\[
\mathfrak z_N=\frac{\mathcal Z_N}{1+s},\qquad
\mathfrak d_N=\mathfrak h_{D,N},\qquad
\mathfrak k_N=\mathfrak h_{K,N}.
\]

\begin{theorem}[Oscillatory one-step residual energy]\label{thm:zero-one-step}
Uniformly in \(N\) satisfying \(\GRH(N)\),
\begin{equation}\label{eq:zero-one-step-error}
\boxed{\quad
\left\|T_Nv_N-(\mathfrak z_N-\mathfrak d_N-\mathfrak k_N)\right\|_{H_N}
=O_\varphi\!\left(N^{-1/2}(\log N)^3\right),\quad}
\end{equation}
and
\begin{equation}\label{eq:zero-m2-error}
\boxed{\quad
m_{N,2}=\|\mathfrak z_N-\mathfrak d_N-\mathfrak k_N\|_{H_N}^2
+O_\varphi\!\left(N^{-1/2}(\log N)^5\right).\quad}
\end{equation}
More precisely,
\begin{align}
J_{PP}&=\|\mathfrak z_N\|^2+O_\varphi(N^{-1/2}(\log N)^5),
\label{eq:JPP-zero}\\
J_{PD}&=\langle\mathfrak z_N,\mathfrak d_N\rangle
 +O_\varphi(N^{-1/2}(\log N)^5),
\label{eq:JPD-zero}\\
J_{PK}&=\langle\mathfrak z_N,\mathfrak k_N\rangle
 +O_\varphi(N^{-1/2}(\log N)^5).
\label{eq:JPK-zero}
\end{align}
Thus both cross terms involving the character component in \eqref{eq:m2-cross} have zero-sum forms with a negligible explicit-formula error.
\end{theorem}
\begin{proof}
Lemma \ref{lem:smooth-explicit} gives
\(P_\chi=-Z_{\chi,N}+e_{\chi,N}\), where
\(e_{\chi,N}=O_\varphi(N^{-1/2}(\log N)^2)\) uniformly in \(\chi\). By \eqref{eq:HP-explicit},
\[
\mathcal H_{P,N}=\mathcal Z_N+\mathcal E_N,
\qquad
\mathcal E_N(s):=-\frac1M\sum_{\chi\in\cX}
\overline{e_{\chi,N}}\,g_\chi(s).
\]
The averaged logarithmic-derivative estimate in \cite{LiLiu2026} states
\[
\frac1M\sum_{\chi\in\cX}\left\|\frac{g_\chi}{1+s}\right\|_{H_N}^2
=O((\log N)^2).
\]
Consequently, Cauchy--Schwarz yields
\begin{equation}\label{eq:character-error-row}
\left\|\frac{\mathcal E_N}{1+s}\right\|_{H_N}
\leqslant \max_\chi|e_{\chi,N}|
\left(\frac1M\sum_\chi\left\|\frac{g_\chi}{1+s}\right\|_{H_N}^2\right)^{1/2}
=O_\varphi(N^{-1/2}(\log N)^3).
\end{equation}
This proves \eqref{eq:zero-one-step-error}. The three component operators have norm \(O((\log N)^2)\), and \(Q_N=O(1)\); hence all the one-step vectors above have norm \(O((\log N)^2)\). Expanding the relevant inner products and using \eqref{eq:character-error-row} gives the remaining four displays.
\end{proof}

The cross terms now have fully explicit oscillatory bilinear forms. Define
\[
\mathfrak d_{\chi,n}(N):=
\left\langle\frac{g_\chi}{1+s},\frac{n^{-s}}{1+s}\right\rangle_{H_N},
\qquad
\mathfrak k_{\chi}(N):=
\left\langle\frac{g_\chi}{1+s},\mathfrak h_{K,N}\right\rangle_{H_N}.
\]
The second pairing may be written either as the single-contour integral obtained from \eqref{eq:one-step-H} or through the absolutely convergent series \eqref{eq:k-coefficient-series}. The boundary definition of the Hardy inner product also evaluates these coefficients as oscillatory integrals:
\begin{align}
\mathfrak d_{\chi,n}(N)
&=\sum_{x\in\{\alpha_N,\beta\}}n^{-x}
\int_{\mathbb R}\frac{g_\chi(x+it)n^{it}}{|1+x+it|^2}\,\dd t,
\label{eq:d-coefficient-boundary}\\
\mathfrak k_\chi(N)
&=\sum_{x\in\{\alpha_N,\beta\}}
\int_{\mathbb R}\frac{g_\chi(x+it)
\overline{\mathcal H_{K,N}(x+it)}}{|1+x+it|^2}\,\dd t .
\label{eq:k-coefficient-boundary}
\end{align}
In particular, summing \eqref{eq:d-coefficient-boundary} over the diagonal indices gives
\begin{equation}\label{eq:diagonal-boundary-pairing}
\sum_{(n,N)=1}\frac{\Lambda(n)^2}{n}\Phi(n/N)
\mathfrak d_{\chi,n}(N)
=\sum_{x\in\{\alpha_N,\beta\}}
\int_{\mathbb R}\frac{g_\chi(x+it)\mathcal H_{D,N}(x-it)}
{|1+x+it|^2}\,\dd t .
\end{equation}
Thus one may either retain the finite diagonal sum, with its explicit factors \(n^{it}\), or first evaluate that sum and then study the boundary oscillatory integral.

\begin{corollary}[Zero--diagonal and zero--model pairings]\label{cor:zero-pairings}
With error \(O_\varphi(N^{-1/2}(\log N)^5)\), \(J_{PD}\) equals
\begin{equation}\label{eq:JPD-pairing}
\frac1M\sum_{\chi\in\cX}\sum_{\gamma_\chi}
\sum_{(n,N)=1}
\frac{\Lambda(n)^2}{n}\Phi(n/N)\,
\mathfrak d_{\chi,n}(N)\,
N^{-i\gamma_\chi}\overline{\Phit(i\gamma_\chi)},
\end{equation}
and
\begin{equation}\label{eq:JPK-pairing}
\boxed{\quad
J_{PK}=\frac1M\sum_{\chi\in\cX}\sum_{\gamma_\chi}
\mathfrak k_{\chi}(N)\,
N^{-i\gamma_\chi}\overline{\Phit(i\gamma_\chi)}
+O_\varphi(N^{-1/2}(\log N)^5).\quad}
\end{equation}
The \(n\)-sum is finite and both zero sums are absolutely convergent.
\end{corollary}
\begin{proof}
Insert \eqref{eq:HD-explicit} into \eqref{eq:JPD-zero} and the definition of \(\mathfrak k_\chi\) into \eqref{eq:JPK-zero}. Fubini's theorem is justified by finiteness of the \(n\)-sum and absolute convergence of the zero sums.
\end{proof}

A character-averaged Hardy--Cauchy--Schwarz estimate controls both cross pairings uniformly.

\begin{proposition}[Uniform character-averaged cross-energy bounds]
\label{prop:cross-energy-character-average}
Let \(\mathfrak h_{X,N}\in H_N\), and define
\[
c_{\chi,X}:=\left\langle\frac{g_\chi}{1+s},\mathfrak h_{X,N}\right\rangle_{H_N}.
\]
The averaged logarithmic-derivative estimate gives
\begin{equation}\label{eq:cross-coefficient-ms}
\frac1M\sum_{\chi\in\cX}|c_{\chi,X}|^2
\ll L^2\|\mathfrak h_{X,N}\|_{H_N}^2 .
\end{equation}
Consequently,
\begin{equation}\label{eq:JPD-uniform-improved}
\boxed{\quad J_{PD}=O_\varphi(L^{5/2})\quad}
\end{equation}
and
\begin{equation}\label{eq:JPK-uniform-improved}
\boxed{\quad J_{PK}=O_\varphi(\mathfrak S(N)L^2)
=O_\varphi(L^2\log\log N).\quad}
\end{equation}
\end{proposition}
\begin{proof}
Hardy--Cauchy--Schwarz gives
\[
|c_{\chi,X}|\leqslant
\left\|\frac{g_\chi}{1+s}\right\|_{H_N}
\|\mathfrak h_{X,N}\|_{H_N}.
\]
Squaring and averaging over \(\chi\), then inserting the averaged estimate used in \eqref{eq:character-error-row}, proves \eqref{eq:cross-coefficient-ms}.

Lemma \ref{lem:smooth-explicit} gives \(Z_{\chi,N}=-P_\chi+e_{\chi,N}\) with \(e_{\chi,N}=O_\varphi(N^{-1/2}L^2)\). Hence
\[
\frac1M\sum_{\chi\in\cX}|Z_{\chi,N}|^2
\leqslant2P(N)+O_\varphi(N^{-1}L^4)
=O_\varphi(L).
\]
Applying Cauchy--Schwarz in \(\chi\) therefore yields
\[
\frac1M\sum_{\chi\in\cX}\overline{Z_{\chi,N}}\,c_{\chi,X}
=O_\varphi\!\left(L^{3/2}\|\mathfrak h_{X,N}\|_{H_N}\right).
\]
The errors in \eqref{eq:JPD-pairing} and \eqref{eq:JPK-pairing} are \(O_\varphi(N^{-1/2}L^5)\). For \(X=D\), Proposition \ref{prop:diagonal-model-energy} gives
\(\|\mathfrak h_{D,N}\|=J_{DD}^{1/2}=O_\varphi(L)\). For \(X=K\), Corollary \ref{cor:model-energy} gives
\(\|\mathfrak h_{K,N}\|=J_{KK}^{1/2}
=O_\varphi(\mathfrak S(N)L^{1/2})\). These prove \eqref{eq:JPD-uniform-improved} and \eqref{eq:JPK-uniform-improved}.
\end{proof}

Formula \eqref{eq:JPD-pairing} is a finite diagonal-prime pairing against an oscillatory zero sum, while \eqref{eq:JPK-pairing} pairs the same phases with the Beta row. The scalar Beta--Mellin evaluation behind \(m_{N,1}\) retains only \(k=1\), because the auxiliary convolution weight vanishes at every integer \(k\geqslant2\). The one-step energy has no such scalar vanishing: \eqref{eq:bk-asymptotic} shows that the higher-row tail is generally present. Nevertheless, Theorem \ref{thm:beta-tail} makes its continuation absolute, and \eqref{eq:k-coefficient-series} gives the corresponding termwise Hardy coefficients. Proposition \ref{prop:cross-energy-character-average} supplies uniform coarse envelopes for both oscillatory averages; any further improvement must exploit cancellation inside the coefficients \(c_{\chi,X}\), rather than their Hardy norms alone.

\subsection{Residue evaluation and the two-zero kernel}
We now evaluate \eqref{eq:diagonal-boundary-pairing} after inserting the paired Hadamard expansion. First, the diagonal row has a uniform pointwise bound on every right half-plane.

\begin{lemma}[Uniform diagonal-row size]\label{lem:HD-uniform}
For \(\Repart s\geqslant0\),
\begin{equation}\label{eq:HD-uniform}
\mathcal H_{D,N}(s)=O_\varphi(\log N).
\end{equation}
\end{lemma}
\begin{proof}
The fixed support of \(\Phi\) restricts the sum to an interval \(aN\leqslant n\leqslant bN\) with \(0<a<b<1\). Once \(aN>1\), we have \(n^{-\Repart s}\leqslant1\) uniformly for \(\Repart s\geqslant0\). It therefore suffices to bound the unweighted dyadic sum. Since \(\Lambda(n)\leqslant\log N\) on the support,
\[
\sum_{aN\leqslant n\leqslant bN}\frac{\Lambda(n)^2}{n}
\leqslant \log N\sum_{aN\leqslant n\leqslant bN}\frac{\Lambda(n)}{n}
=O(\log N),
\]
by Chebyshev's estimate and partial summation. The implied constant depends only on \(a,b\).
\end{proof}

For the primitive character inducing \(\chi\), the paired Hadamard expansion in \cite{LiLiu2026} reads
\begin{equation}\label{eq:paired-hadamard}
Z_\chi^{\mathrm H}(s):=
\sum_{\lambda_\chi}\left(
\frac1{s-i\lambda_\chi}-\frac1{3/2-i\lambda_\chi}\right),
\qquad \Repart s>0,
\end{equation}
where \(\lambda_\chi\) runs over the same ordinates \(\gamma_\chi\), and the series converges absolutely and locally uniformly. Put \(R_\chi:=g_\chi-Z_\chi^{\mathrm H}\). This remainder is the explicit combination of the value at \(2\), a Gamma-factor difference, and the finitely many imprimitive Euler factors; it contains no nontrivial-zero pole. Define
\[
\mathfrak D_{\chi,N}:=
\sum_{(n,N)=1}\frac{\Lambda(n)^2}{n}\Phi(n/N)
\mathfrak d_{\chi,n}(N),
\]
and, for \(x>0\) and real \(\lambda\),
\begin{equation}\label{eq:two-zero-kernel}
\boxed{\quad
\mathfrak R_{x,N}(\lambda):=
2\pi\frac{\mathcal H_{D,N}(2x-i\lambda)}
{(1+i\lambda)(1+2x-i\lambda)}
-\frac{5\pi}{2(1+x)}
\frac{\mathcal H_{D,N}(1+2x)}
{(1+i\lambda)(3/2-i\lambda)} .\quad}
\end{equation}

\begin{theorem}[Exact smooth-plus-two-zero decomposition]\label{thm:two-zero-kernel}
For every odd \(\chi\),
\begin{equation}\label{eq:smooth-two-zero}
\boxed{\quad
\mathfrak D_{\chi,N}
=\sum_{x\in\{\alpha_N,\beta\}}
\int_{\mathbb R}\frac{R_\chi(x+it)\mathcal H_{D,N}(x-it)}
{|1+x+it|^2}\,\dd t
+\sum_{x\in\{\alpha_N,\beta\}}
\sum_{\lambda_\chi}\mathfrak R_{x,N}(\lambda_\chi).\quad}
\end{equation}
The second sum is absolutely convergent, and
\begin{equation}\label{eq:R-kernel-size}
\mathfrak R_{x,N}(\lambda)
=O_\varphi\!\left(\frac{\log N}{1+\lambda^2}\right)
\qquad(x\in\{\alpha_N,\beta\}).
\end{equation}
\end{theorem}
\begin{proof}
Insert \(g_\chi=R_\chi+Z_\chi^{\mathrm H}\) into \eqref{eq:diagonal-boundary-pairing}. For one paired zero summand, the required scalar integrals are
\begin{align}
\int_{\mathbb R}\frac{n^{it}\,\dd t}
{(x+i(t-\lambda))|1+x+it|^2}
&=\frac{2\pi n^{i\lambda-x}}
{(1+i\lambda)(1+2x-i\lambda)}
-\frac{\pi n^{-(1+x)}}{(1+x)(1+i\lambda)},
\label{eq:pole-residue}\\
\int_{\mathbb R}\frac{n^{it}\,\dd t}{|1+x+it|^2}
&=\frac{\pi}{1+x}n^{-(1+x)} .
\label{eq:constant-residue}
\end{align}
Indeed, \(n>1\), so the contour can be closed in the upper half-plane. The poles are \(t=\lambda+ix\) and \(t=i(1+x)\) in the first integral, and only the latter pole in the second. Their residues give the two displayed identities.

Multiply the paired result by \(n^{-x}\), then by \(\Lambda(n)^2\Phi(n/N)/n\), and sum over \(n\). The first term produces \(\mathcal H_{D,N}(2x-i\lambda)\), and the remaining terms produce \(\mathcal H_{D,N}(1+2x)\). Finally,
\[
\frac1{1+i\lambda}+\frac1{3/2-i\lambda}
=\frac{5/2}{(1+i\lambda)(3/2-i\lambda)},
\]
which gives exactly \eqref{eq:two-zero-kernel}. The paired Hadamard summand and the zero-count estimate justify termwise integration; after evaluation, the denominators in \eqref{eq:two-zero-kernel} decay like \(\lambda^{-2}\), so the zero sum is absolute. Lemma \ref{lem:HD-uniform} gives \eqref{eq:R-kernel-size}.
\end{proof}

Combining Theorem \ref{thm:two-zero-kernel} with Corollary \ref{cor:zero-pairings} gives
\begin{equation}\label{eq:JPD-sm-zz}
\boxed{\quad
J_{PD}=J_{PD}^{\mathrm{sm}}+J_{PD}^{\mathrm{zz}}
+O_\varphi(N^{-1/2}(\log N)^5),\quad}
\end{equation}
where
\[
J_{PD}^{\mathrm{sm}}:=\frac1M
\sum_{\chi\in\cX}\sum_{\gamma_\chi}
N^{-i\gamma_\chi}\overline{\Phit(i\gamma_\chi)}
\sum_{x\in\{\alpha_N,\beta\}}
\int_{\mathbb R}\frac{R_\chi(x+it)\mathcal H_{D,N}(x-it)}
{|1+x+it|^2}\,\dd t
\]
and
\begin{equation}\label{eq:JPD-two-zero}
\boxed{\quad
J_{PD}^{\mathrm{zz}}:=\frac1M
\sum_{\chi\in\cX}\sum_{\gamma_\chi,\lambda_\chi}
N^{-i\gamma_\chi}\overline{\Phit(i\gamma_\chi)}
\sum_{x\in\{\alpha_N,\beta\}}\mathfrak R_{x,N}(\lambda_\chi).\quad}
\end{equation}
Expanding the first occurrence of \(\mathcal H_{D,N}\) in \eqref{eq:two-zero-kernel} makes every arithmetic phase explicit:
\begin{align}
J_{PD}^{\mathrm{zz}}
={}&\frac{2\pi}{M}\sum_{\chi\in\cX}
\sum_{\gamma_\chi,\lambda_\chi}
\sum_{x\in\{\alpha_N,\beta\}}
\sum_{(n,N)=1}\frac{\Lambda(n)^2}{n^{1+2x}}\Phi(n/N)
\frac{N^{-i\gamma_\chi}\overline{\Phit(i\gamma_\chi)}n^{i\lambda_\chi}}
{(1+i\lambda_\chi)(1+2x-i\lambda_\chi)}
\notag\\
&-\frac{5\pi}{2M}\sum_{\chi\in\cX}
\sum_{\gamma_\chi,\lambda_\chi}
\sum_{x\in\{\alpha_N,\beta\}}
\frac{\mathcal H_{D,N}(1+2x)}{1+x}
\frac{N^{-i\gamma_\chi}\overline{\Phit(i\gamma_\chi)}}
{(1+i\lambda_\chi)(3/2-i\lambda_\chi)} .
\label{eq:double-zero-arithmetic}
\end{align}
All these sums converge absolutely after taking the displayed zero order. It is therefore exact to split \eqref{eq:JPD-two-zero} into the diagonal terms \(\lambda_\chi=\gamma_\chi\) and the off-diagonal terms \(\lambda_\chi\neq\gamma_\chi\). In the first line of \eqref{eq:double-zero-arithmetic}, the diagonal phase simplifies to
\[
N^{-i\gamma_\chi}n^{i\gamma_\chi}=(n/N)^{i\gamma_\chi}.
\]
Thus the equal-ordinate part of that line is a zero-sample of the fixed diagonal Dirichlet polynomial, with no second zero ordinate. The full diagonal contribution is
\[
\frac1M\sum_{\chi\in\cX}\sum_{\gamma_\chi}
N^{-i\gamma_\chi}\overline{\Phit(i\gamma_\chi)}
\sum_{x\in\{\alpha_N,\beta\}}\mathfrak R_{x,N}(\gamma_\chi).
\]
The terms with \(\lambda_\chi\neq\gamma_\chi\) contain the genuine distinct-ordinate phase \(\exp(i\lambda_\chi\log n-i\gamma_\chi\log N)\). After the smooth reduction below, however, the truncated double sum factors into two one-zero sums, so this phase does not by itself impose a zero-pair correlation hypothesis.

\subsection{Smooth reduction of the zero--diagonal correlation}
The diagonal Dirichlet polynomial can itself be removed at polynomially bounded zero heights. Write \(L=\log N\), and let \(\Phit'\) denote the derivative of the Mellin transform. Define
\begin{equation}\label{eq:HD-main}
\mathcal M_N(s):=N^{-s}\left(L\Phit(-s)+\Phit'(-s)\right)
=N^{-s}\int_0^\infty\Phi(v)(L+\log v)v^{-s-1}\,\dd v .
\end{equation}

\begin{lemma}[Smooth approximation of the diagonal row]\label{lem:HD-PNT}
For every fixed \(A,B>0\), uniformly for \(0\leqslant\Repart s\leqslant2\) and \(|\Impart s|\leqslant L^B\),
\begin{equation}\label{eq:HD-PNT}
\mathcal H_{D,N}(s)=\mathcal M_N(s)+O_{\varphi,A,B}(L^{-A}).
\end{equation}
\end{lemma}
\begin{proof}
On the support of the weight, \(\Lambda(n)^2=\Lambda(n)\log n\). Removing the coprimality restriction changes the sum by \(O(N^{-1}L^3)\), since only prime powers whose base divides \(N\) are affected. The zero-free region for the Riemann zeta function and partial summation, applied to the prime-power sum weighted by \(\Lambda(n)\log n\,n^{-s}\), give the main term obtained by replacing the prime counting measure by \(\dd u\). After \(u=Nv\), that main term is
\[
N^{-s}\int_0^\infty\Phi(v)(L+\log v)v^{-s-1}\,\dd v .
\]
For \(|\Impart s|\leqslant L^B\), the classical zero-free-region error is smaller than every fixed power of \(L\); powers of \(|\Impart s|\) occurring in partial summation are absorbed by increasing \(A\). The two integrals in \eqref{eq:HD-main} are respectively \(L\Phit(-s)\) and \(\Phit'(-s)\).
\end{proof}

This approximation also closes the non-oscillatory diagonal--model part of the second energy. Put
\[
\mathcal F_{x,N}(t):=L\Phit(-x-it)+\Phit'(-x-it),
\qquad
\mathcal D_N:=\sum_{x\in\{\alpha_N,\beta\}}N^{-2x}
\int_{\mathbb R}\frac{|\mathcal F_{x,N}(t)|^2}{|1+x+it|^2}\,\dd t .
\]

\begin{proposition}[Reduction of the diagonal--model energies]\label{prop:diagonal-model-energy}
With \(L=\log N\),
\begin{equation}\label{eq:JDD-smooth}
\boxed{\quad
J_{DD}=\mathcal D_N+O_\varphi(L^{-2}),
\qquad J_{DD}=O_\varphi(L^2),\quad}
\end{equation}
and
\begin{equation}\label{eq:JDK-uniform}
\boxed{\quad
J_{DK}\ll_\varphi\mathfrak S(N)L
\ll_\varphi(\log N)(\log\log N).\quad}
\end{equation}
Consequently, the complete diagonal--model contribution satisfies
\begin{equation}\label{eq:DM-combined}
J_{DD}+2\Repart J_{DK}+J_{KK}
=\mathcal D_N+O_\varphi\!\left(\mathfrak S(N)^2L\right),
\end{equation}
and hence
\begin{equation}\label{eq:m2-without-DK}
\boxed{\quad
m_{N,2}=J_{PP}+\mathcal D_N
-2\Repart J_{PD}-2\Repart J_{PK}
+O_\varphi\!\left(\mathfrak S(N)^2L\right).\quad}
\end{equation}
Thus no independent zero-correlation problem remains in \(J_{DD}\), \(J_{DK}\), or \(J_{KK}\).
\end{proposition}
\begin{proof}
For the Hardy boundary formula, first take \(T=L^4\). Lemma \ref{lem:HD-uniform} gives
\[
\int_{|t|>T}\frac{|\mathcal H_{D,N}(x+it)|^2}{|1+x+it|^2}\,\dd t
\ll L^2T^{-1}=L^{-2}.
\]
On \(|t|\leqslant T\), Lemma \ref{lem:HD-PNT} with \(A=4\), \(B=4\) gives
\(\mathcal H_{D,N}=\mathcal M_N+O(L^{-4})\), while both terms are \(O(L)\). Replacing both factors in \(|H_{D,N}|^2\) therefore costs \(O(L^{-3})\) pointwise. Its integral against \(|1+x+it|^{-2}\) is \(O(L^{-2})\), because the denominator integral is \(O((1+x)^{-1})\). Since
\[
|\mathcal M_N(x+it)|^2
=N^{-2x}|\mathcal F_{x,N}(t)|^2,
\]
arbitrary Mellin decay extends the resulting integral to \(\mathbb R\) with a still smaller error. Summing over the two boundaries proves the first part of \eqref{eq:JDD-smooth}. The bound \(J_{DD}=O(L^2)\) follows from
\(\mathcal F_{x,N}(t)\ll_rL(1+|t|)^{-r}\).

For \eqref{eq:JDK-uniform}, use the Hardy boundary pairing directly. Lemma \ref{lem:HD-uniform} and Corollary \ref{cor:model-energy} give
\[
|J_{DK}|\ll_\varphi \mathfrak S(N)L
\sum_{x\in\{\alpha_N,\beta\}}N^{-x}
\int_{\mathbb R}\frac{(1+|t|)^{1/2-x}}{|1+x+it|^2}\,\dd t .
\]
For \(|t|\leqslant1\) the integral is bounded, and for \(|t|\geqslant1\) its integrand is \(O(|t|^{-3/2-x})\), so the full integral is uniformly bounded. This proves \eqref{eq:JDK-uniform}. Finally, Corollary \ref{cor:model-energy} gives \(J_{KK}=O(\mathfrak S(N)^2L)\). Combining this with \eqref{eq:JDD-smooth} and \eqref{eq:JDK-uniform} proves \eqref{eq:DM-combined}, and \eqref{eq:m2-without-DK} follows from \eqref{eq:m2-cross}.
\end{proof}

We first record a coarse but uniform consequence of positivity. It improves
the bound \(m_{N,2}\leqslant Q_N\|T_N\|^2=O(L^4)\) that follows by using only
the full operator norm.

\begin{proposition}[Positive-correlation control of the second energy]
\label{prop:coarse-second-energy}
Under \(\GRH(N)\), with \(L=\log N\),
\begin{equation}\label{eq:JPP-positive-bound}
\boxed{\quad
J_{PP}\leqslant P(N)\|T_{P,N}\|,
\qquad J_{PP}=O_\varphi(L^3).\quad}
\end{equation}
Consequently,
\begin{equation}\label{eq:off-diagonal-coarse}
\left\|\frac{\mathcal O_N(s)}{1+s}\right\|_{H_N}^2
=O_\varphi(L^3),
\end{equation}
and
\begin{equation}\label{eq:m2-coarse}
\boxed{\quad
m_{N,2}=O_\varphi\!\left(L^3+\mathfrak S(N)^2L\right)
=O_\varphi(L^3).\quad}
\end{equation}
These bounds use no zero-pairing or prime-pair discrepancy estimate.
\end{proposition}

\begin{proof}
Let \(F:H_N\to\mathbb C^M\) be the coordinate map
\(Fh=(\langle h,f_\chi\rangle)_{\chi\in\cX}\). Then
\(T_{P,N}=F^*F\), while the Gram matrix in \eqref{eq:JPP-gram} is
\(G_N=FF^*\). Their nonzero eigenvalues agree, so
\(\lambda_{\max}(G_N)=\|T_{P,N}\|\). Since
\(\|\mathsf p_N\|_2^2=MP(N)\), Proposition \ref{prop:second} and
\eqref{eq:JPP-gram} give
\[
J_{PP}=\frac1M\mathsf p_N^*G_N\mathsf p_N
\leqslant\frac1M\lambda_{\max}(G_N)\|\mathsf p_N\|_2^2
=P(N)\|T_{P,N}\|.
\]
The uniform Li--Liu component bound \(\|T_{P,N}\|=O(L^2)\) and
Theorem \ref{thm:P-asymptotic} prove \eqref{eq:JPP-positive-bound}.
By \eqref{eq:PD-square} and the triangle inequality,
\[
\left\|\frac{\mathcal O_N}{1+s}\right\|_{H_N}^2
\leqslant(\sqrt{J_{PP}}+\sqrt{J_{DD}})^2,
\]
so \eqref{eq:off-diagonal-coarse} follows from \eqref{eq:JDD-smooth}.
Similarly, \eqref{eq:m2-off-diagonal} gives
\[
m_{N,2}\leqslant
(\sqrt{J_{PP}}+\sqrt{J_{DD}}+\sqrt{J_{KK}})^2,
\]
and Corollary \ref{cor:model-energy} completes the proof.
\end{proof}

The arithmetic coefficient vector has an exact flat-direction
orthogonality which can be inserted into the Rayleigh quotient before
any spectral estimate. Put
\[
e_N:=M^{-1/2}(1,\dots,1)^*\in\mathbb C^M,
\qquad \Pi_{e,N}:=e_Ne_N^* .
\]

\begin{lemma}[Exact orthogonality to the flat character direction]
\label{lem:flat-character-orthogonality}
With the convention \(\Lambda(1)=0\),
\begin{equation}\label{eq:flat-character-pairing}
\boxed{\quad
\langle\mathsf p_N,e_N\rangle
=-\frac{\sqrt M}{\sqrt N}\Lambda(N-1)\varphi(1-1/N),
\qquad
\frac{|\langle\mathsf p_N,e_N\rangle|}{\|\mathsf p_N\|_2}
=\frac{\Lambda(N-1)|\varphi(1-1/N)|}{\sqrt{N P(N)}} .\quad}
\end{equation}
In particular, \(\langle\mathsf p_N,e_N\rangle=0\) for all sufficiently
large even \(N\). More precisely, this holds as soon as
\(1-1/N\) lies outside the support of \(\varphi\).
\end{lemma}
\begin{proof}
Lemma \ref{lem:odd-orth}, with the roles of the two congruence classes
reversed, gives
\[
\sum_{\chi\in\cX}\chi(n)
=M\bigl(\mathbf 1_{n\equiv1\pmod N}
-\mathbf 1_{n\equiv-1\pmod N}\bigr).
\]
On the support of \(\varphi\), \(0<n<N\), so the two possibilities are
\(n=1\) and \(n=N-1\). Consequently,
\[
\sum_{\chi\in\cX}P_\chi
=-\frac{M}{\sqrt N}\Lambda(N-1)\varphi(1-1/N).
\]
Dividing by \(\sqrt M\) proves the first identity. The second follows
from \(\|\mathsf p_N\|_2^2=MP(N)\). The final assertion is immediate
from the compact support of \(\varphi\) in \((0,1)\).
\end{proof}

The loss in \eqref{eq:JPP-positive-bound} can be isolated as a spectral
mean, rather than hidden in another application of Cauchy--Schwarz.
Diagonalize the positive Gram matrix as
\(G_N=U_N\operatorname{diag}(\lambda_{N,j})U_N^*\), and put
\begin{equation}\label{eq:P-spectral-weights}
w_{P,N}(j):=\frac{|(U_N^*\mathsf p_N)_j|^2}{M},
\qquad
\overline\mu_{P,N}:=\frac{J_{PP}}{P(N)} .
\end{equation}
The finite list \(\lambda_{N,j}\) includes multiplicities and any zero
eigenvalues of \(G_N\); its nonzero part is exactly the nonzero spectrum
of \(T_{P,N}\), with the same multiplicities.

\begin{proposition}[Arithmetic spectral mean and transfer to the second energy]
\label{prop:P-spectral-mean}
Under \(\GRH(N)\),
\begin{equation}\label{eq:P-spectral-mean}
\boxed{\quad
\begin{gathered}
\sum_j w_{P,N}(j)=P(N),\qquad
J_{PP}=\sum_j\lambda_{N,j}w_{P,N}(j)
=P(N)\overline\mu_{P,N},\\
0\leqslant\overline\mu_{P,N}\leqslant\|T_{P,N}\| .
\end{gathered}\quad}
\end{equation}
More generally, for every \(Y>0\),
\begin{equation}\label{eq:P-high-spectral-tail}
J_{PP}\leqslant YP(N)+\|T_{P,N}\|
\sum_{\lambda_{N,j}>Y}w_{P,N}(j).
\end{equation}
If \(\Pi\) is an orthogonal projection with \(\Pi\mathsf p_N=0\), and
\(G_{N,\Pi}:=(I-\Pi)G_N(I-\Pi)\), then
\begin{equation}\label{eq:projected-Gram-Rayleigh}
\boxed{\quad
J_{PP}=\frac1M\mathsf p_N^*G_{N,\Pi}\mathsf p_N
\leqslant P(N)\|G_{N,\Pi}\|.\quad}
\end{equation}
In particular, Lemma \ref{lem:flat-character-orthogonality} gives the
sharper flat-projected bound
\begin{equation}\label{eq:flat-projected-JPP}
\boxed{\quad
J_{PP}\leqslant P(N)\|(I-\Pi_{e,N})G_N(I-\Pi_{e,N})\|
\quad\text{for all sufficiently large }N.\quad}
\end{equation}
If \(1\leqslant B\leqslant2\) and
\(\overline\mu_{P,N}=O_\varphi(L^B)\), then
\begin{equation}\label{eq:spectral-mean-transfer}
\boxed{\quad
J_{PP}=O_\varphi(L^{B+1}),
\qquad
m_{N,2}=O_\varphi(L^{B+1}).\quad}
\end{equation}
In particular, a fixed-power improvement of the present
\(O_\varphi(L^3)\) bound follows from every fixed-power improvement of
the arithmetic spectral mean below its generic \(L^2\) envelope.
\end{proposition}
\begin{proof}
The identities in \eqref{eq:P-spectral-mean} follow immediately from
\eqref{eq:JPP-gram}, \(\|\mathsf p_N\|_2^2=MP(N)\), and equality of the
nonzero eigenvalues of \(G_N\) and \(T_{P,N}\). For
\eqref{eq:P-high-spectral-tail}, use \(\lambda_{N,j}\leqslant Y\) on the
low-eigenvalue part and \(\lambda_{N,j}\leqslant\|T_{P,N}\|\) on the
complement. For \eqref{eq:projected-Gram-Rayleigh}, the condition
\(\Pi\mathsf p_N=0\) gives
\(\mathsf p_N^*G_N\mathsf p_N
=\mathsf p_N^*G_{N,\Pi}\mathsf p_N\), after which the Rayleigh
quotient is bounded by \(\|G_{N,\Pi}\|\). Lemma
\ref{lem:flat-character-orthogonality} supplies
\(\Pi_{e,N}\mathsf p_N=0\), proving \eqref{eq:flat-projected-JPP}.

Now put \(J_{PP}=O_\varphi(L^{B+1})\). Proposition
\ref{prop:diagonal-model-energy}, Corollary \ref{cor:model-energy}, and
Cauchy--Schwarz give
\[
J_{PD}=O_\varphi\!\left(L^{(B+3)/2}\right),
\qquad
J_{PK}=O_\varphi\!\left(\mathfrak S(N)L^{(B+2)/2}\right).
\]
Substituting these estimates and \(J_{DK}=O_\varphi(\mathfrak S(N)L)\)
into \eqref{eq:m2-cross} yields
\[
m_{N,2}\ll_\varphi
L^{B+1}+L^{(B+3)/2}
+\mathfrak S(N)L^{(B+2)/2}
+\mathfrak S(N)^2L .
\]
For \(1\leqslant B\leqslant2\), all exponents on the right are at most
\(B+1\), and \(\mathfrak S(N)=O(\log\log N)\) absorbs the remaining
logarithmic factors. This proves \eqref{eq:spectral-mean-transfer}.
\end{proof}

The flat compression has an exact arithmetic trace, which makes the
spike-versus-bulk alternative quantitative. For
\(\sigma\in\{\pm1\}\), define, initially for \(\Repart s>1/2\),
\[
\mathcal A_{N,\sigma}(s):=
\sum_{\substack{n\geqslant1\\n\equiv\sigma1\pmod N}}
\Lambda(n)n^{-1/2-s},
\qquad
\mathsf a_{N,\sigma}:=\frac{\mathcal A_{N,\sigma}}{1+s}.
\]
Character orthogonality expresses these functions as finite linear
combinations of the \(g_\chi\), so under \(\GRH(N)\) they continue to
\(\Repart s>0\) and define vectors in \(H_N\).

\begin{proposition}[Arithmetic trace slack after flat projection]
\label{prop:flat-trace-slack}
Under \(\GRH(N)\),
\begin{equation}\label{eq:flat-Rayleigh-arithmetic}
\boxed{\quad
e_N^*G_Ne_N=
\|\mathsf a_{N,+}-\mathsf a_{N,-}\|_{H_N}^2 .\quad}
\end{equation}
Moreover, \(G_{N,e}:=(I-\Pi_{e,N})G_N(I-\Pi_{e,N})\) satisfies
\begin{equation}\label{eq:flat-trace}
\operatorname{tr}G_{N,e}
=\operatorname{tr}G_N-e_N^*G_Ne_N
=\frac1M\sum_{\chi\in\cX}
\left\|\frac{g_\chi}{1+s}\right\|_{H_N}^2
-\|\mathsf a_{N,+}-\mathsf a_{N,-}\|_{H_N}^2
\geqslant0.
\end{equation}
Writing \(\mathfrak g_\chi:=g_\chi/(1+s)\) and
\(\overline{\mathfrak g}_N:=M^{-1}\sum_\chi\mathfrak g_\chi
=\mathsf a_{N,+}-\mathsf a_{N,-}\), this is equivalently the
character-row variance
\begin{equation}\label{eq:flat-trace-variance}
\boxed{\quad
\operatorname{tr}G_{N,e}
=\frac1M\sum_{\chi\in\cX}
\|\mathfrak g_\chi-\overline{\mathfrak g}_N\|_{H_N}^2
=\frac1{2M^2}\sum_{\chi,\chi'\in\cX}
\|\mathfrak g_\chi-\mathfrak g_{\chi'}\|_{H_N}^2 .\quad}
\end{equation}
Consequently, for all sufficiently large \(N\),
\begin{equation}\label{eq:flat-trace-JPP}
\boxed{\quad
J_{PP}\leqslant P(N)\operatorname{tr}G_{N,e}
=P(N)\left(\frac1M\sum_{\chi\in\cX}
\left\|\frac{g_\chi}{1+s}\right\|_{H_N}^2
-\|\mathsf a_{N,+}-\mathsf a_{N,-}\|_{H_N}^2\right).\quad}
\end{equation}
In particular, if \(\operatorname{tr}G_{N,e}=O_\varphi(L^B)\) for some
\(1\leqslant B<2\), then \(m_{N,2}=O_\varphi(L^{B+1})\).
\end{proposition}
\begin{proof}
Let \(F:H_N\to\mathbb C^M\) be \(Fh=(\langle h,f_\chi\rangle)_\chi\), so
that \(G_N=FF^*\). Since \(f_\chi=g_\chi/(\sqrt M(1+s))\),
\[
F^*e_N=\frac1M\sum_{\chi\in\cX}\frac{g_\chi}{1+s}
=\mathsf a_{N,+}-\mathsf a_{N,-},
\]
where the second equality uses odd-character orthogonality in the
absolute-convergence domain and then analytic continuation. Taking
squared norms proves \eqref{eq:flat-Rayleigh-arithmetic}.

For every orthogonal projection \(\Pi_e=e_Ne_N^*\),
\[
\operatorname{tr}\bigl((I-\Pi_e)G_N(I-\Pi_e)\bigr)
=\operatorname{tr}G_N-e_N^*G_Ne_N .
\]
Also \(\operatorname{tr}G_N=\sum_\chi\|f_\chi\|^2\), which is the first
sum in \eqref{eq:flat-trace}. Expanding the squared norms around
\(\overline{\mathfrak g}_N\) gives the first identity in
\eqref{eq:flat-trace-variance}; expanding the pairwise squared
differences gives the second. Nonnegativity follows from positivity of
the compression. Finally, \eqref{eq:flat-projected-JPP} and
\(\|G_{N,e}\|\leqslant\operatorname{tr}G_{N,e}\) prove
\eqref{eq:flat-trace-JPP}. The last assertion follows from Proposition
\ref{prop:P-spectral-mean}.
\end{proof}

Thus a flat-spike proof has a precise arithmetic target: it must show
that the squared norm of the difference between the \(+1\) and \(-1\)
residue rows exhausts almost all of the averaged character-row trace.
If the trace slack remains of order \(L^2\), then the trace form of the
flat-projection route cannot lower the present exponent. No asymptotic
relation between the two terms in \eqref{eq:flat-trace} is currently
assumed or proved.

The spectral mean is genuinely new information: it is not controlled by
the coordinate fourth moment \(\CHI(N)\). The following saturation
example makes this logical point sharp, even with the best possible
coordinate inverse participation ratio.

\begin{proposition}[Saturation with perfect coordinate fourth-order delocalization]
\label{prop:P-Rayleigh-saturation}
Let \(M\geqslant1\) and \(P,R>0\). There are a positive definite
\(M\times M\) Gram matrix \(G\) and a real vector \(\mathsf p\) such that
\begin{equation}\label{eq:saturation-data}
\frac1M\sum_{\chi=1}^M|\mathsf p_\chi|^2=P,
\qquad
\frac{\sum_{\chi=1}^M|\mathsf p_\chi|^4}{MP^2}=1,
\qquad
\frac1M\operatorname{tr}G=R\Bigl(1+\frac1M\Bigr),
\qquad
\|G\|=2R,
\end{equation}
but
\begin{equation}\label{eq:saturation-Rayleigh}
\boxed{\quad \frac1M\mathsf p^*G\mathsf p=2PR
=\|G\|\sum_{\chi=1}^M|\mathsf p_\chi|^2/M .\quad}
\end{equation}
For even \(M\), put \(\mathbf e_M=M^{-1/2}(1,\dots,1)^*\). The same
conclusions can additionally be imposed with
\begin{equation}\label{eq:flat-saturation}
\langle\mathsf p,\mathbf e_M\rangle=0,
\qquad
\left\|(I-\mathbf e_M\mathbf e_M^*)G
(I-\mathbf e_M\mathbf e_M^*)\right\|=2R .
\end{equation}
Thus even normalized coordinate fourth-order coherence \(1\), together
with exact orthogonality to the flat direction, is compatible with
complete concentration of the coefficient quadratic form on the highest
Gram eigenvalue, and flat projection need not lower the relevant
compressed operator norm at all.
\end{proposition}
\begin{proof}
For the first construction, let \(u=M^{-1/2}(1,\dots,1)^*\) and define
\[
G=R(I+uu^*),\qquad \mathsf p=\sqrt{MP}\,u .
\]
Then \(Gu=2Ru\), while every vector orthogonal to \(u\) has eigenvalue
\(R\). The diagonal entries of \(G\) are \(R(1+M^{-1})\), and direct
substitution gives every identity in
\eqref{eq:saturation-data}--\eqref{eq:saturation-Rayleigh}.

For \eqref{eq:flat-saturation}, suppose that \(M\) is even and take
\(\mathsf p_\chi=(-1)^\chi\sqrt P\). Then
\(\langle\mathsf p,\mathbf e_M\rangle=0\). Put
\(u=\mathsf p/\sqrt{MP}\) and again define \(G=R(I+uu^*)\). All the
previous identities hold, and \(u\perp\mathbf e_M\). Therefore
\[
(I-\mathbf e_M\mathbf e_M^*)G(I-\mathbf e_M\mathbf e_M^*)
=R(I-\mathbf e_M\mathbf e_M^*)+Ruu^*,
\]
whose eigenvalue in the direction \(u\) is \(2R\), while all orthogonal
directions have eigenvalue at most \(R\). This proves the second norm
identity in \eqref{eq:flat-saturation}.
\end{proof}

Indeed, since the \(G\) in Proposition
\ref{prop:P-Rayleigh-saturation} is positive definite, it can be realized
as the Gram matrix of linearly independent vectors \(f_\chi\) in a
Hilbert space. Solving \(Gc=\mathsf p/\sqrt M\) and putting
\(v_0=\sum_\chi c_\chi f_\chi\) gives
\(\langle f_\chi,v_0\rangle=\mathsf p_\chi/\sqrt M\) and
\(\|v_0\|^2=P/(2R)\). Adding a component orthogonal to their span makes
the total normalization arbitrarily larger, in particular \(O(1)\), without
changing any character coefficient. If \(T_P=F^*F\) is the corresponding
positive operator, then \(\langle T_Pv_0,v_0\rangle=P\) and
\(\|T_Pv_0\|^2=2PR\). One may additionally subtract the abstract scalar
row \((P/Q)v\) with \(Q=\|v\|^2\): its scalar pairing cancels \(P\), while
the remaining squared norm is \(2PR-P^2/Q\). Hence even zero scalar
discrepancy in such a model does not reduce the Rayleigh quotient. This
is an abstract Hilbert-space saturation example, not a construction of
Dirichlet characters or an arithmetic lower bound for the actual
\(J_{PP}\).

Consequently, Theorem \ref{thm:GRH-four}, and even a hypothetical
\(O(1)\) bound for \(\CHI(N)\), cannot by themselves improve
\eqref{eq:JPP-positive-bound}. Likewise, the exact flat orthogonality in
Lemma \ref{lem:flat-character-orthogonality} does not by itself make the
right side of \eqref{eq:flat-projected-JPP} smaller than the \(L^2\)
operator-norm scale: the second part of Proposition
\ref{prop:P-Rayleigh-saturation} saturates that compressed bound while
respecting the same orthogonality. A successful flat-spike argument must
therefore prove separately that the flat direction exhausts the high
arithmetic spectrum and that the compressed bulk has norm
\(O_\varphi(L^B)\) with \(B<2\); neither a positive mean off-diagonal
entry nor a numerical alignment of eigenvectors would establish this.
A genuine reduction below \(O_\varphi(L^3)\) must instead control the
actual Gram-eigenbasis weights in \eqref{eq:P-spectral-weights}, the
compressed Gram norm in \eqref{eq:flat-projected-JPP}, or cancellation
between the arithmetic, diagonal, and model rows after their exact square
completion. The uniform bound proved here remains
\(m_{N,2}=O_\varphi(L^3)\).

We can also isolate the finite Goldbach-scale block in the exact arithmetic
formula. For every \(k\geqslant1\), define the entire function
\begin{equation}\label{eq:k-residual-block}
\mathcal R_{k,N}(s):=N^{-s}\int_0^1\varphi(u)
\left((k+u)^{-1/2-s}\,\dd\Delta_{k,N}^{+}(u)
-(k-u)^{-1/2-s}\,\dd\Delta_{k,N}^{-}(u)\right).
\end{equation}
Separate its model and actual arithmetic parts by putting
\begin{equation}\label{eq:k-arithmetic-model}
\mathcal M_{k,N}(s):=\mathfrak S(kN)(kN)^{-s}b_k(s),
\qquad
\mathcal A_{k,N}(s):=\mathcal R_{k,N}(s)+\mathcal M_{k,N}(s).
\end{equation}
Thus \(\mathcal R_{k,N}=\mathcal A_{k,N}-\mathcal M_{k,N}\), and
\(\mathcal A_{k,N}\) consists exactly of the two discrete prime-pair sums.
Also define
\begin{equation}\label{eq:k-boundary-weight}
\mathcal W_N(k)^2:=(kN)^{-2\alpha_N}+(kN)^{-2\beta}.
\end{equation}
The discrete sums are finite and the model integrals are entire, so each
block is entire. By \eqref{eq:pair-discrepancy-row},
\[
\mathcal H_{P,N}-\mathcal H_{D,N}-\mathcal H_{K,N}
=\sum_{k\geqslant1}\mathcal R_{k,N}
\qquad(\Repart s>1/2).
\]
Under \(\GRH(N)\), put
\[
\mathcal R_{\geqslant2,N}(s):=
\mathcal H_{P,N}(s)-\mathcal H_{D,N}(s)-\mathcal H_{K,N}(s)
-\mathcal R_{1,N}(s),
\]
which continues holomorphically to \(\Repart s>0\). No boundary convergence
of the individual \(k\)-series is being assumed in this definition.

\begin{proposition}[Uniform energy of each fixed block]
\label{prop:k1-block-energy}
Uniformly in \(k\geqslant1\) and even \(N\),
\begin{align}
\left\|\frac{\mathcal A_{k,N}(s)}{1+s}\right\|_{H_N}^2
&\ll_\varphi
\mathfrak S(kN)^2k^{-1}\mathcal W_N(k)^2,
\label{eq:fixed-arithmetic-block}\\
\left\|\frac{\mathcal M_{k,N}(s)}{1+s}\right\|_{H_N}^2
&\ll_\varphi
\mathfrak S(kN)^2k^{-2}\mathcal W_N(k)^2,
\label{eq:fixed-model-block}\\
\left\|\frac{\mathcal R_{k,N}(s)}{1+s}\right\|_{H_N}^2
&\ll_\varphi
\mathfrak S(kN)^2k^{-1}\mathcal W_N(k)^2 .
\label{eq:fixed-residual-block}
\end{align}
In particular,
\begin{equation}\label{eq:k1-block-energy}
\boxed{\quad
\left\|\frac{\mathcal R_{1,N}(s)}{1+s}\right\|_{H_N}^2
=O_\varphi\!\left(\mathfrak S(N)^2\right).\quad}
\end{equation}
Moreover, under \(\GRH(N)\),
\begin{equation}\label{eq:tail-block-splitting}
\boxed{\quad
m_{N,2}=\left\|\frac{\mathcal R_{1,N}(s)+
\mathcal R_{\geqslant2,N}(s)}{1+s}\right\|_{H_N}^2
\leqslant
2\left\|\frac{\mathcal R_{\geqslant2,N}(s)}{1+s}\right\|_{H_N}^2
+O_\varphi\!\left(\mathfrak S(N)^2\right).\quad}
\end{equation}
Thus an \(O(1)\) estimate for the higher-multiplicity tail would already give
\(m_{N,2}=O_\varphi(\mathfrak S(N)^2)\). If in addition the \(k=1\) block
has norm \(o(1)\), then the same conclusion is \(m_{N,2}=O(1)\).
\end{proposition}

\begin{proof}
The two arithmetic sums contain respectively \((m,kN+m)\) and \((m,kN-m)\).
Uniformity in \(k\) follows from the Selberg upper-bound sieve, using the
local factors in Theorem \ref{thm:P-asymptotic}:
\[
\sum_m\Lambda(m)\Lambda(kN\pm m)\varphi(m/N)
\ll_\varphi N\mathfrak S(kN).
\]
Higher prime powers are absorbed by this estimate. On the support of
\(\varphi\), both second arguments are comparable to \(kN\), including when
\(k=1\). Hence, for \(x\in\{\alpha_N,\beta\}\), each arithmetic part is
\[
O_\varphi\!\left(\mathfrak S(kN)N^{-x}k^{-1/2-x}\right),
\]
uniformly in the imaginary part. Its squared Hardy integral is at most a
constant times
\[
\mathfrak S(kN)^2N^{-2x}k^{-1-2x}
\int_{\mathbb R}\frac{\dd t}{|1+x+it|^2}
\leqslant
\pi\mathfrak S(kN)^2k^{-1}(kN)^{-2x}.
\]
Summing over the two boundaries proves \eqref{eq:fixed-arithmetic-block}.

For the model block, put
\[
I_{x,k}:=\int_{\mathbb R}
\frac{|b_k(x+it)|^2}{|1+x+it|^2}\,\dd t .
\]
On \(|t|\leqslant k\), \eqref{eq:bk-bound} gives
\[
\frac{|b_k(x+it)|^2}{|1+x+it|^2}
\ll_\varphi k^{-3}
\frac{(1+|t|)^2}{(1+x)^2+t^2}
\ll_\varphi k^{-3},
\]
whose integral over this interval is \(O(k^{-2})\). On \(|t|>k\),
\eqref{eq:bk-nonstationary} with \(A=2\) gives
\(|b_k(x+it)|\ll k^{3/2}|t|^{-2}\), and hence the integrand is
\(O(k^3|t|^{-6})\); its integral is again \(O(k^{-2})\). Therefore
\(I_{x,k}\ll_\varphi k^{-2}\) uniformly in \(0<x\leqslant\beta\).
Multiplying by \(\mathfrak S(kN)^2(kN)^{-2x}\) and summing over \(x\) proves
\eqref{eq:fixed-model-block}. The residual bound
\eqref{eq:fixed-residual-block} follows from
\(\mathcal R_{k,N}=\mathcal A_{k,N}-\mathcal M_{k,N}\).

Taking \(k=1\) proves \eqref{eq:k1-block-energy}, because
\(\mathcal W_N(1)=O(1)\). The identity and inequality in
\eqref{eq:tail-block-splitting} then follow from
\eqref{eq:m2-off-diagonal} and
\(\|a+b\|^2\leqslant2\|a\|^2+2\|b\|^2\). For the last assertion, expand the
same squared norm and apply Cauchy--Schwarz to the cross term.
\end{proof}

The \(k^{-1}\) envelope in \eqref{eq:fixed-residual-block} does not by itself
permit termwise estimation of the infinite tail: the corresponding norms have
only a \(k^{-1/2}\)-type bound. We now evaluate the cross inner products
themselves. The basic observation is that two Dirichlet monomials have an
explicit positive Hardy pairing kernel.

\begin{theorem}[Monomial pairing kernel and cross-block scale control]
\label{thm:cross-block-kernel}
For \(a>0\), put \(\mathsf d_a(s):=a^{-s}/(1+s)\), and define
\[
\mathsf r_{k,N}:=\frac{\mathcal R_{k,N}}{1+s}\qquad(k\geqslant1).
\]
Then the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For all \(a,b>0\),
\begin{equation}\label{eq:monomial-hardy-kernel}
\begin{aligned}
\langle\mathsf d_a,\mathsf d_b\rangle_{H_N}
&=:\mathcal K_N(a,b)\\
&=\sum_{x\in\{\alpha_N,\beta\}}\frac{\pi}{1+x}(ab)^{-x}
 \exp\!\left(-(1+x)|\log(b/a)|\right)\\
&=\sum_{x\in\{\alpha_N,\beta\}}\frac{\pi}{1+x}
 \min(a,b)\,\max(a,b)^{-1-2x}.
\end{aligned}
\end{equation}
In particular, \(\mathcal K_N\) is symmetric and strictly positive.

\item With the convention \(\Delta_{k,N}^{\sigma}\),
\(\sigma\in\{+1,-1\}\), for the two measures in
\eqref{eq:pair-discrepancy-plus}--\eqref{eq:pair-discrepancy-minus}, one has
the exact finite-measure formula
\begin{equation}\label{eq:residual-cross-kernel}
\begin{aligned}
&\langle\mathsf r_{k,N},\mathsf r_{\ell,N}\rangle_{H_N}\\
&\quad=\sum_{\sigma,\tau\in\{\pm1\}}\sigma\tau
\int_0^1\!\!\int_0^1
\frac{\varphi(u)\varphi(v)\,
\mathcal K_N\!\left(N(k+\sigma u),N(\ell+\tau v)\right)}
{(k+\sigma u)^{1/2}(\ell+\tau v)^{1/2}}
\,\dd\Delta_{k,N}^{\sigma}(u)\,\dd\Delta_{\ell,N}^{\tau}(v).
\end{aligned}
\end{equation}
Every integral is finite, with no analytic-continuation tail or infinite
block sum involved.

\item Uniformly in \(k,\ell\geqslant1\), if
\(r_{k,\ell}:=\min(k,\ell)/\max(k,\ell)\), then
\begin{equation}\label{eq:cross-block-scale-bound}
\boxed{\begin{aligned}
&\left|\langle\mathsf r_{k,N},\mathsf r_{\ell,N}\rangle_{H_N}\right|\\
&\quad\ll_\varphi
\frac{\mathfrak S(kN)\mathfrak S(\ell N)}{(k\ell)^{1/2}}
\sum_{x\in\{\alpha_N,\beta\}}(kN)^{-x}(\ell N)^{-x}
r_{k,\ell}^{1+x}\\
&\quad\ll_\varphi
\frac{\mathfrak S(kN)\mathfrak S(\ell N)}{(k\ell)^{1/2}}
\,\mathcal W_N(k)\mathcal W_N(\ell)\,r_{k,\ell}^{1+\alpha_N}.
\end{aligned}}
\end{equation}
Thus, relative to the product of the fixed-block energy envelopes, a
scale-separated pair has an additional factor \(r_{k,\ell}^{1+\alpha_N}\).
For each fixed \(k\), these cross terms are in fact absolutely summable in
\(\ell\):
\begin{equation}\label{eq:fixed-k-cross-sum}
\sum_{\ell=1}^{\infty}
\left|\langle\mathsf r_{k,N},\mathsf r_{\ell,N}\rangle_{H_N}\right|
\ll_{k,\varphi}\mathfrak S(N)^2 .
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
On the boundary \(\Repart s=x\),
\[
\frac{a^{-s}}{1+s}\overline{\left(\frac{b^{-s}}{1+s}\right)}
=(ab)^{-x}\frac{e^{it\log(b/a)}}{(1+x)^2+t^2}.
\]
The Fourier integral
\[
\int_{\mathbb R}\frac{e^{it\theta}}{(1+x)^2+t^2}\,\dd t
=\frac{\pi}{1+x}e^{-(1+x)|\theta|}
\]
gives the first two lines of \eqref{eq:monomial-hardy-kernel}. Separating
\(a\leqslant b\) from \(b<a\) gives the min/max form.

Next, directly from \eqref{eq:k-residual-block},
\[
\mathsf r_{k,N}(s)
=\sum_{\sigma\in\{\pm1\}}\sigma
\int_0^1\varphi(u)(k+\sigma u)^{-1/2}
\mathsf d_{N(k+\sigma u)}(s)\,\dd\Delta_{k,N}^{\sigma}(u).
\]
The measures are finite linear combinations of a finite atomic measure and a
bounded continuous measure. Fubini's theorem and
\eqref{eq:monomial-hardy-kernel} therefore prove
\eqref{eq:residual-cross-kernel}.

For the quantitative bound, let \(|\Delta_{k,N}^{\sigma}|\) denote total
variation. Since it is at most the sum of the positive arithmetic measure and
the positive model measure, the sieve estimate in the proof of Proposition
\ref{prop:k1-block-energy} gives
\begin{equation}\label{eq:block-total-variation}
\sum_{\sigma\in\{\pm1\}}\int_0^1
\varphi(u)(k+\sigma u)^{-1/2}\,\dd|\Delta_{k,N}^{\sigma}|(u)
\ll_\varphi\mathfrak S(kN)k^{-1/2}.
\end{equation}
On the support of \(\varphi\), the quantities \(k+\sigma u\) and
\(\ell+\tau v\) are comparable to \(k\) and \(\ell\), respectively. Suppose
for example that \(k\leqslant\ell\). The min/max form of the kernel yields
\[
\mathcal K_N\!\left(N(k+\sigma u),N(\ell+\tau v)\right)
\ll_\varphi
\sum_{x\in\{\alpha_N,\beta\}}N^{-2x}k\,\ell^{-1-2x}.
\]
Inserting this and \eqref{eq:block-total-variation} into
\eqref{eq:residual-cross-kernel}, and using symmetry when \(\ell<k\), proves
the first bound in \eqref{eq:cross-block-scale-bound}. For the second, use
\(r_{k,\ell}\leqslant1\), \(\alpha_N\leqslant x\), and
\[
\sum_{x\in\{\alpha_N,\beta\}}(kN)^{-x}(\ell N)^{-x}
\leqslant\mathcal W_N(k)\mathcal W_N(\ell),
\]
which is Cauchy--Schwarz for the two two-entry vectors.

Finally, fix \(k\). The singular-series bounds from
\eqref{eq:singular-mean} imply
\(\mathfrak S(\ell N)\ll\mathfrak S(N)\log\log(\ell+3)\), while
\(\mathfrak S(kN)\ll_k\mathfrak S(N)\). The first majorant in
\eqref{eq:cross-block-scale-bound} is then bounded by
\(\mathfrak S(N)^2\) times a summable function of \(\ell\): for \(\ell\geqslant k\)
its largest term is \(O_k(\ell^{-3/2}\log\log(\ell+3))\), and there are only
finitely many smaller indices. This proves \eqref{eq:fixed-k-cross-sum}.
\end{proof}

For every finite set \(F\subset\mathbb N\), formula
\eqref{eq:residual-cross-kernel} gives the complete squared norm
\(\|\sum_{k\in F}\mathsf r_{k,N}\|^2\) by summing its finite Gram matrix. The
bound \eqref{eq:cross-block-scale-bound} controls every entry and exhibits a
genuine scale-ratio saving. It still does not close the infinite tail: the
right-hand side itself is not doubly absolutely summable. Indeed, its
\(x=\alpha_N\) contribution, already with
\(\mathfrak S(kN)\mathfrak S(\ell N)\) replaced by a positive constant,
contains
\[
N^{-2\alpha_N}\sum_{1\leqslant k\leqslant\ell}
k^{1/2}\ell^{-3/2-2\alpha_N}
\asymp N^{-2\alpha_N}\sum_{\ell\geqslant1}\ell^{-2\alpha_N},
\]
which diverges. Thus the obstruction is not an absence of pairwise decay;
it is the accumulated signed cross-correlation of infinitely many blocks.
Moreover, \eqref{eq:fixed-k-cross-sum} is only a statement about pairings of a
fixed block with all other individual blocks. It does not assert boundary
convergence of \(\sum_{\ell\geqslant2}\mathsf r_{\ell,N}\), and hence is not
applied here to the continued vector \(\mathsf q_N\) without further proof.

For the complementary long-variable row, the same monomial kernel also
computes the diagonal exactly. Index the summands in
\eqref{eq:long-complement-series} by
\[
\mathcal I_N:=\{(j,r):j\geqslant1,\ 0<r<N,\ (r,N)=1\},
\qquad n_{j,r}=jN+r.
\]
For every finite \(F\subset\mathcal I_N\), define the finite Hardy vector
\[
\mathsf u_{N,F}:=\frac1{\sqrt N}
\sum_{(j,r)\in F}\Lambda(n_{j,r})\omega_N(r)n_{j,r}^{-1/2}
\mathsf d_{n_{j,r}}
\]
and its same-long-variable Gram contribution
\begin{equation}\label{eq:long-diagonal-def}
\mathsf D_N^{\mathrm{long}}(F):=\frac1N
\sum_{(j,r)\in F}\Lambda(n_{j,r})^2\omega_N(r)^2n_{j,r}^{-1}
\mathcal K_N(n_{j,r},n_{j,r}).
\end{equation}

\begin{proposition}[Negligible same-long-variable diagonal]
\label{prop:long-diagonal}
Uniformly in \(N\) and in finite sets \(F\subset\mathcal I_N\),
\begin{equation}\label{eq:long-diagonal-bound}
\boxed{\quad
0\leqslant\mathsf D_N^{\mathrm{long}}(F)
\leqslant\mathsf D_N^{\mathrm{long}}(\mathcal I_N)
=O_\varphi\!\left(\frac{L^4}{N}\right).\quad}
\end{equation}
More precisely, the complete finite Gram expansion is
\begin{equation}\label{eq:long-finite-gram}
\begin{aligned}
\|\mathsf u_{N,F}\|_{H_N}^2
={}&\mathsf D_N^{\mathrm{long}}(F)
+\frac1N\sum_{\substack{(j,r),(j',r')\in F\\n_{j,r}\neq n_{j',r'}}}
\frac{\Lambda(n_{j,r})\Lambda(n_{j',r'})
\omega_N(r)\omega_N(r')}{(n_{j,r}n_{j',r'})^{1/2}}\\
&\hspace{8em}\times\mathcal K_N(n_{j,r},n_{j',r'}).
\end{aligned}
\end{equation}
Consequently, if \(\|\mathsf u_{N,F}\|^2\geqslant A\), then the signed
sum over distinct long variables in \eqref{eq:long-finite-gram} is at
least \(A-C_\varphi L^4/N\). Thus no positive \(O(1)\) main term can come
from the same-prime diagonal: the entire large-energy mechanism must lie
in distinct-long-variable correlations, together with the separate
question of boundary convergence of finite truncations.
\end{proposition}

\begin{proof}
The representation \(n=jN+r\), with \(0<r<N\), is unique. Hence the
diagonal \(n_{j,r}=n_{j',r'}\) is exactly \((j,r)=(j',r')\). The Gram
expansion and \eqref{eq:long-finite-gram} therefore follow directly from
Theorem \ref{thm:cross-block-kernel}(i), and
\[
\mathcal K_N(n,n)=\sum_{x\in\{\alpha_N,\beta\}}
\frac{\pi}{1+x}n^{-2x}.
\]
It remains to majorize the positive full diagonal. On the support of the
short-variable kernel,
\(\omega_N(r)^2\ll_\varphi L^2\), while
\(\Lambda(n)^2\leqslant\Lambda(n)\log n\). Enlarging the set of long
variables to all integers \(n>N\) gives
\begin{equation}\label{eq:long-diagonal-majorant}
\mathsf D_N^{\mathrm{long}}(\mathcal I_N)
\ll_\varphi \frac{L^2}{N}
\sum_{x\in\{\alpha_N,\beta\}}
\sum_{n>N}\frac{\Lambda(n)\log n}{n^{1+2x}} .
\end{equation}
Chebyshev's estimate yields
\[
\sum_{n\leqslant y}\Lambda(n)\log n\ll y\log y
\qquad(y\geqslant2).
\]
Splitting the tail at \(2^\nu N\) therefore gives
\begin{align*}
\sum_{n>N}\frac{\Lambda(n)\log n}{n^{1+2x}}
&\ll N^{-2x}\sum_{\nu\geqslant0}2^{-2x\nu}(L+\nu+1)\\
&\ll N^{-2x}\left(\frac{L}{x}+\frac1{x^2}\right),
\qquad 0<x\leqslant\beta .
\end{align*}
For \(x=\alpha_N=1/L\), the last parenthesis is \(O(L^2)\); for
\(x=\beta=1/8\), it is \(O(L)\). Substitution into
\eqref{eq:long-diagonal-majorant} proves
\eqref{eq:long-diagonal-bound}. The last assertion follows by subtracting
the diagonal bound from \eqref{eq:long-finite-gram}.
\end{proof}

The off-diagonal part has a further sign distinction. For a finite
\(F\subset\mathcal I_N\), put \(F_r:=\{j:(j,r)\in F\}\) and define the
same-residue, distinct-long-variable energy
\begin{equation}\label{eq:same-residue-energy}
\mathsf A_N^{\mathrm{res}}(F):=\frac1N
\sum_r\omega_N(r)^2
\sum_{\substack{j,j'\in F_r\\j\neq j'}}
\frac{\Lambda(n_{j,r})\Lambda(n_{j',r})}{(n_{j,r}n_{j',r})^{1/2}}
\mathcal K_N(n_{j,r},n_{j',r}).
\end{equation}
Let \(\mathsf B_N^{\mathrm{res}}(F)\) be the remaining part of
\eqref{eq:long-finite-gram}, namely the sum over \(r\neq r'\).

\begin{corollary}[Forced cross-residue cancellation]
\label{cor:cross-residue-cancellation}
For every finite \(F\subset\mathcal I_N\),
\begin{equation}\label{eq:residue-gram-split}
\mathsf A_N^{\mathrm{res}}(F)\geqslant0,
\qquad
\|\mathsf u_{N,F}\|_{H_N}^2
=\mathsf D_N^{\mathrm{long}}(F)
+\mathsf A_N^{\mathrm{res}}(F)
+\mathsf B_N^{\mathrm{res}}(F).
\end{equation}
Along finite truncations with
\(\|\mathsf u_{N,F}\|^2\leqslant C\), if
\(\mathsf A_N^{\mathrm{res}}(F)\to\infty\), then necessarily
\begin{equation}\label{eq:forced-residue-correlation}
\mathsf B_N^{\mathrm{res}}(F)
=-\mathsf A_N^{\mathrm{res}}(F)+O_{C,\varphi}(1),
\qquad
\frac{\mathsf B_N^{\mathrm{res}}(F)}
{\mathsf A_N^{\mathrm{res}}(F)}\longrightarrow-1 .
\end{equation}
Thus positive pair correlations within individual arithmetic
progressions cannot cancel themselves; bounded energy would then require
asymptotically complete negative compensation between distinct residue
classes. No such compensation is asserted without an arithmetic proof.
\end{corollary}

\begin{proof}
Positivity of \(\mathcal K_N\) and the square \(\omega_N(r)^2\) prove
\(\mathsf A_N^{\mathrm{res}}(F)\geqslant0\). Splitting the off-diagonal
sum according to \(r=r'\) or \(r\neq r'\) gives
\eqref{eq:residue-gram-split}. Proposition \ref{prop:long-diagonal} makes
the diagonal \(O_\varphi(1)\), so rearranging that identity proves the first
formula in \eqref{eq:forced-residue-correlation}; division by
\(\mathsf A_N^{\mathrm{res}}(F)\) gives the limit.
\end{proof}

These results are unconditional and concern every finite Gram
truncation. They do not assert that the analytically continued vector
\(\mathsf u_N\) of Theorem \ref{thm:adjacent-complement} is the Hardy
boundary limit of \(\mathsf u_{N,F}\). Thus they close the diagonal
calculation and identify the sign structure of the remainder without
presupposing termwise boundary convergence or estimating the signed
off-diagonal series.

A cutoff calculation shows why the positive same-residue term cannot be
treated by an arithmetic-free absolute majorant. Let
\[
F_{N,J}:=\{(j,r)\in\mathcal I_N:j\leqslant J\}\qquad(J\geqslant1).
\]

\begin{proposition}[Same-residue cutoff estimate and its critical scale]
\label{prop:residue-cutoff}
Uniformly for \(J\geqslant2\),
\begin{equation}\label{eq:residue-cutoff-bound}
\boxed{\begin{aligned}
\mathsf A_N^{\mathrm{res}}(F_{N,J})
\ll_\varphi L(L+\log J)^2
\Bigg(&\frac{J^{1-2\alpha_N}}{1-2\alpha_N}\\
&+N^{-2\beta}\frac{J^{1-2\beta}}{1-2\beta}\Bigg).
\end{aligned}}
\end{equation}
On the other hand, for every fixed \(0<x<1/2\), the coefficient-scale
sum obtained after removing all arithmetic weights satisfies
\begin{equation}\label{eq:residue-critical-divergence}
\sum_{1\leqslant j<j'}j^{1/2}j'^{-3/2-2x}
=+\infty .
\end{equation}
Consequently, \eqref{eq:residue-cutoff-bound} cannot be extended to
\(J=\infty\) by this absolute-value argument. A uniform estimate for the
same-residue term itself requires actual arithmetic information about
products \(\Lambda(jN+r)\Lambda(j'N+r)\); a bounded total-energy
conclusion additionally requires signed compensation from \(r\neq r'\).
\end{proposition}

\begin{proof}
Write \(u_r=\omega_N(r)/\sqrt N\), so that Theorem
\ref{thm:four-identities} and Proposition \ref{prop:second} give
\begin{equation}\label{eq:omega-second-moment}
\sum_r u_r^2=\|u\|_2^2=2P(N)=O_\varphi(L).
\end{equation}
On the support of \(u_r\), one has \(r/N\asymp_\varphi1\), and hence
\(jN+r\asymp_\varphi jN\). The min/max form of \(\mathcal K_N\) therefore
gives
\[
\frac{\mathcal K_N(jN+r,j'N+r)}{(nn')^{1/2}}
\ll_\varphi
\frac{\mathcal K_N(jN,j'N)}{(jN\cdot j'N)^{1/2}},
\]
where \(n=jN+r\) and \(n'=j'N+r\). Using
\(\Lambda(n)\Lambda(n')\leqslant(\log n)(\log n')\) and
\eqref{eq:omega-second-moment} in \eqref{eq:same-residue-energy} yields
\[
\mathsf A_N^{\mathrm{res}}(F_{N,J})
\ll_\varphi P(N)\sum_{x\in\{\alpha_N,\beta\}}N^{-2x}
\sum_{\substack{1\leqslant j,j'\leqslant J\\j\neq j'}}
\frac{(L+\log j)(L+\log j')}
{\min(j,j')^{-1/2}\max(j,j')^{3/2+2x}} .
\]
By symmetry it suffices to consider \(j<j'\). The inner sum over \(j\)
is bounded by a constant times \((L+\log j')j'^{3/2}\). Hence the double
sum is at most a constant multiple of
\[
\sum_{j'\leqslant J}(L+\log j')^2j'^{-2x}
\ll (L+\log J)^2\frac{J^{1-2x}}{1-2x},
\qquad 0<x<1/2 .
\]
Since \(P(N)=O_\varphi(L)\), this proves
\eqref{eq:residue-cutoff-bound}.

Finally, for \(j'\geqslant2\),
\[
\sum_{j=1}^{j'-1}j^{1/2}\gg j'^{3/2}.
\]
Thus
\[
\sum_{j<j'}j^{1/2}j'^{-3/2-2x}
\gg\sum_{j'\geqslant2}j'^{-2x},
\]
which diverges for \(0<x<1/2\). This proves
\eqref{eq:residue-critical-divergence} and the final assertion.
\end{proof}

The oddness of \(u\) alone also does not determine the sign of
\(\mathsf B_N^{\mathrm{res}}(F)\). For example, retain only two
complementary pairs with \(u_r=u_{r'}=1\) and
\(u_{-r}=u_{-r'}=-1\), and assign positive long-variable weights only at
\(r,r'\). The cross-residue quadratic form is then
\(2u_ru_{r'}d_rd_{r'}\mathcal K_N(N+r,N+r')>0\). The required negative
compensation must therefore come from the actual arithmetic weights, not
solely from algebraic antisymmetry.

We now retain the fact that the long variables are primes, apart from a
sparse higher-prime-power perturbation. Define the prime-supported von
Mangoldt weight and its complement by
\begin{equation}\label{eq:prime-von-Mangoldt}
\Lambda_{\mathrm{pr}}(n):=
\begin{cases}
\log n,&n\ \text{is prime},\\
0,&\text{otherwise},
\end{cases}
\qquad \eta(n):=\Lambda(n)-\Lambda_{\mathrm{pr}}(n).
\end{equation}
Thus \(\eta\geqslant0\) is supported on higher prime powers, and an
elementary count of squares and higher powers gives
\begin{equation}\label{eq:higher-prime-power-count}
\#\{m\leqslant X:\eta(m)>0\}=O(X^{1/2})\qquad(X\geqslant2).
\end{equation}
The prime-supported same-residue energy is
\begin{equation}\label{eq:prime-same-residue-energy}
\begin{aligned}
\mathsf A_{N,\mathrm{pr}}^{\mathrm{res}}(F)
:={}&\frac1N\sum_r\omega_N(r)^2
\sum_{\substack{j,j'\in F_r\\j\neq j'}}
\frac{\Lambda_{\mathrm{pr}}(n_{j,r})
\Lambda_{\mathrm{pr}}(n_{j',r})}
{(n_{j,r}n_{j',r})^{1/2}}
\mathcal K_N(n_{j,r},n_{j',r})\\
={}&\frac1N\sum_r\omega_N(r)^2
\sum_{\substack{j,j'\in F_r,\ j\neq j'\\
n_{j,r},\,n_{j',r}\ \mathrm{prime}}}
\frac{(\log n_{j,r})(\log n_{j',r})}
{(n_{j,r}n_{j',r})^{1/2}}
\mathcal K_N(n_{j,r},n_{j',r}).
\end{aligned}
\end{equation}

\begin{proposition}[Prime-supported reduction of the same-residue energy]
\label{prop:prime-supported-residue}
Uniformly in \(N\) and in finite sets \(F\subset\mathcal I_N\),
\begin{equation}\label{eq:prime-residue-reduction}
\boxed{\quad
0\leqslant \mathsf A_N^{\mathrm{res}}(F)
-\mathsf A_{N,\mathrm{pr}}^{\mathrm{res}}(F)
=O_\varphi\!\left(L^3N^{-1/2}\right).\quad}
\end{equation}
Consequently, higher prime powers cannot be the source of an unbounded
same-residue energy. More precisely, along finite truncations with
\(\|\mathsf u_{N,F}\|^2\leqslant C\), if
\(\mathsf A_{N,\mathrm{pr}}^{\mathrm{res}}(F)\to\infty\), then
\begin{equation}\label{eq:prime-forced-correlation}
\boxed{\quad
\mathsf B_N^{\mathrm{res}}(F)
=-\mathsf A_{N,\mathrm{pr}}^{\mathrm{res}}(F)+O_{C,\varphi}(1),
\qquad
\frac{\mathsf B_N^{\mathrm{res}}(F)}
{\mathsf A_{N,\mathrm{pr}}^{\mathrm{res}}(F)}\longrightarrow-1 .\quad}
\end{equation}
Thus the required compensation, if the positive energy grows, concerns
actual pairs of primes in the same residue class modulo \(N\). This is a
reduction of the arithmetic input, not a prime-pair asymptotic or an
assertion that the infinite prime-supported Gram series converges.
\end{proposition}

\begin{proof}
All terms in \eqref{eq:prime-same-residue-energy} are nonnegative, and
\(\Lambda_{\mathrm{pr}}\leqslant\Lambda\), which proves the first
inequality. To estimate the difference, include the diagonal temporarily
and define, for nonnegative arithmetic weights \(a,b\),
\[
\mathcal Q_N(a,b;F):=\sum_r u_r^2
\sum_{j,j'\in F_r}
\frac{a(n_{j,r})b(n_{j',r})}{(n_{j,r}n_{j',r})^{1/2}}
\mathcal K_N(n_{j,r},n_{j',r}),
\qquad u_r=\frac{\omega_N(r)}{\sqrt N}.
\]
Since the off-diagonal terms are a nonnegative subset,
\begin{align*}
\mathsf A_N^{\mathrm{res}}(F)
-\mathsf A_{N,\mathrm{pr}}^{\mathrm{res}}(F)
&\leqslant \mathcal Q_N(\Lambda,\Lambda;F)
-\mathcal Q_N(\Lambda_{\mathrm{pr}},\Lambda_{\mathrm{pr}};F)\\
&=2\mathcal Q_N(\Lambda_{\mathrm{pr}},\eta;F)
+\mathcal Q_N(\eta,\eta;F)\\
&\leqslant2\mathcal Q_N(\Lambda,\eta;\mathcal I_N)
+\mathcal Q_N(\eta,\eta;\mathcal I_N).
\end{align*}
It therefore suffices to estimate
\(\mathcal Q_N(a,\eta;\mathcal I_N)\) when
\(a\in\{\Lambda,\eta\}\); in either case \(0\leqslant a(n)\leqslant\log n\).

On the support of \(u_r\), the min/max formula for the kernel gives
\[
\frac{\mathcal K_N(n_{j,r},n_{j',r})}{(nn')^{1/2}}
\ll_\varphi\sum_{x\in\{\alpha_N,\beta\}}N^{-1-2x}
\frac{\min(j,j')^{1/2}}{\max(j,j')^{3/2+2x}} .
\]
Fix \(x\) and \(r\), and consider the resulting double sum with weights
\(a(n)\eta(n')\). If \(j<j'\), summing first over \(j\) gives
\[
\sum_{j<j'}a(n_{j,r})j^{1/2}
\ll (L+\log j')j'^{3/2}.
\]
If \(j>j'\), summing over \(j\) instead gives
\[
\sum_{j>j'}a(n_{j,r})j^{-3/2-2x}
\ll (L+\log j')j'^{-1/2-2x}.
\]
The diagonal \(j=j'\) has the same or a smaller majorant. Consequently,
after symmetry in the two indices, the complete double sum is at most a
constant multiple of
\begin{equation}\label{eq:eta-residue-tail}
\sum_{j\geqslant1}\eta(n_{j,r})(L+\log j)j^{-1-2x}.
\end{equation}
Here \(\eta(n_{j,r})\ll L+\log j\), and the number of
\(j\leqslant Y\) for which \(\eta(jN+r)>0\) is
\(O((NY)^{1/2})\) by \eqref{eq:higher-prime-power-count}. A dyadic
decomposition in \(j\) therefore bounds \eqref{eq:eta-residue-tail} by
\[
N^{1/2}\sum_{\nu\geqslant0}
(L+\nu+1)^2 2^{-(1/2+2x)\nu}
\ll N^{1/2}L^2,
\]
uniformly for \(x>0\). Using \(\sum_r u_r^2=O_\varphi(L)\) from
\eqref{eq:omega-second-moment} and \(N^{-2x}\leqslant1\), and summing the
two boundary values of \(x\), we obtain
\[
\mathcal Q_N(a,\eta;\mathcal I_N)=O_\varphi(L^3N^{-1/2}).
\]
This proves \eqref{eq:prime-residue-reduction}.

Finally, substitute \eqref{eq:prime-residue-reduction} and the diagonal
bound \eqref{eq:long-diagonal-bound} into the exact Gram split
\eqref{eq:residue-gram-split}. Boundedness of the total norm yields the
first formula in \eqref{eq:prime-forced-correlation}, and division by the
growing prime-supported energy yields the limit.
\end{proof}

The same sparse-support calculation also applies to the short variable.
Put
\[
\omega_{N,\mathrm{pr}}(r):=
\Lambda_{\mathrm{pr}}(r)\varphi(r/N)
-\Lambda_{\mathrm{pr}}(N-r)\varphi(1-r/N),
\]
and let \(D_{\mathrm{pr}}(N)\), \(G_{\mathrm{pr}}(N)\), and
\(P_{\mathrm{pr}}(N)=D_{\mathrm{pr}}(N)-G_{\mathrm{pr}}(N)\) be the
second-moment quantities obtained by replacing \(\Lambda\) by
\(\Lambda_{\mathrm{pr}}\) in Section \ref{sec:projection}.

\begin{corollary}[Prime-supported short-kernel normalization]
\label{cor:prime-short-normalization}
One has
\begin{equation}\label{eq:prime-short-approximation}
\frac1N\sum_r\bigl(\omega_N(r)-\omega_{N,\mathrm{pr}}(r)\bigr)^2
=O_\varphi\!\left(L^2N^{-1/2}\right),
\end{equation}
and
\begin{equation}\label{eq:prime-short-second-moment}
\boxed{\quad
\frac1N\sum_r\omega_{N,\mathrm{pr}}(r)^2
=2P_{\mathrm{pr}}(N)
=2c_\varphi L+O_\varphi(\log\log N).\quad}
\end{equation}
\end{corollary}

\begin{proof}
The first estimate follows from
\((a-b)^2\leqslant2a^2+2b^2\), the bound \(\eta(n)\leqslant L\) for
\(n<N\), and \eqref{eq:higher-prime-power-count}. The first equality in
\eqref{eq:prime-short-second-moment} is the same complementary-square
calculation as in Theorem \ref{thm:four-identities}. The prime number
theorem and partial summation give
\(D_{\mathrm{pr}}(N)=c_\varphi L+O_\varphi(1)\), while
\(0\leqslant G_{\mathrm{pr}}(N)\leqslant G(N)
=O_\varphi(\mathfrak S(N))\) by the Selberg upper-bound sieve. Since
\(\mathfrak S(N)=O(\log\log N)\), this proves the second equality.
\end{proof}

Thus the arithmetic obstruction has now been localized to genuine prime
pairs, with prime-power perturbations quantitatively negligible. What is
still missing is a uniform estimate for those prime pairs and for the
signed cross-residue form; neither \eqref{eq:prime-residue-reduction} nor
\eqref{eq:prime-short-second-moment} supplies that missing correlation
bound.

The completed residue vectors can nevertheless be treated by full
character orthogonality. For \((r,N)=1\), define
\[
\mathcal P_{N,r}(s):=\sum_{j\geqslant1}
\Lambda(n_{j,r})n_{j,r}^{-1/2-s},
\qquad
\mathsf p_{N,r}:=\frac{\mathcal P_{N,r}}{1+s}.
\]

\begin{lemma}[Full-character orthogonalization of residue vectors]
\label{lem:full-character-residue}
Under \(\GRH(N)\), every \(\mathsf p_{N,r}\) belongs to \(H_N\), and
\begin{equation}\label{eq:residue-character-orthogonality}
\boxed{\quad
\sum_{\substack{r\bmod N\\(r,N)=1}}\|\mathsf p_{N,r}\|_{H_N}^2
=\frac1{\varphi(N)}\sum_{\chi\pmod N}
\left\|\frac{g_\chi}{1+s}\right\|_{H_N}^2
=O(L^2).\quad}
\end{equation}
\end{lemma}

\begin{proof}
For \(\Repart s>1/2\), full character orthogonality gives
\[
\mathcal P_{N,r}(s)=\frac1{\varphi(N)}
\sum_{\chi\pmod N}\overline{\chi(r)}\,g_\chi(s).
\]
Under \(\GRH(N)\), the right side continues to the Hardy strip, which
proves the first assertion. The averaged logarithmic-derivative estimate
used for odd characters also gives
\[
\frac1{\varphi(N)}\sum_{\chi\pmod N}
\left\|\frac{g_\chi}{1+s}\right\|_{H_N}^2=O(L^2).
\]
Indeed, its smoothed zero-expansion proof depends only on GRH for the
primitive conductors dividing \(N\) and on the standard zero count, not on
parity. The principal character contributes only its pole at \(s=1/2\),
outside the Hardy strip, and trivial zeros are likewise outside the strip.
Applying the estimate separately to the even and odd parts of the full
character group proves the displayed average.

Finally, put \(G_\chi=g_\chi/(1+s)\). Orthogonality over \(r\) yields
\begin{align*}
\sum_r\|\mathsf p_{N,r}\|^2
&=\frac1{\varphi(N)^2}\sum_{\chi,\chi'}
\langle G_\chi,G_{\chi'}\rangle
\sum_r\overline{\chi(r)}\chi'(r)\\
&=\frac1{\varphi(N)}\sum_\chi\|G_\chi\|^2.
\end{align*}
The preceding average completes the proof.
\end{proof}

The full residue coordinates also give an exact support refinement of the
flat projection.  Identify \(H=(\mathbb Z/N\mathbb Z)^\times\) with the
reduced residues modulo \(N\).  For \(c=(c_\chi)_{\chi\in\cX}\), define its
odd inverse character transform by
\begin{equation}\label{eq:odd-inverse-transform}
c^\vee(r):=\sum_{\chi\in\cX}c_\chi\overline{\chi(r)}
\qquad(r\in H).
\end{equation}
It is odd, satisfies \(c^\vee(-r)=-c^\vee(r)\), and obeys the Plancherel
identity
\begin{equation}\label{eq:odd-Plancherel}
\sum_{r\in H}c^\vee(r)\overline{d^\vee(r)}
=\varphi(N)\sum_{\chi\in\cX}c_\chi\overline{d_\chi}.
\end{equation}
For every negation-invariant \(\mathcal S\subset H\), put
\[
\mathcal Z_{\mathcal S,N}
:=\{c\in\mathbb C^M:c^\vee(r)=0\ \text{for every }r\in\mathcal S\},
\]
let \(\Pi_{\mathcal S,N}\) be the orthogonal projection onto
\(\mathcal Z_{\mathcal S,N}\), and write
\[
G_{N,\mathcal S}:=(I-\Pi_{\mathcal S,N})G_N(I-\Pi_{\mathcal S,N}).
\]

\begin{proposition}[Support-localized Gram compressions]
\label{prop:support-localized-Gram}
Let \(\mathcal S\subset H\) be negation-invariant and suppose that the
inverse transform of \(\mathsf p_N\) is supported in \(\mathcal S\).  Then
\begin{equation}\label{eq:support-projection-kills-p}
\Pi_{\mathcal S,N}\mathsf p_N=0,
\qquad
J_{PP}\leqslant P(N)\|G_{N,\mathcal S}\|
\leqslant P(N)\operatorname{tr}G_{N,\mathcal S}.
\end{equation}
The compressed trace and rank have the exact forms
\begin{equation}\label{eq:support-residue-trace}
\boxed{\quad
\begin{aligned}
\operatorname{tr}G_{N,\mathcal S}
&=\sum_{r\in\mathcal S}\left(
\|\mathsf p_{N,r}\|_{H_N}^2
-\Repart\langle\mathsf p_{N,r},\mathsf p_{N,-r}\rangle_{H_N}\right)\\
&=\frac12\sum_{r\in\mathcal S}
\|\mathsf p_{N,r}-\mathsf p_{N,-r}\|_{H_N}^2 ,
\end{aligned}\quad}
\end{equation}
and
\begin{equation}\label{eq:support-compression-rank}
\operatorname{rank}G_{N,\mathcal S}
\leqslant\dim\mathcal Z_{\mathcal S,N}^{\perp}
=\frac{|\mathcal S|}{2}.
\end{equation}
In particular, the flat compression in Proposition
\ref{prop:flat-trace-slack} is the case
\(\mathcal S=H\setminus\{\pm1\}\), and hence
\begin{equation}\label{eq:flat-trace-nonflat-residues}
\boxed{\quad
\operatorname{tr}G_{N,e}
=\frac12\sum_{\substack{r\in H\\r\neq\pm1}}
\|\mathsf p_{N,r}-\mathsf p_{N,-r}\|_{H_N}^2 .\quad}
\end{equation}
Thus the complete \(+1\) and \(-1\) residue rows cancel exactly from the
flat trace slack; no asymptotic comparison of their norms is required for
this algebraic cancellation.
\end{proposition}

\begin{proof}
Odd-character orthogonality and
\(P_\chi=\frac12\sum_{r\in H}u_r\chi(r)\) give
\begin{equation}\label{eq:p-inverse-transform}
\mathsf p_N^\vee(r)
=\frac12\sum_{s\in H}u_s
\sum_{\chi\in\cX}\chi(s)\overline{\chi(r)}
=M u_r .
\end{equation}
Consequently \(\mathsf p_N^\vee\) is supported in \(\mathcal S\).  The
orthogonal complement of \(\mathcal Z_{\mathcal S,N}\) consists precisely
of the coefficient vectors whose inverse transforms are supported in
\(\mathcal S\); this proves the projection identity.  The two inequalities
then follow from Proposition \ref{prop:P-spectral-mean} and positivity of
the compression.

For the trace, expand \(g_\chi=\sum_{r\in H}\chi(r)\mathcal P_{N,r}\) in
the absolute-convergence domain and continue the finite character
identities to the Hardy strip.  If \((c_j)\) is an orthonormal basis of
\(\mathcal Z_{\mathcal S,N}^{\perp}\), Plancherel gives
\[
\sum_j c_j^\vee(r)\overline{c_j^\vee(r')}
=\frac{\varphi(N)}2
\bigl(\mathbf 1_{r=r'}-\mathbf 1_{r=-r'}\bigr)
\qquad(r,r'\in\mathcal S).
\]
Using the conjugated basis when evaluating \(F^*c_j\), and recalling
\(f_\chi=g_\chi/(\sqrt M(1+s))\) and \(\varphi(N)=2M\), yields the first
line of \eqref{eq:support-residue-trace}.  Summing over both \(r\) and
\(-r\) makes the cross term real and gives the second line.  Finally,
odd functions supported in \(\mathcal S\) form a space of dimension
\(|\mathcal S|/2\), because \(N>2\) prevents a reduced residue from
satisfying \(r=-r\).  This proves \eqref{eq:support-compression-rank}.
For \(\mathcal S=H\setminus\{\pm1\}\), the space
\(\mathcal Z_{\mathcal S,N}\) is the flat line, so
\(G_{N,\mathcal S}=G_{N,e}\), proving
\eqref{eq:flat-trace-nonflat-residues}.
\end{proof}

The arithmetic vector has a much smaller exact support than the full
residue group.  Define
\begin{equation}\label{eq:prime-coefficient-support}
\mathcal S_{N,\Lambda}
:=\{r\in H:u_r\neq0\},
\qquad
G_{N,\Lambda}:=G_{N,\mathcal S_{N,\Lambda}} .
\end{equation}
This set is negation-invariant, and \eqref{eq:p-inverse-transform} shows
that it is exactly the support of \(\mathsf p_N^\vee\).

\begin{theorem}[Exact prime-power-supported compression]
\label{thm:prime-support-compression}
Under \(\GRH(N)\), the projection associated with
\(\mathcal S_{N,\Lambda}\) annihilates \(\mathsf p_N\), and
\begin{equation}\label{eq:prime-support-trace}
\boxed{\quad
J_{PP}\leqslant \frac{P(N)}2
\sum_{r\in\mathcal S_{N,\Lambda}}
\|\mathsf p_{N,r}-\mathsf p_{N,-r}\|_{H_N}^2 .\quad}
\end{equation}
Moreover,
\begin{equation}\label{eq:prime-support-rank}
\boxed{\quad
\operatorname{rank}G_{N,\Lambda}
\leqslant\frac{|\mathcal S_{N,\Lambda}|}{2}
\leqslant\#\{n<N:\Lambda(n)\neq0\}
=O\!\left(\frac NL\right),\quad}
\end{equation}
whereas the original character matrix has size
\(M=\varphi(N)/2\).  For every sufficiently large \(N\), the classes
\(\pm1\) do not belong to \(\mathcal S_{N,\Lambda}\), so this compression
also incorporates the exact flat orthogonality.

The generic estimate remains
\(\operatorname{tr}G_{N,\Lambda}=O(L^2)\).  If, however,
\begin{equation}\label{eq:prime-support-trace-hypothesis}
\operatorname{tr}G_{N,\Lambda}=O_\varphi(L^B)
\qquad(1\leqslant B<2),
\end{equation}
then \(m_{N,2}=O_\varphi(L^{B+1})\).  Thus the rank loss by a logarithmic
factor is proved, but an energy improvement additionally requires control
of the completed residue rows on their genuine prime-power support.
\end{theorem}

\begin{proof}
The projection and trace assertions are special cases of Proposition
\ref{prop:support-localized-Gram}.  If \(r\in\mathcal S_{N,\Lambda}\),
then at least one of
\(\Lambda(r)\varphi(r/N)\) and
\(\Lambda(N-r)\varphi(1-r/N)\) is nonzero.  The maps \(r\mapsto r\) and
\(r\mapsto N-r\) therefore cover \(\mathcal S_{N,\Lambda}\) by two copies
of \(\{n<N:\Lambda(n)\neq0\}\), giving the first two inequalities in
\eqref{eq:prime-support-rank}.  Chebyshev's estimate, together with the
square-root sparsity of higher prime powers, bounds that cardinality by
\(O(N/L)\).

For sufficiently large \(N\), \(1-1/N\) lies outside the support of
\(\varphi\); together with \(\Lambda(1)=0\), this gives \(u_{\pm1}=0\).
Hence the supported complement contains no flat component.  Finally,
\eqref{eq:support-residue-trace} and
\(\|a-b\|^2\leqslant2\|a\|^2+2\|b\|^2\) give
\[
\operatorname{tr}G_{N,\Lambda}
\leqslant2\sum_{r\in H}\|\mathsf p_{N,r}\|^2=O(L^2)
\]
by Lemma \ref{lem:full-character-residue}.  The conditional transfer is
Proposition \ref{prop:P-spectral-mean}.
\end{proof}

This is stronger structural information than the one-dimensional flat
projection: every coefficient direction outside the actual prime-power
support is removed exactly, and the compressed rank falls by a logarithmic
factor.  Rank alone, however, does not bound the remaining eigenvalues.
In particular, \eqref{eq:prime-support-rank} does not convert the averaged
full-residue bound \(O(L^2)\) into an \(O(L)\) supported trace; such a
conversion would require an additional energy-equidistribution or
localized second-moment estimate.  The uniform second-energy bound
therefore remains \(m_{N,2}=O_\varphi(L^3)\).

The diagonal part of this supported trace is already at the desired
logarithmic scale.  To make this precise, write
\(\mathfrak g_\chi=g_\chi/(1+s)\),
\begin{equation}\label{eq:odd-row-trace}
A_N^{\mathrm{odd}}
:=\frac1M\sum_{\chi\in\cX}\|\mathfrak g_\chi\|_{H_N}^2
=O(L^2),
\end{equation}
and, for every even character \(\psi\pmod N\), define the supported
character sum
\begin{equation}\label{eq:prime-support-character-sum}
\mathcal K_{N,\Lambda}(\psi)
:=\sum_{r\in\mathcal S_{N,\Lambda}}\psi(r).
\end{equation}
They satisfy
\(\mathcal K_{N,\Lambda}(\overline\psi)
=\overline{\mathcal K_{N,\Lambda}(\psi)}\), and
\(\mathcal K_{N,\Lambda}(1)=|\mathcal S_{N,\Lambda}|\).

\begin{theorem}[Diagonal--off-diagonal split of the supported trace]
\label{thm:prime-trace-diagonal-split}
Under \(\GRH(N)\), define
\begin{equation}\label{eq:prime-trace-diagonal}
D_{N,\Lambda}
:=\frac{|\mathcal S_{N,\Lambda}|}{\varphi(N)}A_N^{\mathrm{odd}}
\end{equation}
and
\begin{equation}\label{eq:prime-trace-off-diagonal}
R_{N,\Lambda}
:=\frac2{\varphi(N)^2}
\sum_{\chi,\chi'\in\cX,\ \chi\neq\chi'}
\mathcal K_{N,\Lambda}(\chi^{-1}\chi')
\langle\mathfrak g_\chi,\mathfrak g_{\chi'}\rangle_{H_N}.
\end{equation}
Then
\begin{equation}\label{eq:prime-trace-split}
\boxed{\quad
\operatorname{tr}G_{N,\Lambda}
=D_{N,\Lambda}+R_{N,\Lambda},
\qquad
D_{N,\Lambda}=O(L\log\log N),
\qquad
R_{N,\Lambda}\geqslant-D_{N,\Lambda}.\quad}
\end{equation}
Equivalently, the off-diagonal part is a sum over nontrivial even
characters:
\begin{equation}\label{eq:prime-trace-even-dual}
R_{N,\Lambda}
=\frac2{\varphi(N)^2}
\sum_{\substack{\psi\pmod N\\\psi(-1)=1,\ \psi\neq1}}
\mathcal K_{N,\Lambda}(\psi)
\sum_{\chi\in\cX}
\langle\mathfrak g_\chi,\mathfrak g_{\chi\psi}\rangle_{H_N}.
\end{equation}
Consequently, if
\(\operatorname{tr}G_{N,\Lambda}/(L\log\log N)\to\infty\) along a
sequence, then \(R_{N,\Lambda}/\operatorname{tr}G_{N,\Lambda}\to1\) on
that sequence.  In particular, any residual \(L^2\)-scale obstruction is
positive off-diagonal character correlation, not same-character diagonal
energy or negative off-diagonal compensation.

If
\begin{equation}\label{eq:prime-off-diagonal-target}
R_{N,\Lambda}=O_\varphi(L\log\log N),
\end{equation}
then
\begin{equation}\label{eq:prime-off-diagonal-consequence}
\boxed{\quad
\operatorname{tr}G_{N,\Lambda}=O_\varphi(L\log\log N),
\qquad
J_{PP}=O_\varphi(L^2\log\log N),
\qquad
m_{N,2}=O_\varphi(L^2\log\log N).\quad}
\end{equation}
No estimate like \eqref{eq:prime-off-diagonal-target} is currently proved.
\end{theorem}

\begin{proof}
For every reduced residue \(r\), full-character inversion and parity give
\[
\mathsf p_{N,r}-\mathsf p_{N,-r}
=\frac2{\varphi(N)}
\sum_{\chi\in\cX}\overline{\chi(r)}\mathfrak g_\chi .
\]
Substitute this into \eqref{eq:prime-support-trace}.  The coefficient of
\(\langle\mathfrak g_\chi,\mathfrak g_{\chi'}\rangle\) is
\(2\varphi(N)^{-2}\mathcal K_{N,\Lambda}(\chi^{-1}\chi')\).  When
\(\chi=\chi'\), the character sum equals
\(|\mathcal S_{N,\Lambda}|\), giving \(D_{N,\Lambda}\); the remaining
terms are exactly \(R_{N,\Lambda}\).  Grouping the pairs with a fixed
product \(\psi=\chi^{-1}\chi'\) proves
\eqref{eq:prime-trace-even-dual}.

Theorem \ref{thm:prime-support-compression} and
\(\varphi(N)^{-1}N=O(\log\log N)\) give
\[
\frac{|\mathcal S_{N,\Lambda}|}{\varphi(N)}
=O\!\left(\frac{N}{L\varphi(N)}\right)
=O\!\left(\frac{\log\log N}{L}\right),
\]
so \eqref{eq:odd-row-trace} proves the diagonal estimate.  Nonnegativity
of the compressed trace gives
\(R_{N,\Lambda}=\operatorname{tr}G_{N,\Lambda}-D_{N,\Lambda}
\geqslant-D_{N,\Lambda}\).  The asymptotic alternative follows by
subtracting and dividing by the trace.

Finally, \eqref{eq:prime-off-diagonal-target} and the diagonal estimate
give the supported-trace bound, after which
\eqref{eq:prime-support-trace} and \(P(N)=O_\varphi(L)\) give the stated
\(J_{PP}\) bound.  Cauchy--Schwarz and the uniform diagonal/model
estimates yield
\[
J_{PD}=O_\varphi(L^2(\log\log N)^{1/2}),\qquad
J_{PK}=O_\varphi(L^{3/2}(\log\log N)^{3/2}),
\]
while \(J_{DD}=O_\varphi(L^2)\),
\(J_{DK}=O_\varphi(L\log\log N)\), and
\(J_{KK}=O_\varphi(L(\log\log N)^2)\).  Substitution into
\eqref{eq:m2-cross} proves \eqref{eq:prime-off-diagonal-consequence}.
\end{proof}

The remaining bilinear form has a fully arithmetic coefficient: for each
nontrivial even \(\psi\), \(\mathcal K_{N,\Lambda}(\psi)\) is the exact
character sum over the prime-power support of the original short kernel.
Thus the next estimate must combine cancellation in these supported
character sums with the Hardy--Gram entries, rather than estimate either
factor by its absolute maximum.  In particular, the proved smallness of
\(D_{N,\Lambda}\) cannot be used to discard
\(R_{N,\Lambda}\), and \eqref{eq:prime-off-diagonal-consequence} remains a
conditional transfer statement.

The coefficients \(\mathcal K_{N,\Lambda}(\psi)\) themselves have an exact
prime-sum form.  Put
\begin{equation}\label{eq:short-prime-support-parts}
\mathcal Q_{N,\Lambda}
:=\{r\in H:\Lambda(r)\varphi(r/N)\neq0\},
\qquad
\mathcal Q_{N,\Lambda}^{(2)}
:=\{r\in\mathcal Q_{N,\Lambda}:N-r\in\mathcal Q_{N,\Lambda}\}.
\end{equation}
The definition of \(\mathcal S_{N,\Lambda}\) through the antisymmetric
short-variable kernel shows that \(u_r\) can be nonzero only when at least
one of \(r\) and \(N-r\) belongs to \(\mathcal Q_{N,\Lambda}\).  Consequently
\(\mathcal S_{N,\Lambda}
=\mathcal Q_{N,\Lambda}\cup(-\mathcal Q_{N,\Lambda})\); no symmetry
assumption on the smooth weight itself is needed.

\begin{proposition}[Prime-character sums and the Goldbach overlap]
\label{prop:prime-character-Goldbach-overlap}
For every even character \(\psi\pmod N\),
\begin{equation}\label{eq:prime-character-overlap}
\boxed{\quad
\mathcal K_{N,\Lambda}(\psi)
=2\sum_{r\in\mathcal Q_{N,\Lambda}}\psi(r)
-\sum_{r\in\mathcal Q_{N,\Lambda}^{(2)}}\psi(r).\quad}
\end{equation}
In particular,
\begin{equation}\label{eq:prime-support-cardinality}
|\mathcal S_{N,\Lambda}|
=2|\mathcal Q_{N,\Lambda}|-|\mathcal Q_{N,\Lambda}^{(2)}|,
\end{equation}
and, unconditionally for even \(N\),
\begin{equation}\label{eq:Goldbach-overlap-count}
\boxed{\quad
|\mathcal Q_{N,\Lambda}^{(2)}|
=O_\varphi\!\left(\frac{N\mathfrak S(N)}{L^2}
+N^{1/2}L\right).\quad}
\end{equation}
Thus the off-diagonal form \eqref{eq:prime-trace-even-dual} is the
difference of a bilinear form with ordinary short-support prime-power
character coefficients and one whose coefficients are supported on the
Goldbach overlap.  The second coefficient set has a saving of a logarithmic
factor in cardinality, but this alone does not justify deleting its
bilinear contribution.
\end{proposition}

\begin{proof}
Inclusion--exclusion for
\(\mathcal Q_{N,\Lambda}\cup(-\mathcal Q_{N,\Lambda})\) gives
\[
\mathcal K_{N,\Lambda}(\psi)
=\sum_{r\in\mathcal Q_{N,\Lambda}}\psi(r)
+\sum_{r\in\mathcal Q_{N,\Lambda}}\psi(-r)
-\sum_{r\in\mathcal Q_{N,\Lambda}^{(2)}}\psi(r).
\]
Evenness gives \(\psi(-r)=\psi(r)\), proving
\eqref{eq:prime-character-overlap}; the case \(\psi=1\) gives
\eqref{eq:prime-support-cardinality}.

For \eqref{eq:Goldbach-overlap-count}, first suppose that both \(r\) and
\(N-r\) are prime.  On the fixed support of \(\varphi\), both integers
have logarithms comparable to \(L\).  Hence their number is at most a
constant times
\[
L^{-2}\sum_{n+m=N}\Lambda(n)\Lambda(m)
=O\!\left(\frac{N\mathfrak S(N)}{L^2}\right)
\]
by the Selberg upper-bound sieve.  If at least one of the two integers is
a higher prime power, counting squares and then all powers with exponent
at least \(3\) shows that there are only \(O(N^{1/2}+N^{1/3}L)\) possible
values up to \(N\); the bound \(O(N^{1/2}L)\) therefore covers all such
pairs.
Combining the two cases completes the proof.
\end{proof}

Under \(\GRH(N)\), the ordinary prime-power character sum also has a
uniform nontrivial bound.

\begin{corollary}[GRH bound for every supported character coefficient]
\label{cor:GRH-supported-character-coefficient}
Assume \(\GRH(N)\).  Uniformly in nontrivial even characters
\(\psi\pmod N\),
\begin{equation}\label{eq:GRH-short-prime-character}
\boxed{\quad
\sum_{r\in\mathcal Q_{N,\Lambda}}\psi(r)
=O_\varphi(N^{1/2}L^2)\quad}
\end{equation}
and consequently
\begin{equation}\label{eq:GRH-supported-character-coefficient}
\boxed{\quad
\mathcal K_{N,\Lambda}(\psi)
=O_\varphi\!\left(N^{1/2}L^2+
\frac{N\mathfrak S(N)}{L^2}\right).\quad}
\end{equation}
These are unweighted coefficient estimates, uniform in \(\psi\).  No such
bound is asserted for the principal character, which has a positive main
term.
\end{corollary}

\begin{proof}
Higher prime powers in \(\mathcal Q_{N,\Lambda}\) contribute
\(O(N^{1/2}L)\) to the unweighted sum, so only primes remain.  For a
nonprincipal primitive character of conductor \(q\mid N\), the smoothed
explicit formula under GRH and partial summation give the standard bound
\[
\sum_{p\leqslant x}\chi(p)
=O\!\left(x^{1/2}\log^2(qx)\right)
\qquad(x\leqslant N);
\]
see \cite{Davenport2000,IwaniecKowalski2004}.  Applying this at the two
fixed endpoints of the support of \(\varphi\) bounds the prime sum over
that support by \(O_\varphi(N^{1/2}L^2)\).  Every element of
\(\mathcal Q_{N,\Lambda}\) is coprime to \(N\), so an imprimitive \(\psi\)
agrees on the whole summation set with its primitive inducing character;
no additional imprimitivity error occurs.  This proves
\eqref{eq:GRH-short-prime-character}.  Substitution into
\eqref{eq:prime-character-overlap}, followed by the coefficient-free
bound \eqref{eq:Goldbach-overlap-count}, proves
\eqref{eq:GRH-supported-character-coefficient}.
\end{proof}

This is genuine arithmetic cancellation in every individual coefficient.
It is not, by itself, an estimate for \(R_{N,\Lambda}\): inserting
\eqref{eq:GRH-supported-character-coefficient} and then summing absolute
values of all Hardy--Gram entries loses the character-average structure
and does not improve the \(O(L^2)\) supported-trace envelope.  The next
step must therefore be a joint estimate in \(\psi\) and \(\chi\), or a
smoothed analogue that can exploit the explicit zero phases without
taking absolute values coefficient by coefficient.

A precise mean-square version of that joint estimate is furnished by
Plancherel on the even-character group.  For every even
\(\psi\pmod N\), put
\begin{equation}\label{eq:even-Gram-diagonal-sum}
\mathcal B_{N,\psi}
:=\sum_{\chi\in\cX}
\langle\mathfrak g_\chi,\mathfrak g_{\chi\psi}\rangle_{H_N},
\qquad
\mathcal B_{N,*}
:=\left(\sum_{\substack{\psi\pmod N\\\psi(-1)=1,\ \psi\neq1}}
|\mathcal B_{N,\psi}|^2\right)^{1/2}.
\end{equation}

\begin{proposition}[Mean-square criterion for a lower exponent]
\label{prop:even-mean-square-improvement}
Assume \(\GRH(N)\).  The supported character coefficients satisfy the
exact Plancherel identity
\begin{equation}\label{eq:prime-support-even-Plancherel}
\sum_{\psi(-1)=1}
|\mathcal K_{N,\Lambda}(\psi)|^2
=\varphi(N)|\mathcal S_{N,\Lambda}|.
\end{equation}
Consequently,
\begin{equation}\label{eq:offdiag-even-mean-square-dual}
|R_{N,\Lambda}|
\leqslant\frac{2\sqrt{|\mathcal S_{N,\Lambda}|}}
{\varphi(N)^{3/2}}\,\mathcal B_{N,*}.
\end{equation}
Let \(3/2\leqslant A\leqslant2\).  If
\begin{equation}\label{eq:even-mean-square-hypothesis}
\mathcal B_{N,*}\leqslant C_\varphi\varphi(N)L^A,
\end{equation}
then
\begin{equation}\label{eq:even-mean-square-consequence}
\boxed{\quad\begin{gathered}
R_{N,\Lambda}
=O_\varphi\!\left(L^{A-1/2}(\log\log N)^{1/2}\right),\\
m_{N,2}=O_\varphi\!\left(
L^{A+1/2}(\log\log N)^{1/2}+L^2\log\log N\right).
\end{gathered}\quad}
\end{equation}
In particular, the case \(A=2\) would give
\[
m_{N,2}=O_\varphi\!\left(L^{5/2}(\log\log N)^{1/2}\right),
\]
while the case \(A=3/2\) would give
\(m_{N,2}=O_\varphi(L^2\log\log N)\).  The estimate
\eqref{eq:even-mean-square-hypothesis} is not proved here.
\end{proposition}

\begin{proof}
The even characters form the dual group of \(H/\{\pm1\}\).  Since
\(\mathcal S_{N,\Lambda}\) is negation-invariant and
\(\mathcal K_{N,\Lambda}(\psi)\) is its character transform, even-character
orthogonality gives
\[
\sum_{\psi(-1)=1}|\mathcal K_{N,\Lambda}(\psi)|^2
=\frac{\varphi(N)}2
\sum_{r,s\in\mathcal S_{N,\Lambda}}
\bigl(\mathbf 1_{r=s}+\mathbf 1_{r=-s}\bigr)
=\varphi(N)|\mathcal S_{N,\Lambda}|.
\]
Deleting the principal term proves
\(\sum_{\psi\neq1}|\mathcal K_{N,\Lambda}(\psi)|^2
\leqslant\varphi(N)|\mathcal S_{N,\Lambda}|\).  Cauchy--Schwarz in
\eqref{eq:prime-trace-even-dual} therefore yields
\eqref{eq:offdiag-even-mean-square-dual}.

Under \eqref{eq:even-mean-square-hypothesis}, the bounds
\(|\mathcal S_{N,\Lambda}|=O(N/L)\) and
\(N/\varphi(N)=O(\log\log N)\) give
\[
|R_{N,\Lambda}|
\ll_\varphi\left(\frac{|\mathcal S_{N,\Lambda}|}{\varphi(N)}\right)^{1/2}L^A
\ll_\varphi L^{A-1/2}(\log\log N)^{1/2}.
\]
Theorem \ref{thm:prime-trace-diagonal-split} and \(P(N)=O_\varphi(L)\)
then imply
\[
J_{PP}=O_\varphi\!\left(
L^{A+1/2}(\log\log N)^{1/2}+L^2\log\log N\right).
\]
Finally, Cauchy--Schwarz and the uniform diagonal/model estimates give
\[
J_{PD}=O_\varphi\!\left(
L^{A/2+5/4}(\log\log N)^{1/4}+L^2(\log\log N)^{1/2}\right),
\]
and
\[
J_{PK}=O_\varphi\!\left(
L^{A/2+3/4}(\log\log N)^{5/4}
+L^{3/2}(\log\log N)^{3/2}\right).
\]
For \(3/2\leqslant A\leqslant2\), substitution together with
\(J_{DD}=O_\varphi(L^2)\), \(J_{DK}=O_\varphi(L\log\log N)\), and
\(J_{KK}=O_\varphi(L(\log\log N)^2)\) proves
\eqref{eq:even-mean-square-consequence}.
\end{proof}

The total nonprincipal Gram mean square also has an exact completed-row
form.  This identity determines precisely how much delocalization is needed
for each value of the exponent in
\eqref{eq:even-mean-square-hypothesis}.  Let
\(\mathcal R_N:=H/\{\pm1\}\), and for a representative \(r\) put
\[
E_{N,r}:=\|\mathsf p_{N,r}-\mathsf p_{N,-r}\|_{H_N}^2 .
\]
Since \(\sum_{r\in\mathcal R_N}E_{N,r}=A_N^{\mathrm{odd}}>0\), define the
normalized completed-row inverse participation ratio by
\begin{equation}\label{eq:completed-row-delocalization}
\mathcal D_N:=M\,\IPR((E_{N,r})_{r\in\mathcal R_N})
=\frac{M\sum_{r\in\mathcal R_N}E_{N,r}^2}
{(A_N^{\mathrm{odd}})^2}
\qquad(1\leqslant\mathcal D_N\leqslant M).
\end{equation}

\begin{proposition}[Exact completed-row fourth-moment duality]
\label{prop:completed-row-fourth-duality}
Assume \(\GRH(N)\).  Then
\begin{equation}\label{eq:completed-row-Parseval}
\boxed{\quad
\sum_{\psi(-1)=1}|\mathcal B_{N,\psi}|^2
=\frac{\varphi(N)^3}{8}
\sum_{r\in\mathcal R_N}E_{N,r}^2 ,
\qquad
\mathcal B_{N,1}=M A_N^{\mathrm{odd}} .\quad}
\end{equation}
Equivalently, the nonprincipal mean square satisfies
\begin{equation}\label{eq:nonprincipal-row-IPR}
\boxed{\quad
\mathcal B_{N,*}^2
=(M A_N^{\mathrm{odd}})^2(\mathcal D_N-1).\quad}
\end{equation}
Consequently, for \(3/2\leqslant A\leqslant2\), the condition
\begin{equation}\label{eq:row-delocalization-strength}
\mathcal D_N-1=O_\varphi(L^{2A-4})
\end{equation}
implies \(\mathcal B_{N,*}=O_\varphi(\varphi(N)L^A)\), and hence all the
conclusions of Proposition \ref{prop:even-mean-square-improvement}.
In particular, the uniform input \(A_N^{\mathrm{odd}}=O(L^2)\), together
with bounded completed-row delocalization
\(\mathcal D_N=O_\varphi(1)\), gives the case \(A=2\).  Reaching the
stronger target \(A=3/2\) by this route requires
\(\mathcal D_N=1+O_\varphi(L^{-1})\).
\end{proposition}

\begin{proof}
For \(r\in\mathcal R_N\), define
\[
\widehat a_N(r):=
\sum_{\chi,\eta\in\cX}\overline{\chi(r)}\eta(r)
\langle\mathfrak g_\chi,\mathfrak g_\eta\rangle_{H_N}.
\]
The completed-row expansion used to prove
\eqref{eq:prime-trace-even-dual} gives
\[
\mathsf p_{N,r}-\mathsf p_{N,-r}
=\frac2{\varphi(N)}\sum_{\chi\in\cX}
\overline{\chi(r)}\mathfrak g_\chi,
\qquad
\widehat a_N(r)=\frac{\varphi(N)^2}{4}E_{N,r}.
\]
Fix an odd character \(\chi_0\).  Writing \(\chi=\chi_0\alpha\) and \(\eta=\chi_0\beta\), with
\(\alpha,\beta\) even, gives
\[
\widehat a_N(r)
=\sum_{\alpha,\beta}\overline{\alpha(r)}\beta(r)
\langle\mathfrak g_{\chi_0\alpha},\mathfrak g_{\chi_0\beta}\rangle_{H_N}
=\sum_{\psi(-1)=1}\mathcal B_{N,\psi}\psi(r).
\]
Parseval on the group \(\mathcal R_N\) of order \(M\) therefore yields
\[
M\sum_{\psi(-1)=1}|\mathcal B_{N,\psi}|^2
=\sum_{r\in\mathcal R_N}|\widehat a_N(r)|^2 ,
\]
which is the first identity in \eqref{eq:completed-row-Parseval}.  The
principal value is
\[
\mathcal B_{N,1}=\sum_{\chi\in\cX}\|\mathfrak g_\chi\|^2
=M A_N^{\mathrm{odd}}.
\]
Applying \eqref{eq:support-residue-trace} with \(\mathcal S=H\) also gives
\[
\sum_{r\in\mathcal R_N}E_{N,r}
=\operatorname{tr}G_N=A_N^{\mathrm{odd}}.
\]
Subtracting the principal term from \eqref{eq:completed-row-Parseval} and
using \(\varphi(N)=2M\) proves \eqref{eq:nonprincipal-row-IPR}.
Finally, \(A_N^{\mathrm{odd}}=O(L^2)\) and \(M\leqslant\varphi(N)\) show
that \eqref{eq:row-delocalization-strength} implies
\eqref{eq:even-mean-square-hypothesis}.
\end{proof}

\begin{remark}\label{rem:two-stage-delocalization-warning}
The finite arithmetic vector and the completed-row energy vector must not
be identified without controlling both rotation stages.  In particular,
\(\CHI(N)=O(1)\) and \(A_U=O(1)\) alone do not formally imply a bound for
\(\mathcal D_N\), because the factor \(A_F\) in Proposition
\ref{prop:two-stage} is absent.  Already in the abstract interface, if
\(P\) is the normalized flat vector, \(F\) is a discrete Fourier matrix,
and \(U=I\), then \(\CHI=1\) and \(A_U=1\), but \(FP\) is a coordinate
vector and \(A_F=M\).  This is a logical interface counterexample, not an
arithmetic counterexample; it shows why a completed-row hypothesis must be
stated directly or supplemented by first-stage control.  The exact formula
\eqref{eq:nonprincipal-row-IPR} also rules out claiming the
\(L^2\log\log N\) second-energy estimate from bounded completed-row
delocalization alone.
\end{remark}

The pointwise estimate
\(|\mathcal B_{N,\psi}|\leqslant\sum_\chi\|\mathfrak g_\chi\|
\|\mathfrak g_{\chi\psi}\|\) yields only
\(\mathcal B_{N,*}=O(\varphi(N)^{3/2}L^2)\).  Thus already the case \(A=2\)
requires a square-root gain in the total even-character mean square, not
merely another coefficient-wise bound.  This is a precise fourth-order
zero-correlation target after insertion of the explicit formula; GRH is
used to define the completed Gram entries, but is not by itself a proof of
that gain.

The joint form can be reduced further by separating equal and unequal
Dirichlet coordinates.  This requires a truncation justification: the
unequal-coordinate double sum is not asserted to converge absolutely on
the Hardy boundaries.

\begin{lemma}[Hardy convergence of odd-character Dirichlet truncations]
\label{lem:odd-Dirichlet-Hardy-truncation}
Assume \(\GRH(N)\).  For \(\chi\in\cX\) and \(Y\geqslant2\), put
\[
\mathfrak g_{\chi,Y}(s):=-\frac1{1+s}
\sum_{n\leqslant Y}\Lambda(n)\chi(n)n^{-1/2-s}.
\]
Then \(\mathfrak g_{\chi,Y}\to\mathfrak g_\chi\) strongly in
\(H_N\) as \(Y\to\infty\).
\end{lemma}

\begin{proof}
Every odd character is nonprincipal.  Under GRH, its prime-power sum
satisfies
\[
\sum_{n\leqslant u}\Lambda(n)\chi(n)
=O\!\left(u^{1/2}\log^2(Nu)\right)
\qquad(u\geqslant2),
\]
uniformly in the odd characters modulo \(N\).  Partial summation therefore
shows that the positive prime-power Dirichlet series converges on every
line \(\Repart s=x>0\), with tail
\[
\sum_{n>Y}\Lambda(n)\chi(n)n^{-1/2-x-it}
=O\!\left(Y^{-x}\log^2(NY)\right),
\]
uniformly in \(t\).  Its limit is \(-g_\chi(x+it)\), which proves pointwise
convergence on both Hardy boundaries.  For
\(x\in\{\alpha_N,\beta\}\), optimizing the displayed tail majorant over
\(Y\) gives a uniform \(O(L^2)\) bound.  Together with the standard GRH
bound \(g_\chi(x+it)=O(\log^2(N(|t|+2)))\), this supplies a fixed majorant
whose square is integrable against \(|1+x+it|^{-2}\dd t\).  Dominated
convergence on the two boundaries proves strong convergence in \(H_N\).
\end{proof}

Define the absolutely convergent equal-coordinate series
\begin{equation}\label{eq:supported-equal-coordinate}
E_{N,\Lambda}^{=}
:=\sum_{x\in\{\alpha_N,\beta\}}\frac{\pi}{1+x}
\sum_{\substack{n\geqslant1\\n\bmod N\in\mathcal S_{N,\Lambda}}}
\Lambda(n)^2n^{-1-2x}.
\end{equation}
For \(Y\geqslant2\), also define the finite signed unequal-coordinate sum
\begin{equation}\label{eq:supported-unequal-truncation}
X_{N,\Lambda,Y}^{\neq}
:=\sum_{\substack{n,m\leqslant Y,\ n\neq m\\
n\bmod N\in\mathcal S_{N,\Lambda}}}
\frac{\Lambda(n)\Lambda(m)}{\sqrt{nm}}
\bigl(\mathbf 1_{n\equiv m\pmod N}
-\mathbf 1_{n\equiv-m\pmod N}\bigr)
\mathcal K_N(n,m),
\end{equation}
where \(\mathcal K_N\) is the positive monomial kernel
\eqref{eq:monomial-hardy-kernel}.

\begin{theorem}[Sieve closure of the equal-coordinate joint form]
\label{thm:equal-coordinate-sieve-closure}
The numerical series in \eqref{eq:supported-equal-coordinate} satisfies,
unconditionally,
\begin{equation}\label{eq:supported-equal-bound}
\boxed{\quad
0\leqslant E_{N,\Lambda}^{=}
=O_\varphi(L\log\log N).\quad}
\end{equation}
Under \(\GRH(N)\), \(X_{N,\Lambda}^{\neq}
:=\lim_{Y\to\infty}X_{N,\Lambda,Y}^{\neq}\) exists and
\begin{equation}\label{eq:supported-unequal-reduction}
\boxed{\quad
\operatorname{tr}G_{N,\Lambda}
=E_{N,\Lambda}^{=}+X_{N,\Lambda}^{\neq}
=X_{N,\Lambda}^{\neq}+O_\varphi(L\log\log N).\quad}
\end{equation}
Equivalently,
\begin{equation}\label{eq:off-diagonal-unequal-reduction}
R_{N,\Lambda}
=X_{N,\Lambda}^{\neq}+O_\varphi(L\log\log N),
\qquad
X_{N,\Lambda}^{\neq}\geqslant-O_\varphi(L\log\log N).
\end{equation}
Thus the equal-coordinate part is no longer an obstruction.  Every
possible \(L^2\)-scale contribution to either the supported trace or its
off-diagonal character form must come from the signed unequal-coordinate
limit.  In particular,
\begin{equation}\label{eq:unequal-coordinate-transfer}
X_{N,\Lambda}^{\neq}=O_\varphi(L\log\log N)
\quad\Longrightarrow\quad
m_{N,2}=O_\varphi(L^2\log\log N).
\end{equation}
The limit in \eqref{eq:supported-unequal-reduction} is a symmetric
Dirichlet truncation limit; no absolute convergence of the
unequal-coordinate double series is claimed.
\end{theorem}

\begin{proof}
For a reduced residue \(r\), define the truncated odd residue row by
\[
\mathsf d_{N,r,Y}(s):=-\frac1{1+s}
\sum_{\substack{n\leqslant Y\\n\equiv r\pmod N}}
\Lambda(n)n^{-1/2-s}
+\frac1{1+s}
\sum_{\substack{n\leqslant Y\\n\equiv-r\pmod N}}
\Lambda(n)n^{-1/2-s}.
\]
Full-character inversion and Lemma
\ref{lem:odd-Dirichlet-Hardy-truncation} give
\(\mathsf d_{N,r,Y}\to\mathsf p_{N,r}-\mathsf p_{N,-r}\) in \(H_N\).
Consequently, the finite character identity in Theorem
\ref{thm:prime-trace-diagonal-split} remains valid in the limit for the
truncated rows, and
\[
\frac12\sum_{r\in\mathcal S_{N,\Lambda}}
\|\mathsf d_{N,r,Y}\|_{H_N}^2
\longrightarrow\operatorname{tr}G_{N,\Lambda}.
\]
Expanding the finite left-hand side with
\eqref{eq:monomial-hardy-kernel} gives exactly
\(E_{N,\Lambda,Y}^{=}+X_{N,\Lambda,Y}^{\neq}\), where
\(E_{N,\Lambda,Y}^{=}\) is the truncation of
\eqref{eq:supported-equal-coordinate}.  The equal-coordinate terms are
positive and absolutely convergent.  This proves the existence of the
limit \(X_{N,\Lambda}^{\neq}\) and the first identity in
\eqref{eq:supported-unequal-reduction}, once the unconditional estimate
\eqref{eq:supported-equal-bound} has been proved.

To prove that estimate, fix \(x\in\{\alpha_N,\beta\}\) and consider
\[
E_{N,\Lambda,x}^{=}
:=\sum_{n\bmod N\in\mathcal S_{N,\Lambda}}
\Lambda(n)^2n^{-1-2x}.
\]
By the definition of the short-kernel support, every summand has a
representation \(n=jN+q\) with \(j\geqslant0\), or \(n=jN-q\) with
\(j\geqslant1\), where \(q\in\mathcal Q_{N,\Lambda}\).  There are at most
two such representations.  The bounded-\(j\) terms contribute \(O(L)\),
because \(q\) and \(n\) are then comparable to \(N\), their weights are at
most \(L^2\), and there are \(O(N/L)\) possible short prime powers.

First let \(q\) range over genuine primes.  Then
\(\Lambda(q)\asymp_\varphi L\), while \(\Lambda(n)\leqslant\log n\), and
hence
\[
\Lambda(n)^2\ll_\varphi
\frac{\log n}{L}\Lambda(q)\Lambda(n).
\]
Choose a fixed nonnegative smooth weight \(\rho\) which equals \(1\) on
the support of \(\varphi\) and is supported in a slightly larger fixed
subinterval of \((0,1)\).  For every fixed \(j\geqslant1\), the uniform
Selberg upper-bound sieve used in \eqref{eq:block-total-variation},
applied with \(\rho\), gives
\[
\sum_q\Lambda(q)\Lambda(jN\pm q)\rho(q/N)
\ll_\varphi N\mathfrak S(jN).
\]
Since \(\rho(q/N)=1\) whenever \(q\in\mathcal Q_{N,\Lambda}\), this also
majorizes the corresponding unweighted prime-pair sum.
Since \(n\asymp jN\) on these terms, the prime-\(q\) contribution is
therefore
\begin{equation}\label{eq:equal-prime-sieve-majorant}
E_{N,\Lambda,x,\mathrm{pr}}^{=}
\ll_\varphi \frac{N^{-2x}}L
\sum_{j\geqslant1}\log(jN)\mathfrak S(jN)j^{-1-2x}+O(L).
\end{equation}
Summing in dyadic intervals and using the mean-value estimate
\eqref{eq:singular-mean} yield
\[
\sum_{j\geqslant1}\log(jN)\mathfrak S(jN)j^{-1-2x}
\ll \mathfrak S(N)\left(\frac Lx+\frac1{x^2}\right)
\qquad(x\in\{\alpha_N,\beta\}).
\]
At \(x=\alpha_N=1/L\), the right side of
\eqref{eq:equal-prime-sieve-majorant} is
\(O_\varphi(\mathfrak S(N)L)\); at \(x=\beta\), it is
\(O_\varphi(\mathfrak S(N))\).

It remains to consider higher prime powers \(q\).  Their number up to
\(N\) is \(O(N^{1/2}L)\).  Without using any sieve, their contribution is
at most a constant times
\[
N^{1/2}L\,N^{-1-2x}
\sum_{j\geqslant1}\log^2(jN)j^{-1-2x}+O(L).
\]
Another dyadic summation bounds this by
\(O(N^{-1/2}L^4)\) at \(x=\alpha_N\) and by
\(O(N^{-3/4}L^3)\) at \(x=\beta\).  Combining the prime and higher-prime
power parts and summing the two positive constants
\(\pi/(1+x)\) proves \eqref{eq:supported-equal-bound}.

Finally, \eqref{eq:supported-unequal-reduction} and
\(D_{N,\Lambda}=O(L\log\log N)\) give
\[
R_{N,\Lambda}
=\operatorname{tr}G_{N,\Lambda}-D_{N,\Lambda}
=X_{N,\Lambda}^{\neq}+O_\varphi(L\log\log N).
\]
Nonnegativity of the supported trace gives the displayed lower bound for
\(X_{N,\Lambda}^{\neq}\).  The implication
\eqref{eq:unequal-coordinate-transfer} then follows from Theorem
\ref{thm:prime-trace-diagonal-split}.
\end{proof}

The next proposition records two precise routes to the remaining upper
bound.  The first is one-sided: negative unequal-coordinate contributions
would be harmless.  The second identifies a critical large-sieve
gain that would suffice, and shows why this gain cannot follow from support
cardinality alone.

\begin{proposition}[Sign and localized large-sieve criteria]
\label{prop:unequal-sign-and-large-sieve}
Assume \(\GRH(N)\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(X_{N,\Lambda}^{\neq}\leqslant0\), then
\begin{equation}\label{eq:unequal-nonpositive-closure}
0\leqslant\operatorname{tr}G_{N,\Lambda}
\leqslant E_{N,\Lambda}^{=}
=O_\varphi(L\log\log N),
\end{equation}
and consequently
\(X_{N,\Lambda}^{\neq}=O_\varphi(L\log\log N)\) and
\(m_{N,2}=O_\varphi(L^2\log\log N)\).  More generally, the same conclusion
holds if \(X_{N,\Lambda}^{\neq}
\leqslant C_\varphi L\log\log N\); no absolute-value estimate is needed.

\item For \(a=(a_\chi)_{\chi\in\cX}\subset H_N\), define
\[
A_a(r):=\sum_{\chi\in\cX}a_\chi\overline{\chi(r)}
\qquad(r\in H).
\]
Suppose that the actual completed odd-character vectors satisfy the
localized estimate
\begin{equation}\label{eq:critical-prime-large-sieve}
\sum_{r\in\mathcal S_{N,\Lambda}}
\|A_{\mathfrak g}(r)\|_{H_N}^2
\leqslant C_\varphi\frac NL
\sum_{\chi\in\cX}\|\mathfrak g_\chi\|_{H_N}^2 .
\end{equation}
Then \eqref{eq:unequal-coordinate-transfer} applies.  On the other hand, no
such bound with a fixed constant \(C_\varphi\) can hold for every choice of
the coefficient vectors \(a_\chi\), even if their odd inverse transform is
required to be supported in \(\mathcal S_{N,\Lambda}\).  Thus
\eqref{eq:critical-prime-large-sieve} must use the arithmetic structure of
\(\mathfrak g_\chi\), rather than only the sparsity of the support.
\end{enumerate}
\end{proposition}

\begin{proof}
Part (i) is immediate from
\(\operatorname{tr}G_{N,\Lambda}=E_{N,\Lambda}^{=}
+X_{N,\Lambda}^{\neq}\), nonnegativity of the trace, and
\eqref{eq:supported-equal-bound}.  The final assertion follows by combining
the one-sided hypothesis with the proved lower bound in
\eqref{eq:off-diagonal-unequal-reduction}.

For (ii), the odd-row inversion formula gives
\[
A_{\mathfrak g}(r)=\frac{\varphi(N)}2
\bigl(\mathsf p_{N,r}-\mathsf p_{N,-r}\bigr).
\]
Consequently, by \eqref{eq:support-residue-trace},
\[
\sum_{r\in\mathcal S_{N,\Lambda}}\|A_{\mathfrak g}(r)\|^2
=\frac{\varphi(N)^2}{4}
\sum_{r\in\mathcal S_{N,\Lambda}}
\|\mathsf p_{N,r}-\mathsf p_{N,-r}\|^2
=\frac{\varphi(N)^2}{2}\operatorname{tr}G_{N,\Lambda}.
\]
Since \(M=\varphi(N)/2\), substitution of
\eqref{eq:critical-prime-large-sieve} therefore yields
\[
\operatorname{tr}G_{N,\Lambda}
\leqslant C_\varphi\frac{N}{L\varphi(N)}A_N^{\mathrm{odd}}.
\]
Using \(N/\varphi(N)=O(\log\log N)\) and
\(A_N^{\mathrm{odd}}=O(L^2)\) gives the required supported-trace bound;
Theorem \ref{thm:equal-coordinate-sieve-closure} then proves both remaining
claims.

Finally, odd Plancherel in \eqref{eq:odd-Plancherel} gives, for every
coefficient family \(a\),
\[
\sum_{r\in H}\|A_a(r)\|^2=M\sum_{\chi\in\cX}\|a_\chi\|^2 .
\]
Choose \(a\) so that \(A_a\) is supported in
\(\mathcal S_{N,\Lambda}\); every odd function on that support occurs in
this way.  The left sum then equals the sum over
\(\mathcal S_{N,\Lambda}\), so the purported general
\(C_\varphi N/L\) bound would imply
\(M\leqslant C_\varphi N/L\).  This is false for sufficiently large \(N\).
Indeed, \(N/\varphi(N)=O(\log\log N)\) gives
\(M\geqslant cN/\log\log N\) for some absolute \(c>0\), and hence
\[
\frac{ML}{N}\geqslant \frac{cL}{\log\log N}\longrightarrow\infty .
\]
Thus sparse support by itself cannot supply the critical factor.
\end{proof}

In particular, proving nonpositivity of finite numerical truncations would
not suffice: a uniform bound, or direct control of the limit, is required.
Likewise, inserting a pointwise GRH bound for every character coefficient
into \eqref{eq:critical-prime-large-sieve} would lose precisely the joint
structure that the proposition isolates.

The supported Gram spectrum can also be written entirely in the arithmetic
residue basis.  This removes the auxiliary character eigenbasis from the
high-spectrum problem and leads to an exact fourth-order prime-correlation
formula.  For a negation-invariant \(\mathcal S\subset H\), define
\begin{equation}\label{eq:residue-high-Gram-kernel}
H_{N,\mathcal S}(r,s):=\frac12
\left\langle \mathsf p_{N,r}-\mathsf p_{N,-r},
\mathsf p_{N,s}-\mathsf p_{N,-s}\right\rangle_{H_N}
\qquad(r,s\in\mathcal S).
\end{equation}
For \(Y\geqslant2\), let \(H_{N,\mathcal S,Y}\) be the matrix obtained by
replacing both completed rows by their symmetric truncations
\(\mathsf d_{N,r,Y}\).

\begin{theorem}[Arithmetic Hilbert--Schmidt control of the high Gram spectrum]
\label{thm:high-Gram-residue-fourth}
Assume \(\GRH(N)\), and let \(\mathcal S\subset H\) be negation-invariant.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The matrix \(H_{N,\mathcal S}\) is positive semidefinite, and its
nonzero eigenvalues, including multiplicities, are exactly those of
\(G_{N,\mathcal S}\).  Moreover,
\(H_{N,\mathcal S,Y}\to H_{N,\mathcal S}\) in matrix norm and
\begin{equation}\label{eq:high-Gram-residue-HS}
\operatorname{tr}G_{N,\mathcal S}
=\operatorname{tr}H_{N,\mathcal S},
\qquad
\operatorname{tr}G_{N,\mathcal S}^2
=\operatorname{tr}H_{N,\mathcal S}^2
=\frac14\sum_{r,s\in\mathcal S}
\left|\left\langle\mathsf p_{N,r}-\mathsf p_{N,-r},
\mathsf p_{N,s}-\mathsf p_{N,-s}\right\rangle\right|^2 .
\end{equation}
For the genuine prime-power support
\(\mathcal S_{N,\Lambda}\), the arithmetic quadratic form becomes
\begin{equation}\label{eq:JPP-residue-kernel}
\boxed{\quad J_{PP}=\frac12\,u^*H_{N,\Lambda}u,
\qquad H_{N,\Lambda}:=H_{N,\mathcal S_{N,\Lambda}}.\quad}
\end{equation}
Thus, if \(\mu_j\) and \(v_j\) are the eigenvalues and orthonormal
eigenvectors of \(H_{N,\Lambda}\), the weights
\(w_{u,N}(j):=|v_j^*u|^2/2\) satisfy
\begin{equation}\label{eq:residue-arithmetic-spectral-weights}
\sum_jw_{u,N}(j)=P(N),
\qquad J_{PP}=\sum_j\mu_jw_{u,N}(j).
\end{equation}

\item Let \(E_{N,\mathcal S,Y}^{=}\) be the truncation of
\eqref{eq:supported-equal-coordinate} with
\(\mathcal S_{N,\Lambda}\) replaced by \(\mathcal S\).  Define the
same-pair sector and the remaining signed quadruple form by
\begin{equation}\label{eq:fourth-signed-remainder-def}
\begin{aligned}
\mathcal D_{N,\mathcal S,Y}^{\mathrm{pair}}
&:=\sum_{\substack{n,m\leqslant Y\\
n\bmod N,\,m\bmod N\in\mathcal S}}
\frac{\Lambda(n)^2\Lambda(m)^2}{nm}\,\mathcal K_N(n,m)^2,\\
\mathcal R_{N,\mathcal S,Y}^{\neq}
&:=\operatorname{tr}H_{N,\mathcal S,Y}^2
-\mathcal D_{N,\mathcal S,Y}^{\mathrm{pair}} .
\end{aligned}
\end{equation}
The same-pair sector satisfies the uniform bound
\begin{equation}\label{eq:same-pair-fourth-bound}
\boxed{\quad
0\leqslant\mathcal D_{N,\mathcal S,Y}^{\mathrm{pair}}
\leqslant\bigl(E_{N,\mathcal S,Y}^{=}\bigr)^2 .\quad}
\end{equation}
In particular, this controls not only the strictly equal terms
\(a=b=n=m\), but also all the positive same-pair terms with \(n\neq m\).
The full fourth-order expansion is
\begin{equation}\label{eq:fourth-prime-quadruple-expansion}
\begin{aligned}
\operatorname{tr}H_{N,\mathcal S,Y}^2
=\sum_{\substack{n,m,a,b\leqslant Y\\
n\bmod N,\,m\bmod N\in\mathcal S}}
&\frac{\Lambda(n)\Lambda(m)\Lambda(a)\Lambda(b)}{\sqrt{nmab}}
\,\mathcal K_N(n,m)\mathcal K_N(a,b)\\
&\times\bigl(\mathbf 1_{a\equiv n\pmod N}
-\mathbf 1_{a\equiv-n\pmod N}\bigr)\\
&\times\bigl(\mathbf 1_{b\equiv m\pmod N}
-\mathbf 1_{b\equiv-m\pmod N}\bigr),
\end{aligned}
\end{equation}
and \(\mathcal R_{N,\mathcal S,Y}^{\neq}\) is obtained by deleting the
exact same-pair sector \((a,b)=(n,m)\).  Consequently, the limits
\(\mathcal D_{N,\mathcal S}^{\mathrm{pair}}\) and
\(\mathcal R_{N,\mathcal S}^{\neq}\) exist and
\begin{equation}\label{eq:high-Gram-fourth-split}
\boxed{\quad
\operatorname{tr}G_{N,\mathcal S}^2
=\mathcal D_{N,\mathcal S}^{\mathrm{pair}}
+\mathcal R_{N,\mathcal S}^{\neq}
\leqslant\bigl(E_{N,\mathcal S}^{=}\bigr)^2
+\max\{0,\mathcal R_{N,\mathcal S}^{\neq}\}.\quad}
\end{equation}
No absolute convergence of the remaining signed quadruple series is
asserted.

\item For \(Z>0\), if \(\mathcal N_{N,\mathcal S}(Z)\) counts the
eigenvalues of \(G_{N,\mathcal S}\) exceeding \(Z\), then
\begin{equation}\label{eq:high-Gram-count-fourth}
\begin{aligned}
\mathcal N_{N,\mathcal S}(Z)
&\leqslant Z^{-2}\left(\bigl(E_{N,\mathcal S}^{=}\bigr)^2
+\max\{0,\mathcal R_{N,\mathcal S}^{\neq}\}\right),\\
\|G_{N,\mathcal S}\|^2
&\leqslant\bigl(E_{N,\mathcal S}^{=}\bigr)^2
+\max\{0,\mathcal R_{N,\mathcal S}^{\neq}\}.
\end{aligned}
\end{equation}
For the actual prime-power support, put
\(\mathcal D_{N,\Lambda}^{\mathrm{pair}}
:=\mathcal D_{N,\mathcal S_{N,\Lambda}}^{\mathrm{pair}}\) and
\(\mathcal R_{N,\Lambda}^{\neq}
:=\mathcal R_{N,\mathcal S_{N,\Lambda}}^{\neq}\).  Then
\begin{equation}\label{eq:high-Gram-fourth-alternative}
\boxed{\quad\begin{gathered}
\mathcal R_{N,\Lambda}^{\neq}
\geqslant-O_\varphi\!\left(L^2(\log\log N)^2\right),\\
\|G_{N,\Lambda}\|
\leqslant C_\varphi\Bigl(L\log\log N
+\max\{0,\mathcal R_{N,\Lambda}^{\neq}\}^{1/2}\Bigr).
\end{gathered}\quad}
\end{equation}
In particular, if
\(\mathcal R_{N,\Lambda}^{\neq}=O_\varphi(L^{2B})\) for some
\(1\leqslant B\leqslant2\), then
\(m_{N,2}=O_\varphi(L^{B+1}+L^2\log\log N)\).  Conversely, a high Gram
peak \(\|G_{N,\Lambda}\|\geqslant Y\) forces
\[
\mathcal R_{N,\Lambda}^{\neq}
\geqslant Y^2-O_\varphi\!\left(L^2(\log\log N)^2\right).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Let \(C_{\mathcal S}\) be the matrix with entries
\(\chi(r)\), where \(r\in\mathcal S\) and \(\chi\in\cX\).  Odd-character
orthogonality gives \(C_{\mathcal S}^*C_{\mathcal S}=2M I\) when
\(\mathcal S=H\), and
\(\Pi_{\mathcal S}=(2M)^{-1}C_{\mathcal S}^*C_{\mathcal S}\) is the
orthogonal projection onto the coefficient vectors whose odd inverse
transforms are supported in \(\mathcal S\).  Writing
\(B_{\chi,\eta}=\langle\mathfrak g_\chi,\mathfrak g_\eta\rangle\), we have
\(G_N=B/M\) and
\[
H_{N,\mathcal S}=\frac1{2M^2}C_{\mathcal S}BC_{\mathcal S}^*
=\frac1{2M}C_{\mathcal S}G_NC_{\mathcal S}^*.
\]
The cyclic eigenvalue identity for \(A^*A\) and \(AA^*\) now proves that
the nonzero eigenvalues of \(H_{N,\mathcal S}\) and
\(\Pi_{\mathcal S}G_N\Pi_{\mathcal S}=G_{N,\mathcal S}\) agree.  The trace
identities follow immediately.  Strong convergence of the truncated rows
proves matrix-norm convergence, since \(\mathcal S\) is finite.

For \eqref{eq:JPP-residue-kernel}, the transform
\[
P_\chi=\frac12\sum_{r\in H}u_r\chi(r)
\]
gives \(\mathsf p_N^*B\mathsf p_N=(M^2/4)u^*Du\), where
\(D=2H_{N,\Lambda}\) on the support of \(u\).  Hence
\[
J_{PP}=\frac1{M^2}\mathsf p_N^*B\mathsf p_N
=\frac14u^*Du=\frac12u^*H_{N,\Lambda}u .
\]
The spectral-weight formulas follow by diagonalizing
\(H_{N,\Lambda}\) and using \(\|u\|_2^2=2P(N)\).

For (ii), expand the truncated entries with the monomial pairing kernel.
If \(\epsilon_N(n;r):=\mathbf 1_{n\equiv r}
-\mathbf 1_{n\equiv-r}\), then
\[
\sum_{r\in\mathcal S}\epsilon_N(n;r)\epsilon_N(a;r)
=2\,\mathbf 1_{n\bmod N\in\mathcal S}
\bigl(\mathbf 1_{a\equiv n}-\mathbf 1_{a\equiv-n}\bigr).
\]
Applying this in both residue sums in
\[
\operatorname{tr}H_{N,\mathcal S,Y}^2
=\frac14\sum_{r,s\in\mathcal S}\left|\left\langle
\mathsf d_{N,r,Y}-\mathsf d_{N,-r,Y},
\mathsf d_{N,s,Y}-\mathsf d_{N,-s,Y}\right\rangle\right|^2
\]
proves \eqref{eq:fourth-prime-quadruple-expansion}.  The exact same-pair
sector \((a,b)=(n,m)\) is precisely
\(\mathcal D_{N,\mathcal S,Y}^{\mathrm{pair}}\).

To prove \eqref{eq:same-pair-fourth-bound}, fix
\(x\in\{\alpha_N,\beta\}\) and \(n\leqslant m\).  Direct calculation gives
\[
\mathcal K_x(n,n)\mathcal K_x(m,m)-\mathcal K_x(n,m)^2
=\left(\frac{\pi}{1+x}\right)^2n^{-2x}m^{-2x}
\left(1-(n/m)^{2+2x}\right)\geqslant0,
\]
where \(\mathcal K_x\) is the summand indexed by \(x\) in the definition
of \(\mathcal K_N\).  The case \(n\geqslant m\) follows by symmetry.
Thus every two-by-two principal matrix of each \(\mathcal K_x\), and hence
of \(\mathcal K_N\), is positive semidefinite.  Therefore
\(\mathcal K_N(n,m)^2\leqslant
\mathcal K_N(n,n)\mathcal K_N(m,m)\).  Multiplying by
\(\Lambda(n)^2\Lambda(m)^2/(nm)\) and summing proves
\eqref{eq:same-pair-fourth-bound}, because
\[
E_{N,\mathcal S,Y}^{=}
=\sum_{\substack{n\leqslant Y\\n\bmod N\in\mathcal S}}
\frac{\Lambda(n)^2}{n}\mathcal K_N(n,n).
\]
The same-pair terms are nonnegative and bounded by
\((E_{N,\mathcal S}^{=})^2\), so their symmetric truncations converge.
Matrix convergence then gives the limit of
\(\mathcal R_{N,\mathcal S,Y}^{\neq}\) and
\eqref{eq:high-Gram-fourth-split}.

The counting bound in (iii) is the second-moment form of Markov's
inequality, and the norm bound follows from
\(\|G_{N,\mathcal S}\|^2\leqslant
\operatorname{tr}G_{N,\mathcal S}^2\).  For
\(\mathcal S_{N,\Lambda}\), Theorem
\ref{thm:equal-coordinate-sieve-closure} gives
\(E_{N,\Lambda}^{=}=O_\varphi(L\log\log N)\).  The lower bound for
\(\mathcal R_{N,\Lambda}^{\neq}\) follows from
\(\operatorname{tr}G_{N,\Lambda}^2\geqslant0\) and
\(\mathcal D_{N,\Lambda}^{\mathrm{pair}}
\leqslant(E_{N,\Lambda}^{=})^2\), while the preceding norm estimate gives
the displayed upper bound.  The final energy transfer uses
\(J_{PP}\leqslant P(N)\|G_{N,\Lambda}\|\), \(P(N)=O_\varphi(L)\), and
Proposition \ref{prop:P-spectral-mean}.  The necessary condition for a
high peak follows by rearranging the same second-moment inequality.
\end{proof}

Thus the high Gram spectrum has a completely arithmetic second-moment
obstruction.  The entire exact same-pair sector, including its positive
\(n\neq m\) terms, is already bounded by
\((E_{N,\Lambda}^{=})^2=O_\varphi(L^2(\log\log N)^2)\).  Any larger
spectral peak requires a positive unequal-pair remainder
\(\mathcal R_{N,\Lambda}^{\neq}\) in
\eqref{eq:fourth-prime-quadruple-expansion}; conversely, cancellation in
that remainder controls both the number and the size of high Gram
eigenvalues.  At present the general bound
\(\mathcal R_{N,\Lambda}^{\neq}=O(L^4)\), which follows from
\(0\leqslant\operatorname{tr}G_{N,\Lambda}^2
\leqslant(\operatorname{tr}G_{N,\Lambda})^2=O(L^4)\), yields no exponent
improvement.

Define the completed same-residue and cross-residue Gram energies by
\[
\mathsf S_N^{\mathrm{res}}:=\sum_r u_r^2
\|\mathsf p_{N,r}\|_{H_N}^2,
\qquad
\mathsf C_N^{\mathrm{res}}:=
\sum_{\substack{r,r'\\r\neq r'}}u_ru_{r'}
\langle\mathsf p_{N,r},\mathsf p_{N,r'}\rangle_{H_N},
\]
where \(u_r=\omega_N(r)/\sqrt N\). Since
\(\mathsf u_N=\sum_ru_r\mathsf p_{N,r}\), these are finite residue sums and
\(\|\mathsf u_N\|^2=\mathsf S_N^{\mathrm{res}}
+\mathsf C_N^{\mathrm{res}}\).

\begin{theorem}[Negligible completed same-residue energy]
\label{thm:completed-same-residue}
Under \(\GRH(N)\),
\begin{equation}\label{eq:completed-residue-bound}
\boxed{\quad
0\leqslant\mathsf S_N^{\mathrm{res}}
=O_\varphi\!\left(\frac{L^4}{N}\right),
\qquad
\mathsf C_N^{\mathrm{res}}
=\|\mathsf u_N\|_{H_N}^2
+O_\varphi\!\left(\frac{L^4}{N}\right)
\geqslant-O_\varphi\!\left(\frac{L^4}{N}\right).\quad}
\end{equation}
Consequently, if \(\|\mathsf u_N\|^2\to\infty\) along a sequence, then
\(\mathsf C_N^{\mathrm{res}}/\|\mathsf u_N\|^2\to1\). Thus the completed
cross-residue part cannot supply non-negligible negative compensation:
essentially all of a large completed long-row norm is positive
cross-residue energy.

This theorem concerns the analytically completed residue vectors. It does
not assert the same bound for every sharp finite truncation, because the
Hardy norm of a partial Dirichlet sum need not be bounded by that of its
completed vector.
\end{theorem}

\begin{proof}
Lemma \ref{lem:full-character-residue} and the pointwise bound
\(|u_r|^2\ll_\varphi L^2/N\) give
\[
0\leqslant\mathsf S_N^{\mathrm{res}}
\leqslant\Bigl(\max_r|u_r|^2\Bigr)
\sum_r\|\mathsf p_{N,r}\|^2
=O_\varphi(L^4/N).
\]
The remaining formulas follow by subtracting this quantity from the exact
identity \(\|\mathsf u_N\|^2=\mathsf S_N^{\mathrm{res}}
+\mathsf C_N^{\mathrm{res}}\). The final assertion is immediate.
\end{proof}

The higher-prime-power row can also be continued directly on the Hardy
boundaries, without any prime-pair input. Put
\begin{equation}\label{eq:higher-prime-power-row}
\mathcal U_{N,\eta}(s):=\frac1{\sqrt N}
\sum_{j\geqslant1}\sum_r\omega_N(r)\eta(n_{j,r})
n_{j,r}^{-1/2-s},
\qquad
\mathcal U_{N,\mathrm{pr}}:=\mathcal U_N-\mathcal U_{N,\eta},
\end{equation}
and write \(\mathsf u_{N,\eta}=\mathcal U_{N,\eta}/(1+s)\) and
\(\mathsf u_{N,\mathrm{pr}}=\mathcal U_{N,\mathrm{pr}}/(1+s)\). For a
finite \(F\subset\mathcal I_N\), let
\(\mathsf u_{N,F}^{\mathrm{pr}}\) and
\(\mathsf u_{N,F}^{\eta}\) be the finite vectors obtained by replacing
\(\Lambda\) in \(\mathsf u_{N,F}\) by \(\Lambda_{\mathrm{pr}}\) and
\(\eta\), respectively.

\begin{theorem}[Prime-supported Hardy rows and truncation equivalence]
\label{thm:prime-hardy-truncation}
The series for \(\mathcal U_{N,\eta}\) converges absolutely for
\(\Repart s>0\), including both Hardy boundaries, and
\begin{equation}\label{eq:eta-hardy-energy}
\boxed{\quad
\|\mathsf u_{N,\eta}\|_{H_N}^2
=O_\varphi\!\left(\frac{L^6}{N}\right).\quad}
\end{equation}
Under \(\GRH(N)\), \(\mathsf u_{N,\mathrm{pr}}\) therefore exists in
\(H_N\) and
\begin{equation}\label{eq:prime-hardy-approximation}
\mathsf u_N=\mathsf u_{N,\mathrm{pr}}+\mathsf u_{N,\eta},
\qquad
\|\mathsf u_N-\mathsf u_{N,\mathrm{pr}}\|_{H_N}
=O_\varphi(L^3N^{-1/2}).
\end{equation}
Moreover, for every exhaustion \(F_m\uparrow\mathcal I_N\) by finite sets,
\(\mathsf u_{N,F_m}^{\eta}\to\mathsf u_{N,\eta}\) strongly in \(H_N\),
and
\begin{equation}\label{eq:prime-truncation-equivalence}
\mathsf u_{N,F_m}\to\mathsf u_N\ \text{strongly}
\quad\Longleftrightarrow\quad
\mathsf u_{N,F_m}^{\mathrm{pr}}
\to\mathsf u_{N,\mathrm{pr}}\ \text{strongly}.
\end{equation}
The same equivalence holds for uniform boundedness of the two sequences
of truncation norms, up to an additive error \(O_\varphi(L^3N^{-1/2})\)
at the level of norms.
\end{theorem}

\begin{proof}
Every integer \(n>N\) has a unique representation \(n=jN+r\) with
\(j\geqslant1\) and \(0<r<N\). Since
\(|\omega_N(r)|\ll_\varphi L\) and \(\eta\) is supported on higher prime
powers, for \(x>0\) the absolute series is bounded by a constant times
\[
\frac{L}{\sqrt N}\sum_{n>N}\eta(n)n^{-1/2-x}.
\]
In a dyadic interval \(X<n\leqslant2X\), there are \(O(X^{1/2})\) such
integers and \(\eta(n)\ll\log X\). Summing over \(X=2^\nu N\) gives
\begin{equation}\label{eq:eta-pointwise-boundary}
\mathcal U_{N,\eta}(x+it)
\ll_\varphi N^{-1/2-x}
\sum_{\nu\geqslant0}(L+\nu+1)2^{-x\nu}
\ll N^{-1/2-x}\left(\frac{L^2}{x}+\frac{L}{x^2}\right).
\end{equation}
This proves absolute convergence for \(x>0\). Squaring, integrating
against \(|1+x+it|^{-2}\dd t\), and summing over
\(x\in\{\alpha_N,\beta\}\) give
\[
\|\mathsf u_{N,\eta}\|^2
\ll_\varphi\sum_{x\in\{\alpha_N,\beta\}}N^{-1-2x}
\left(\frac{L^4}{x^2}+\frac{L^2}{x^4}\right)
\ll_\varphi\frac{L^6}{N}.
\]
Dominated convergence on the two boundaries proves strong convergence of
the \(\eta\)-truncations for every exhaustion. The algebraic identity
\(\mathsf u_{N,F}=\mathsf u_{N,F}^{\mathrm{pr}}
+\mathsf u_{N,F}^{\eta}\) then proves all remaining assertions, with
\(\mathsf u_{N,\mathrm{pr}}\) defined by continuation of
\(\mathcal U_N-\mathcal U_{N,\eta}\).
\end{proof}

\begin{corollary}[Prime-supported energy at fixed log scales]
\label{cor:prime-fixed-log-scales}
Under \(\GRH(N)\),
\begin{equation}\label{eq:prime-second-energy}
\boxed{\quad
m_{N,2}=\frac{m_{N,1}^2}{Q_N}
+\left\|\mathsf u_{N,\mathrm{pr}}-\mathsf h_N^\perp\right\|_{H_N}^2
+O_\varphi(L^{9/2}N^{-1/2}).\quad}
\end{equation}
Consequently, for every fixed \(A>0\),
\begin{equation}\label{eq:prime-fixed-log-equivalence}
m_{N,2}=O_\varphi(L^A)
\quad\Longleftrightarrow\quad
\left\|\mathsf u_{N,\mathrm{pr}}-\mathsf h_N^\perp\right\|_{H_N}^2
=O_\varphi(L^A).
\end{equation}
At the bounded-energy scale, \(m_{N,2}=O(1)\) if and only if both
\(m_{N,1}=O(1)\) and the displayed prime-supported nonscalar energy is
\(O(1)\).
\end{corollary}

\begin{proof}
By Theorem \ref{thm:adjacent-complement} and
\eqref{eq:prime-hardy-approximation}, replacing \(\mathsf u_N\) by
\(\mathsf u_{N,\mathrm{pr}}\) changes the relevant vector by
\(O_\varphi(L^3N^{-1/2})\) in norm. The coarse second-energy bound makes
the unperturbed nonscalar norm \(O_\varphi(L^{3/2})\). Expanding the
squared norm therefore gives the error in \eqref{eq:prime-second-energy}.
For fixed \(A>0\),
\[
\frac{m_{N,1}^2}{Q_N}
=O_\varphi((\log\log N)^2)=O_\varphi(L^A),
\]
which proves \eqref{eq:prime-fixed-log-equivalence}. The \(O(1)\)
assertion also uses \(m_{N,1}^2/Q_N\leqslant m_{N,2}\).
\end{proof}

These results separate the four remaining issues. The completed aggregate
fixed-residue calculation is controlled by
\eqref{eq:completed-residue-bound}, and large negative completed
cross-residue compensation is excluded. Higher prime powers do not affect
the strong-convergence question by \eqref{eq:prime-truncation-equivalence}.
A fixed logarithmic improvement is now exactly a prime-supported
nonscalar-energy problem by \eqref{eq:prime-fixed-log-equivalence}. Sharp
finite-truncation correlation, strong Hardy convergence, and the required
bounded or improved energy itself remain unproved; in particular,
\eqref{eq:completed-residue-bound} is not being applied to unproved sharp
truncation limits.

The scalar Riesz projection distinguishes the two possible cancellation
mechanisms. Put
\[
\mathsf r_{1,N}:=\frac{\mathcal R_{1,N}}{1+s},
\qquad
\mathsf q_N:=\frac{\mathcal R_{\geqslant2,N}}{1+s},
\]
so that \(T_Nv_N=\mathsf r_{1,N}+\mathsf q_N\).

\begin{theorem}[Scalar projection and the cancellation alternative]
\label{thm:scalar-block-projection}
Under \(\GRH(N)\),
\begin{equation}\label{eq:block-scalar-projections}
\boxed{\quad
\langle\mathsf r_{1,N},v_N\rangle_{H_N}=m_{N,1},
\qquad
\langle\mathsf q_N,v_N\rangle_{H_N}=0.\quad}
\end{equation}
Let \(P_{v_N}x:=Q_N^{-1}\langle x,v_N\rangle v_N\). Then
\begin{equation}\label{eq:k1-scalar-energy}
\|\mathsf r_{1,N}\|^2
=\frac{m_{N,1}^2}{Q_N}
+\|(I-P_{v_N})\mathsf r_{1,N}\|^2
\geqslant\frac{(c_\varphi\mathfrak S(N)-G(N))^2}{Q_N},
\end{equation}
and the complete second energy has the exact orthogonal form
\begin{equation}\label{eq:m2-scalar-orthogonal}
\boxed{\quad
m_{N,2}=\frac{m_{N,1}^2}{Q_N}
+\|(I-P_{v_N})\mathsf r_{1,N}+\mathsf q_N\|_{H_N}^2 .\quad}
\end{equation}
Consequently,
\begin{equation}\label{eq:m2-O1-equivalence}
m_{N,2}=O(1)
\quad\Longleftrightarrow\quad
m_{N,1}=O(1)
\quad\text{and}\quad
\|(I-P_{v_N})\mathsf r_{1,N}+\mathsf q_N\|=O(1).
\end{equation}

Along any subsequence with \(\mathfrak S(N)\to\infty\), if
\(m_{N,2}=o(\mathfrak S(N)^2)\), then necessarily
\begin{equation}\label{eq:energy-implies-goldbach}
G(N)=c_\varphi\mathfrak S(N)+o(\mathfrak S(N)).
\end{equation}
In particular, the same asymptotic is already necessary for the internal
model-cancellation statement
\(\|\mathsf r_{1,N}\|^2=o(\mathfrak S(N)^2)\).

Suppose instead that \(m_{N,2}=o(\mathfrak S(N)^2)\) and, on a further
subsequence, \(\|\mathsf r_{1,N}\|^2\gtrsim\mathfrak S(N)^2\). Then
\begin{equation}\label{eq:forced-cross-block}
\|\mathsf q_N\|=\|\mathsf r_{1,N}\|+o(\mathfrak S(N)),
\qquad
\frac{\Repart\langle\mathsf r_{1,N},\mathsf q_N\rangle_{H_N}}
{\|\mathsf r_{1,N}\|_{H_N}\|\mathsf q_N\|_{H_N}}
\longrightarrow-1 .
\end{equation}
Thus a large \(k=1\) block can be removed only by asymptotically complete
negative cross-block correlation in \(v_N^\perp\); no such cross term can
cancel the separate scalar term \(m_{N,1}^2/Q_N\).
\end{theorem}

\begin{proof}
The scalar support evaluation behind \(m_{N,1}\) gives
\eqref{eq:block-scalar-projections}. For clarity, on \(\Repart s>0\) write
\((1+s)^{-1}=\int_0^\infty e^{-(1+s)y}\,\dd y\). A term carrying the factor
\((N(k\pm u))^{-s}/(1+s)\) therefore has Laplace support contained in
\(\tau\leqslant-\log(N(k\pm u))\). Applying \(\ell_N\) introduces
\(V(e^{-\tau}/N)\), whose support lies in \((0,1)\). On the resulting
support,
\[
e^{-\tau}/N\geqslant(k\pm u)e^y .
\]
Hence every \(k\geqslant2\) block, and the \(k=1\) difference family
\(k+u\), vanishes in the scalar pairing. Only the Goldbach family \(1-u\)
remains, with model value \(c_\varphi\mathfrak S(N)\). This proves
\(\langle\mathsf r_{1,N},v_N\rangle=m_{N,1}\); subtraction from
\(T_Nv_N=\mathsf r_{1,N}+\mathsf q_N\) gives the orthogonality of
\(\mathsf q_N\) to \(v_N\).

Projecting \(\mathsf r_{1,N}\) onto \(v_N\) proves
\eqref{eq:k1-scalar-energy}, and projecting the full vector
\(\mathsf r_{1,N}+\mathsf q_N\) proves
\eqref{eq:m2-scalar-orthogonal}. The equivalence
\eqref{eq:m2-O1-equivalence} follows because both terms on the right of
\eqref{eq:m2-scalar-orthogonal} are nonnegative. Since
\(Q_N\to Q_\infty>0\), the hypothesis
\(m_{N,2}=o(\mathfrak S(N)^2)\) implies
\(m_{N,1}=o(\mathfrak S(N))\), which is
\eqref{eq:energy-implies-goldbach}. The internal-cancellation assertion uses
the lower bound in \eqref{eq:k1-scalar-energy} instead.

Finally, write \(a=\|\mathsf r_{1,N}\|\) and \(b=\|\mathsf q_N\|\). The
reverse triangle inequality gives
\(|a-b|\leqslant\|\mathsf r_{1,N}+\mathsf q_N\|=o(\mathfrak S(N))\).
If \(a\gtrsim\mathfrak S(N)\), then \(a/b\to1\). Expanding
\(\|\mathsf r_{1,N}+\mathsf q_N\|^2=o(\mathfrak S(N)^2)\) and dividing by
\(2ab\) yields the correlation limit in \eqref{eq:forced-cross-block}.
The last assertion follows because \(P_{v_N}\mathsf q_N=0\).
\end{proof}

Theorem \ref{thm:scalar-block-projection} resolves the logical difference
between the two routes. Internal arithmetic--model cancellation in the
\(k=1\) block is not a weaker preliminary step toward Goldbach: it already
implies the scalar weighted Goldbach asymptotic. Cross-block cancellation,
on the other hand, acts only in \(v_N^\perp\) and can be studied as part of a
total energy argument from which that scalar asymptotic would instead be a
consequence. It cannot be used to hide an uncancelled scalar discrepancy.

The scalar term also has a uniform sieve envelope. Although this does not prove
the required asymptotic, it removes the scalar component from every
polynomial-logarithmic improvement problem.

\begin{corollary}[Uniform scalar envelope and polynomial-scale reduction]
\label{cor:scalar-polynomial-reduction}
Unconditionally,
\begin{equation}\label{eq:scalar-sieve-envelope}
\boxed{\quad
m_{N,1}=c_\varphi\mathfrak S(N)-G(N)
=O_\varphi(\mathfrak S(N))
=O_\varphi(\log\log N).\quad}
\end{equation}
Under \(\GRH(N)\), put
\[
Y_N:=\left\|(I-P_{v_N})\mathsf r_{1,N}+\mathsf q_N\right\|_{H_N}^2 .
\]
Then
\begin{equation}\label{eq:nonscalar-two-sided}
0\leqslant Y_N\leqslant m_{N,2},
\qquad
m_{N,2}-Y_N=\frac{m_{N,1}^2}{Q_N}
=O_\varphi(\mathfrak S(N)^2).
\end{equation}
More generally, if \(\Psi(N)>0\) and
\(\mathfrak S(N)^2=O_\varphi(\Psi(N))\), then
\begin{equation}\label{eq:nonscalar-equivalence}
\boxed{\quad
m_{N,2}=O_\varphi(\Psi(N))
\quad\Longleftrightarrow\quad
Y_N=O_\varphi(\Psi(N)).\quad}
\end{equation}
In particular, this equivalence holds for \(\Psi(N)=(\log N)^A\) with every
fixed \(A>0\). Consequently, the present coarse estimate has the nonscalar
form \(Y_N=O_\varphi((\log N)^3)\); no further improvement of the scalar
Goldbach asymptotic is needed to improve any fixed positive power of
\(\log N\).
\end{corollary}

\begin{proof}
Theorem \ref{thm:P-asymptotic} gives unconditionally
\(0\leqslant G(N)\ll_\varphi\mathfrak S(N)\). Since \(c_\varphi\) is fixed,
this proves \eqref{eq:scalar-sieve-envelope}. The normalization limit
\(Q_N\to Q_\infty>0\) then gives \(m_{N,1}^2/Q_N=O(\mathfrak S(N)^2)\).
Theorem \ref{thm:scalar-block-projection} says exactly that
\(Y_N=m_{N,2}-m_{N,1}^2/Q_N\), which proves
\eqref{eq:nonscalar-two-sided}. If \(Y_N=O(\Psi)\), the same identity and
\(\mathfrak S(N)^2=O(\Psi)\) give \(m_{N,2}=O(\Psi)\); the converse uses
\(Y_N\leqslant m_{N,2}\). Finally,
\(\mathfrak S(N)^2=O((\log\log N)^2)=o((\log N)^A)\) for every fixed \(A>0\),
and Proposition \ref{prop:coarse-second-energy} supplies the stated \(Y_N\)
bound.
\end{proof}

Thus there are two distinct remaining thresholds. A bound at any fixed
polynomial-logarithmic scale is entirely a problem for the nonscalar vector
\(Y_N\). A bound \(o(\mathfrak S(N)^2)\), and in particular an \(O(1)\) bound
when \(\mathfrak S(N)\) is unbounded, additionally requires the sharper scalar
conclusion \(G(N)=c_\varphi\mathfrak S(N)+o(\mathfrak S(N))\).

The model part of the \(k=1\) block has a sharp nonzero Hardy scale. This
makes the cancellation required for any further improvement explicit.

\begin{proposition}[Sharp model scale and forced \(k=1\) cancellation]
\label{prop:k1-forced-cancellation}
Define
\begin{equation}\label{eq:k1-model-constant}
C_1(\varphi):=e^{-2}\int_{\mathbb R}
\frac{|b_1(it)|^2}{1+t^2}\,\dd t .
\end{equation}
Then \(0<C_1(\varphi)<\infty\), and as \(N\to\infty\) through even integers,
\begin{equation}\label{eq:k1-model-sharp}
\boxed{\quad
\left\|\frac{\mathcal M_{1,N}(s)}{1+s}\right\|_{H_N}^2
=\mathfrak S(N)^2\bigl(C_1(\varphi)+o(1)\bigr).\quad}
\end{equation}
Write
\[
\mathsf a_N:=\frac{\mathcal A_{1,N}}{1+s},
\qquad
\mathsf m_N:=\frac{\mathcal M_{1,N}}{1+s}.
\]
Along any subsequence with \(\mathfrak S(N)\to\infty\), the following two
statements are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\|\mathsf a_N-\mathsf m_N\|_{H_N}^2
=o(\mathfrak S(N)^2)\);
\item \(\|\mathsf a_N\|_{H_N}^2/\mathfrak S(N)^2
\to C_1(\varphi)\) and
\(\Repart\langle\mathsf a_N,\mathsf m_N\rangle_{H_N}/
\mathfrak S(N)^2\to C_1(\varphi)\).
\end{enumerate}
When either statement holds,
\begin{equation}\label{eq:k1-forced-correlation}
\frac{\Repart\langle\mathsf a_N,\mathsf m_N\rangle_{H_N}}
{\|\mathsf a_N\|_{H_N}\|\mathsf m_N\|_{H_N}}
\longrightarrow1 .
\end{equation}
In particular, an \(O(1)\) bound for the \(k=1\) block on such a subsequence
requires asymptotically complete arithmetic--model cancellation; it cannot be
obtained from the model energy bound alone.
\end{proposition}

\begin{proof}
For \(0<x\leqslant\beta\), \eqref{eq:bk-bound} and
\eqref{eq:bk-nonstationary} with \(k=1\), \(A=2\), give a common integrable
majorant for
\[
\frac{|b_1(x+it)|^2}{|1+x+it|^2}.
\]
Indeed, it is bounded near the origin and is \(O(|t|^{-6})\) for
\(|t|\geqslant1\). Dominated convergence therefore gives
\[
I_{x,1}\longrightarrow
\int_{\mathbb R}\frac{|b_1(it)|^2}{1+t^2}\,\dd t
\qquad(x\downarrow0).
\]
Since \(N^{-2\alpha_N}=e^{-2}+O((\log N)^{-1})\) and
\(N^{-2\beta}I_{\beta,1}=o(1)\), the definition of \(\mathcal M_{1,N}\)
proves \eqref{eq:k1-model-sharp}. Moreover,
\[
b_1(0)=\int_0^\infty\varphi(u)
\left((1+u)^{-1/2}-(1-u)^{-1/2}\right)\dd u<0,
\]
so \(b_1\) is not identically zero and \(C_1(\varphi)>0\).

For the equivalence, use
\[
\|\mathsf a_N-\mathsf m_N\|^2
=\|\mathsf a_N\|^2+\|\mathsf m_N\|^2
-2\Repart\langle\mathsf a_N,\mathsf m_N\rangle .
\]
If the left side is \(o(\mathfrak S(N)^2)\), the reverse triangle inequality
and \eqref{eq:k1-model-sharp} give
\(\|\mathsf a_N\|/\mathfrak S(N)\to\sqrt{C_1(\varphi)}\).
The displayed identity then gives the second limit in (ii). The converse is
immediate from the same identity, and \eqref{eq:k1-forced-correlation}
follows by dividing the two asymptotic inner-product and norm formulas.
Finally, an \(O(1)\) bound is \(o(\mathfrak S(N)^2)\) whenever
\(\mathfrak S(N)\to\infty\).
\end{proof}

The positive diagonal energy has a precise \(L^2\) scale. Indeed, if
\[
\mathcal I_x(\Phi):=\int_{\mathbb R}
\frac{|\Phit(-x-it)|^2}{|1+x+it|^2}\,\dd t>0,
\]
then expanding \(\mathcal F_{x,N}\) gives
\begin{equation}\label{eq:diagonal-energy-scale}
\mathcal D_N=L^2\sum_{x\in\{\alpha_N,\beta\}}
N^{-2x}\mathcal I_x(\Phi)+O_\varphi(L).
\end{equation}
Thus an \(O(1)\) bound for \(m_{N,2}\) cannot arise from estimating the diagonal and model rows separately. In this zero-coordinate expansion, it requires cancellation between \(J_{PP}\), \(J_{PD}\), and this positive diagonal main term, while \eqref{eq:JDK-uniform} and \eqref{eq:JKK-uniform} quantify the additional model-row costs. Theorem \ref{thm:arithmetic-diagonal-cancellation} performs that cancellation exactly: \eqref{eq:PD-square} is the squared norm of the off-diagonal arithmetic row. Consequently, \eqref{eq:diagonal-energy-scale} explains the internal scale of the older six-term expansion, but is not a standalone lower bound for the residual energy. The remaining uniform estimate is most directly expressed by \eqref{eq:m2-off-diagonal}.

Define the smooth counterpart of \eqref{eq:two-zero-kernel} by
\begin{equation}\label{eq:two-zero-kernel-main}
\mathfrak R_{x,N}^{\mathrm M}(\lambda):=
2\pi\frac{\mathcal M_N(2x-i\lambda)}
{(1+i\lambda)(1+2x-i\lambda)}
-\frac{5\pi}{2(1+x)}
\frac{\mathcal M_N(1+2x)}
{(1+i\lambda)(3/2-i\lambda)} .
\end{equation}
For \(T,U\geqslant2\), let \(J_{PD}^{\mathrm{zz}}(T,U)\) and \(J_{PD}^{\mathrm{zz,M}}(T,U)\) be the expression \eqref{eq:JPD-two-zero} with \(|\gamma_\chi|\leqslant T\), \(|\lambda_\chi|\leqslant U\), using respectively \(\mathfrak R_{x,N}\) and \(\mathfrak R_{x,N}^{\mathrm M}\).

\begin{theorem}[Smooth double-zero reduction]\label{thm:smooth-double-zero}
Under \(\GRH(N)\),
\begin{equation}\label{eq:smooth-double-zero}
\boxed{\quad
J_{PD}^{\mathrm{zz}}
=J_{PD}^{\mathrm{zz,M}}(L,L^4)+O_\varphi(L^{-1}).\quad}
\end{equation}
Moreover, the first part of \(J_{PD}^{\mathrm{zz,M}}(L,L^4)\) is exactly
\begin{equation}\label{eq:smooth-zero-spacing}
\boxed{\quad
\frac{2\pi}{M}\sum_{\chi\in\cX}
\sum_{\substack{|\gamma_\chi|\leqslant L\\|\lambda_\chi|\leqslant L^4}}
\sum_{x\in\{\alpha_N,\beta\}}
N^{-2x+i(\lambda_\chi-\gamma_\chi)}
\frac{\overline{\Phit(i\gamma_\chi)}
\big(L\Phit(-2x+i\lambda_\chi)+\Phit'(-2x+i\lambda_\chi)\big)}
{(1+i\lambda_\chi)(1+2x-i\lambda_\chi)} .\quad}
\end{equation}
The remaining part is
\begin{equation}\label{eq:smooth-zero-secondary}
-\frac{5\pi}{2M}\sum_{\chi\in\cX}
\sum_{\substack{|\gamma_\chi|\leqslant L\\|\lambda_\chi|\leqslant L^4}}
\sum_{x\in\{\alpha_N,\beta\}}
\frac{\mathcal M_N(1+2x)}{1+x}
\frac{N^{-i\gamma_\chi}\overline{\Phit(i\gamma_\chi)}}
{(1+i\lambda_\chi)(3/2-i\lambda_\chi)} .
\end{equation}
\end{theorem}
\begin{proof}
By \eqref{eq:R-kernel-size} and the zero count, the full inner absolute sum is \(O(L^2)\) for each character and each \(x\). Arbitrary Mellin decay gives
\[
\sum_{|\gamma_\chi|>T}|\Phit(i\gamma_\chi)|
\ll_{\varphi,r}LT^{-r}.
\]
Hence removing the outer tail costs \(O(L^3T^{-r})\). For the inner tail,
\[
\sum_{|\lambda_\chi|>U}|\mathfrak R_{x,N}(\lambda_\chi)|
\ll L\sum_{|\lambda_\chi|>U}\frac1{1+\lambda_\chi^2}
\ll \frac{L(L+\log U)}{U},
\]
and the outer zero sum contributes another factor \(O(L)\). Taking \(T=L\), \(U=L^4\), and \(r=4\) makes both tail errors \(O(L^{-1})\).

On the remaining range, Lemma \ref{lem:HD-PNT} applies with \(B=4\). Replacing \(\mathcal H_{D,N}\) by \(\mathcal M_N\) changes the kernel by \(O_A(L^{-A}(1+\lambda^2)^{-1})\). Summing over inner zeros costs \(O(L^{1-A})\) per character, and the outer zero sum gives \(O(L^{2-A})\) after character averaging. Choosing \(A=3\) yields \eqref{eq:smooth-double-zero}. Finally, \eqref{eq:HD-main} gives
\[
N^{-i\gamma}\mathcal M_N(2x-i\lambda)
=N^{-2x+i(\lambda-\gamma)}
\big(L\Phit(-2x+i\lambda)+\Phit'(-2x+i\lambda)\big),
\]
which proves \eqref{eq:smooth-zero-spacing}; the second term of \eqref{eq:two-zero-kernel-main} gives \eqref{eq:smooth-zero-secondary}.
\end{proof}

The smooth main term has an exact product structure. Denote its form with the respective truncations \(T,U\) by \(J_{PD}^{\mathrm{zz,main,M}}(T,U)\), and define
\begin{align}
\mathcal A_{\chi,N}(T)
&:=\sum_{|\gamma_\chi|\leqslant T}
N^{-i\gamma_\chi}\overline{\Phit(i\gamma_\chi)},
\label{eq:one-zero-A}\\
\mathcal B_{x,\chi,N}(U)
&:=\sum_{|\lambda_\chi|\leqslant U}
N^{i\lambda_\chi}
\frac{L\Phit(-2x+i\lambda_\chi)+\Phit'(-2x+i\lambda_\chi)}
{(1+i\lambda_\chi)(1+2x-i\lambda_\chi)} .
\label{eq:one-zero-B}
\end{align}

\begin{proposition}[Factorization into one-zero sums]\label{prop:smooth-zero-factorization}
For every \(T,U\geqslant2\),
\begin{equation}\label{eq:smooth-zero-factorization}
\boxed{\quad
J_{PD}^{\mathrm{zz,main,M}}(T,U)
=\frac{2\pi}{M}\sum_{\chi\in\cX}
\sum_{x\in\{\alpha_N,\beta\}}N^{-2x}
\mathcal A_{\chi,N}(T)\mathcal B_{x,\chi,N}(U).\quad}
\end{equation}
Moreover, for every fixed \(r>0\),
\begin{equation}\label{eq:A-as-P}
\mathcal A_{\chi,N}(T)
=-\overline{P_\chi}
+O_\varphi(N^{-1/2}L^2)
+O_{\varphi,r}(LT^{-r}),
\end{equation}
and, uniformly in \(\chi\), \(U\geqslant2\), and \(x\in\{\alpha_N,\beta\}\),
\begin{equation}\label{eq:B-trivial}
\mathcal B_{x,\chi,N}(U)=O_\varphi(L^2).
\end{equation}
Consequently,
\begin{equation}\label{eq:main-as-PB}
J_{PD}^{\mathrm{zz,main,M}}(L,L^4)
=-\frac{2\pi}{M}\sum_{\chi\in\cX}
\sum_{x\in\{\alpha_N,\beta\}}N^{-2x}
\overline{P_\chi}\,\mathcal B_{x,\chi,N}(L^4)
+O_\varphi(L^{-2}).
\end{equation}
Thus the smooth main term requires no off-diagonal zero-pair correlation hypothesis for its algebraic reduction: it is a character average of products of two single-zero sums.
\end{proposition}
\begin{proof}
The two truncated sums in \eqref{eq:smooth-zero-spacing} have independent ranges, so multiplying \eqref{eq:one-zero-A} and \eqref{eq:one-zero-B} gives \eqref{eq:smooth-zero-factorization}. For \eqref{eq:A-as-P}, first write
\[
\mathcal A_{\chi,N}(T)=\overline{Z_{\chi,N}}
+O_{\varphi,r}(LT^{-r})
\]
by the same Mellin-tail estimate as in Theorem \ref{thm:smooth-double-zero}, and then insert Lemma \ref{lem:smooth-explicit}.

For \eqref{eq:B-trivial}, discard the unimodular factor \(N^{i\lambda_\chi}\). Arbitrary Mellin decay of \(\Phit\) and \(\Phit'\), the quadratic denominator, and the zero-count estimate give \(O(L^2)\): the zeros in a fixed neighbourhood of the origin contribute \(O(L^2)\), and the weighted tail is no larger.

Finally, take \(T=L\) and \(r=5\) in \eqref{eq:A-as-P}. Substitution into \eqref{eq:smooth-zero-factorization}, using \eqref{eq:B-trivial}, gives an error \(O(L^{-2})\). The explicit-formula error contributes \(O(N^{-1/2}L^4)\), which proves \eqref{eq:main-as-PB}.
\end{proof}

The second one-zero sum also has an arithmetic dual. This makes the additive congruences \(n\equiv\pm m\pmod N\) produced by odd-character orthogonality explicit, without reintroducing a two-zero correlation problem. Put
\[
h_{x,N}(s):=
\frac{L\Phit(-2x+s)+\Phit'(-2x+s)}
{(1+s)(1+2x-s)},
\]
so that \(\mathcal B_{x,\chi,N}(U)
=\sum_{|\lambda_\chi|\leqslant U}N^{i\lambda_\chi}h_{x,N}(i\lambda_\chi)\). For a fixed \(\sigma>1/2\), define
\[
\mathfrak K_{x,N}(y):=\frac1{2\pi i}
\int_{(\sigma)}y^{-s}h_{x,N}(s)\,\dd s,
\]
and the pole and left-contour terms
\begin{align}
\mathfrak P_{x,\chi,N}
&:=N^{2x}\frac{L\Phit(0)+\Phit'(0)}{1+2x}
\frac{L'}{L}(\tfrac12+2x,\chi^*),
\label{eq:B-pole-term}\\
\mathfrak E_{x,\chi,N}
&:=\frac1{2\pi i}\int_{(-3/4)}N^s h_{x,N}(s)
\left(-\frac{L'}{L}(\tfrac12+s,\chi^*)\right)\dd s .
\label{eq:B-left-term}
\end{align}
Here \(\chi^*\) is the primitive character inducing \(\chi\).

\begin{proposition}[Arithmetic dual of the second one-zero sum]\label{prop:B-arithmetic-dual}
Assume \(\GRH(N)\). For every fixed \(r\geqslant2\), uniformly in
\(\chi\in\cX\), \(U\geqslant2\), and \(x\in\{\alpha_N,\beta\}\),
\begin{equation}\label{eq:B-arithmetic-dual}
\boxed{\quad
\begin{aligned}
\mathcal B_{x,\chi,N}(U)
={}&-\sum_{n\geqslant1}\frac{\Lambda(n)\chi(n)}{\sqrt n}\,
\mathfrak K_{x,N}(n/N)
+\mathfrak P_{x,\chi,N}+\mathfrak E_{x,\chi,N}\\
&+O_{\varphi,r}(L^2U^{1-r}).
\end{aligned}\quad}
\end{equation}
Moreover,
\begin{equation}\label{eq:B-left-size}
\mathfrak E_{x,\chi,N}
=O_\varphi(N^{-3/4}L\log N).
\end{equation}
Consequently, if
\begin{equation}\label{eq:prime-congruence-form}
\begin{aligned}
\mathfrak C_{x,N}:={}&N^{-1/2}
\sum_{\substack{m,n\geqslant1\\(mn,N)=1}}
\Lambda(m)\varphi(m/N)\frac{\Lambda(n)}{\sqrt n}\,
\mathfrak K_{x,N}(n/N)\\
&\hspace{38mm}\times
\left(\mathbf 1_{\,n\equiv m\!\!\pmod N}
-\mathbf 1_{\,n\equiv-m\!\!\pmod N}\right),
\end{aligned}
\end{equation}
then
\begin{equation}\label{eq:PB-arithmetic-dual}
\boxed{\quad
\begin{aligned}
\frac1M\sum_{\chi\in\cX}\overline{P_\chi}\,
\mathcal B_{x,\chi,N}(U)
={}&-\mathfrak C_{x,N}
+\frac1M\sum_{\chi\in\cX}\overline{P_\chi}\,
\mathfrak P_{x,\chi,N}\\
&+O_{\varphi,r}\!\left(P(N)^{1/2}L^2U^{1-r}\right)
+O_\varphi\!\left(N^{-3/4}P(N)^{1/2}L\log N\right).
\end{aligned}\quad}
\end{equation}
\end{proposition}
\begin{proof}
Arbitrary Mellin decay of \(\Phit\) and \(\Phit'\), together with the quadratic denominator of \(h_{x,N}\), gives
\[
\sum_{|\lambda_\chi|>U}|h_{x,N}(i\lambda_\chi)|
\ll_{\varphi,r}L^2U^{1-r}.
\]
Thus the sharp truncation in \(U\) accounts for the final error in \eqref{eq:B-arithmetic-dual}.

For the untruncated zero sum, start on \(\Repart s=\sigma>1/2\) with
\[
N^s h_{x,N}(s)
\left(-\frac{L'}{L}(\tfrac12+s,\chi^*)\right)
=N^s h_{x,N}(s)
\sum_{n\geqslant1}\Lambda(n)\chi(n)n^{-1/2-s}.
\]
Absolute convergence and Mellin inversion identify the right contour integral with the prime sum in \eqref{eq:B-arithmetic-dual}. Move the contour to \(\Repart s=-3/4\). At a nontrivial zero, the residue of \(-L'/L\) is \(-1\); hence the right integral equals the left integral minus the untruncated zero sum, plus the residue at the additional pole of \(h_{x,N}\). That pole is simple at \(s=2x\), and its residue contribution is \(\mathfrak P_{x,\chi,N}\). Solving for the zero sum therefore gives minus the prime sum, plus \(\mathfrak P_{x,\chi,N}\), plus the left integral. This sign convention is also the one in Lemma \ref{lem:smooth-explicit}. The pole at \(s=-1\) is not crossed, and odd characters have no intervening trivial zero. This proves \eqref{eq:B-arithmetic-dual}. The standard logarithmic estimate for \(L'/L\) on the fixed left line and arbitrary vertical decay of \(h_{x,N}\) give \eqref{eq:B-left-size}.

For \eqref{eq:PB-arithmetic-dual}, multiply the prime sum by
\[
\overline{P_\chi}=N^{-1/2}\sum_m
\Lambda(m)\varphi(m/N)\overline{\chi(m)}
\]
and apply Lemma \ref{lem:odd-orth}. The two character-orthogonality cases are \(n\equiv m\) and \(n\equiv-m\pmod N\), equivalently \(m^{-1}n\equiv1\) and \(m^{-1}n\equiv-1\pmod N\), because \((m,N)=1\). Finally,
\[
\frac1M\sum_{\chi\in\cX}|P_\chi|
\leqslant\left(\frac1M\sum_{\chi\in\cX}|P_\chi|^2\right)^{1/2}
=P(N)^{1/2},
\]
which controls both the truncation average and the left-contour average.
\end{proof}

\begin{corollary}[Arithmetic form of the complete smooth double-zero main term]
\label{cor:smooth-main-arithmetic}
Define the pole average
\[
\mathfrak D_{x,N}:=\frac1M\sum_{\chi\in\cX}
\overline{P_\chi}\,\mathfrak P_{x,\chi,N}.
\]
Then
\begin{equation}\label{eq:smooth-main-arithmetic}
\boxed{\quad
J_{PD}^{\mathrm{zz,main,M}}(L,L^4)
=2\pi\sum_{x\in\{\alpha_N,\beta\}}N^{-2x}
\left(\mathfrak C_{x,N}-\mathfrak D_{x,N}\right)
+O_\varphi(L^{-2}).\quad}
\end{equation}
\end{corollary}
\begin{proof}
Apply \eqref{eq:PB-arithmetic-dual} with \(U=L^4\) and \(r=4\). Since
\(P(N)=O_\varphi(L)\), the truncation error is \(O_\varphi(L^{-19/2})\), and the left-contour error is smaller still. Substitution into \eqref{eq:main-as-PB} proves \eqref{eq:smooth-main-arithmetic}; the pre-existing \(O_\varphi(L^{-2})\) error is the dominant one.
\end{proof}

Formula \eqref{eq:PB-arithmetic-dual} identifies the precise arithmetic content of the second one-zero factor: a signed additive congruence form supported on \(n\equiv\pm m\pmod N\) (equivalently \(m^{-1}n\equiv\pm1\pmod N\)), a single-character pole correction, and two quantitatively small errors. The series defining \(\mathfrak C_{x,N}\) converges absolutely: the integrand \(y^{-s}h_{x,N}(s)\) has all its poles at \(s=-1\) and \(s=2x\), strictly to the left of the integration line \(\Repart s=\sigma>1/2\), so for \(y>1\) the contour may be shifted arbitrarily far to the right and \(\mathfrak K_{x,N}(y)\) decays faster than any power of \(y\). In the complete main term \eqref{eq:main-as-PB}, the exterior factor \(N^{-2x}\) also cancels the factor \(N^{2x}\) in \eqref{eq:B-pole-term}. No uniform bound for \(\mathfrak C_{x,N}\) or for the remaining pole average is claimed. In particular, this arithmetic dual does not require an \(n\)-level density estimate, and such an estimate would not by itself dispose of the explicit pole and contour contributions.

The full secondary contribution before truncation can in fact be evaluated without any double-zero sum. Extend \eqref{eq:paired-hadamard} to \(s=-1\) by the same absolutely convergent paired series. Then
\begin{equation}\label{eq:secondary-zero-evaluation}
\sum_{\lambda_\chi}\left(\frac1{1+i\lambda_\chi}
+\frac1{3/2-i\lambda_\chi}\right)
=-Z_\chi^{\mathrm H}(-1),
\end{equation}
and consequently the second line of \eqref{eq:double-zero-arithmetic} equals
\begin{equation}\label{eq:secondary-single-zero}
\frac{\pi}{M}\sum_{\chi\in\cX}\sum_{\gamma_\chi}
\sum_{x\in\{\alpha_N,\beta\}}
\frac{\mathcal H_{D,N}(1+2x)}{1+x}
N^{-i\gamma_\chi}\overline{\Phit(i\gamma_\chi)}
Z_\chi^{\mathrm H}(-1).
\end{equation}
Thus only the first main line contains two independent zero ordinates.

In \eqref{eq:smooth-zero-spacing}, the equal-ordinate terms \(\lambda_\chi=\gamma_\chi\) have no oscillatory factor at all: their exponential is simply \(N^{-2x}\). Only distinct ordinates carry the phase
\[
N^{i(\lambda_\chi-\gamma_\chi)}
=\exp\big(iL(\lambda_\chi-\gamma_\chi)\big).
\]
Thus the residual zero input is now a smooth, truncated zero-spacing form with explicit Mellin weights, rather than a prime polynomial evaluated at two zeros. Proposition \ref{prop:smooth-zero-factorization} shows that these phases multiply instead of forming an inseparable pair-correlation kernel. The full untruncated counterpart of the secondary sum \eqref{eq:smooth-zero-secondary} has only the outer zero phase, with its inner zero series evaluated by \eqref{eq:secondary-zero-evaluation}. These are exact algebraic reductions; they do not yet supply a uniform bound for the resulting single-zero bilinear averages.

This decomposition also quantifies why absolute values cannot close the argument. By \eqref{eq:R-kernel-size} and the standard zero count,
\[
\sum_{\lambda_\chi}|\mathfrak R_{x,N}(\lambda_\chi)|
\ll_\varphi(\log N)^2 .
\]
Using \(\sum_{\gamma_\chi}|\Phit(i\gamma_\chi)|\ll_\varphi\log N\) from Lemma \ref{lem:zero-sum} therefore yields only
\[
J_{PD}^{\mathrm{zz}}\ll_\varphi(\log N)^3
\]
if all phases are discarded. Hence, within this zero-coordinate route, any improvement must retain the pairing between \(N^{-i\gamma_\chi}\) and the arithmetic phases inside \(\mathcal H_{D,N}(2x-i\lambda_\chi)\), especially in the off-diagonal two-zero terms. The residue calculation identifies the exact coefficients of that problem. After smoothing, Proposition \ref{prop:smooth-zero-factorization} further shows that its obstacle is a uniform estimate for products of one-zero sums, not an unavoidable zero-pair correlation problem. Independently, Theorem \ref{thm:arithmetic-diagonal-cancellation} avoids this absolute-value loss altogether by cancelling the diagonal row arithmetically before the zero expansion.

The factorization nevertheless gives a better uniform bound than discarding both zero phases independently.

\begin{proposition}[Improved double-zero envelope]
\label{prop:JPDzz-improved}
Under \(\GRH(N)\),
\begin{equation}\label{eq:JPDzz-improved}
\boxed{\quad
J_{PD}^{\mathrm{zz,main,M}}(L,L^4)=O_\varphi(L^{5/2}),
\qquad
J_{PD}^{\mathrm{zz}}=O_\varphi(L^{5/2}).\quad}
\end{equation}
\end{proposition}
\begin{proof}
For the main term, \eqref{eq:main-as-PB}, Cauchy--Schwarz in \(\chi\), and the second-moment identity \(\sum_\chi|P_\chi|^2=MP(N)\) give
\[
\frac1M\sum_{\chi\in\cX}|P_\chi|
\leqslant P(N)^{1/2}=O_\varphi(L^{1/2}).
\]
Combining this with \eqref{eq:B-trivial} and summing over the two values of \(x\) proves the first bound. This uses the character average of the outer one-zero factor, rather than the pointwise estimate \(|P_\chi|=O(L)\).

For the secondary part of \(J_{PD}^{\mathrm{zz,M}}(L,L^4)\), use \eqref{eq:smooth-zero-secondary}. The diagonal Mellin evaluation gives
\(\mathcal M_N(1+2x)=O_\varphi(N^{-1-2x}L)\). The outer truncated zero sum is \(O_\varphi(L)\), and the zero-count estimate also gives
\[
\sum_{|\lambda_\chi|\leqslant L^4}
\frac1{|1+i\lambda_\chi|\,|3/2-i\lambda_\chi|}
=O_\varphi(L).
\]
Hence the secondary part is \(O_\varphi(N^{-1}L^3)\). Theorem \ref{thm:smooth-double-zero} contributes only \(O_\varphi(L^{-1})\), proving the second bound.
\end{proof}

Thus the double-zero portion has a uniform \(O_\varphi(L^{5/2})\) envelope.

This does not improve the present \(m_{N,2}=O_\varphi(L^3)\) envelope, whose dominant term is \(J_{PP}\). Proposition \ref{prop:cross-energy-character-average} independently gives the same \(O_\varphi(L^{5/2})\) envelope for the complete \(J_{PD}\), including \(J_{PD}^{\mathrm{sm}}\), and also controls \(J_{PK}\). Sharper estimates of \(\mathfrak C_{x,N}\) and \(\mathfrak D_{x,N}\) still require arithmetic cancellation.

The same scalar resolvent also encodes the inverse moments that are sensitive to small eigenvalues.

\begin{proposition}[Resolvent integrals for inverse spectral moments]\label{prop:inverse-resolvent}
Define, in the extended nonnegative real numbers,
\[
I_{N,1}:=\sum_{\mu\neq0}\frac{W_N(\mu)}{\mu^2},
\qquad
I_{N,2}:=\sum_{\mu\neq0}\frac{W_N(\mu)}{\mu^4}.
\]
Then, with both sides allowed to be infinite,
\begin{align}
\int_0^\infty
\left\langle(T_N^2+yI)^{-2}v_N,v_N\right\rangle\,\dd y
&=I_{N,1}+W_N(0)\cdot\infty,
\label{eq:inverse-resolvent-1}\\
2\int_0^\infty
\left\langle(T_N^2+yI)^{-3}v_N,v_N\right\rangle\,\dd y
&=I_{N,2}+W_N(0)\cdot\infty,
\label{eq:inverse-resolvent-2}
\end{align}
where \(W_N(0)\cdot\infty\) is read as \(0\) when \(W_N(0)=0\) and as
\(+\infty\) otherwise. Thus each left-hand integral is finite if and only
if \(W_N(0)=0\) and the corresponding \(I_{N,r}\) is finite, and in that
case
\[
I_{N,1}=\int_0^\infty
\left\langle(T_N^2+yI)^{-2}v_N,v_N\right\rangle\,\dd y,
\qquad
I_{N,2}=2\int_0^\infty
\left\langle(T_N^2+yI)^{-3}v_N,v_N\right\rangle\,\dd y .
\]
In particular, finiteness of either left-hand integral implies
\(W_N(0)=0\).
\end{proposition}
\begin{proof}
Since \(\sigma(T_N^2+yI)\subseteq[y,\infty)\) for \(y>0\), the resolvents
exist, and spectral calculus gives
\[
\left\langle(T_N^2+yI)^{-r}v_N,v_N\right\rangle
=\sum_\mu\frac{W_N(\mu)}{(\mu^2+y)^r}.
\]
For \(\mu\neq0\), direct integration yields
\[
\int_0^\infty\frac{\dd y}{(\mu^2+y)^2}=\frac1{\mu^2},
\qquad
\int_0^\infty\frac{\dd y}{(\mu^2+y)^3}=\frac1{2\mu^4}.
\]
At \(\mu=0\), the corresponding contribution is
\(W_N(0)\int_0^\infty y^{-r}\,\dd y=W_N(0)\cdot\infty\). Tonelli's theorem
therefore proves both identities in \([0,\infty]\): when \(W_N(0)=0\) the
left-hand integrals equal \(I_{N,1}\) and \(I_{N,2}/2\), and when
\(W_N(0)>0\) they are infinite even though \(I_{N,1}\) and \(I_{N,2}\) may
be finite. In particular, finiteness of either left-hand integral implies
\(W_N(0)=0\).
\end{proof}

Thus inverse-spectral smallness can be studied through positive resolvent kernels on the real ray, without excluding near-zero eigenvalues one at a time. The low-mass estimate below controls the location of the spectral weight, while \eqref{eq:inverse-resolvent-1}--\eqref{eq:inverse-resolvent-2} measure the actual inverse-spectral cost.

\subsection{Delocalization on the arithmetic frequency window}
The support of the Riesz density localizes the required eigenfunction estimate. Define the compact arithmetic frequency window and the largest eigenfunction mass on it by
\[
J_N:=\{\tau:V(e^{-\tau}/N)\neq0\},\qquad
\vartheta_N:=\sup_{\varepsilon}
\int_{J_N}|\varepsilon(\tau)|^2w_H(\tau)\,\dd\tau ,
\]
where the supremum is over all normalized eigenfunctions of \(\widehat T_N\), including any zero modes.

\begin{theorem}[Frequency-window nonconcentration criterion]\label{thm:window-deloc}
With the notation above,
\begin{equation}\label{eq:window-atom}
\max_\mu W_N(\mu)\leqslant Q_N\vartheta_N,
\qquad
\rho_{N,\mathrm{full}}^{(2)}\leqslant\vartheta_N .
\end{equation}
Hence \(\vartheta_N<\rho_{\mathrm{req}}(N)\) is sufficient for the full pointwise coherence condition.
\end{theorem}
\begin{proof}
The density \(\mathcal V_N\) vanishes outside \(J_N\). For every normalized eigenfunction \(\varepsilon\), Cauchy--Schwarz therefore gives
\[
|\langle\varepsilon,\mathcal V_N\rangle_{w_H}|^2
\leqslant Q_N\int_{J_N}|\varepsilon|^2w_H\,\dd\tau
\leqslant Q_N\vartheta_N .
\]
For a fixed eigenvalue \(\mu\), the projection norm is
\(\|E_N(\mu)v_N\|=\sup_\varepsilon|\langle\varepsilon,v_N\rangle|\), where \(\varepsilon\) ranges over unit vectors in that eigenspace. Every such \(\varepsilon\) is itself a normalized eigenfunction, so the displayed estimate proves the first assertion, including for degenerate or infinite-dimensional zero eigenspaces. The second follows from \eqref{eq:atom-collision}.
\end{proof}

There is also a direct kernel estimate for this window mass. Define
\[
B_N(\xi):=\int_{\mathbb R}\frac{|A_N(\tau,\xi)|^2}{w_H(\tau)}\,\dd\tau,
\qquad
\mathfrak B_N:=\int_{J_N}\frac{B_N(\xi)}{w_H(\xi)}\,\dd\xi .
\]
For \(x,y\in\{\alpha,\beta\}\), introduce the finite boundary-kernel quantities
\[
C_{x,y}:=\left[\int_{\mathbb R}
\left(\int_{\mathbb R}
|\mathfrak E_N(x+it,y-iu)|^2\,\dd u\right)^{1/2}\dd t\right]^2,
\qquad
\mathfrak C_N:=\frac2\pi\sum_{x,y\in\{\alpha,\beta\}}C_{x,y}.
\]
Their finiteness follows from the Li--Liu majorant
\(|\mathfrak E_N(x+it,y-iu)|\ll_N(1+|t|)^{-3/2}(1+|u|)^{-3/2}\).

\begin{lemma}[Finiteness and uniform Hilbert--Schmidt envelope]\label{lem:B-finite}
For every fixed \(N\) in the Li--Liu realization,
\begin{equation}\label{eq:B-finite}
\mathfrak B_N\leqslant\mathfrak C_N\,|J_N|<\infty,
\end{equation}
where \(|J_N|\) is the Lebesgue measure of the compact frequency window. More precisely, the full Hilbert--Schmidt identity in Fourier--Laplace coordinates gives
\begin{equation}\label{eq:B-HS}
\mathfrak B_N\leqslant
\int_{\mathbb R}\frac{B_N(\xi)}{w_H(\xi)}\,\dd\xi
=\|T_N\|_{\HS}^2 .
\end{equation}
Consequently, under the uniform Li--Liu estimate,
\begin{equation}\label{eq:B-uniform}
\mathfrak B_N=O((\log N)^4).
\end{equation}
\end{lemma}
\begin{proof}
Separate the four choices of boundary real parts and write
\[
I_{x,y}(\tau,\xi):=\int_{\mathbb R}\int_{\mathbb R}
\mathfrak E_N(x+it,y-iu)e^{iu\tau-it\xi}\,\dd t\,\dd u .
\]
Then
\[
A_N(\tau,\xi)=\frac1{2\pi}
\sum_{x,y\in\{\alpha,\beta\}}e^{y\tau+x\xi}I_{x,y}(\tau,\xi).
\]
For each fixed \(t\), Plancherel in the \(u\)-variable, followed by Minkowski's inequality in \(t\), gives
\[
\int_{\mathbb R}|I_{x,y}(\tau,\xi)|^2\,\dd\tau
\leqslant2\pi C_{x,y},
\]
uniformly in \(\xi\). Since \(w_H(\tau)\geqslant e^{2y\tau}\) and \(w_H(\xi)\geqslant e^{2x\xi}\), expansion of the four-term sum yields
\[
\frac{B_N(\xi)}{w_H(\xi)}
\leqslant\frac2\pi\sum_{x,y\in\{\alpha,\beta\}}C_{x,y}
=\mathfrak C_N .
\]
Integration over \(J_N\) proves \eqref{eq:B-finite}. For \eqref{eq:B-HS}, define the weighted kernel by
\[
\mathcal K_N(\tau,\xi)
:=\frac{A_N(\tau,\xi)}{\sqrt{w_H(\tau)w_H(\xi)}} .
\]
This is the kernel of \(\widehat T_N\). Its squared Hilbert--Schmidt norm is
\[
\iint_{\mathbb R^2}|\mathcal K_N(\tau,\xi)|^2\,\dd\tau\,\dd\xi
=\int_{\mathbb R}\frac{B_N(\xi)}{w_H(\xi)}\,\dd\xi .
\]
Unitary invariance identifies this quantity with \(\|T_N\|_{\HS}^2\).
Restricting the nonnegative integral to \(J_N\) gives the stated inequality.
Finally, \eqref{eq:B-uniform} follows from the uniform Li--Liu Hilbert--Schmidt bound.
\end{proof}

\begin{proposition}[Kernel-and-eigenvalue bound for window mass]\label{prop:window-kernel}
Every normalized eigenfunction \(\varepsilon_\mu\) of \(\widehat T_N\) with eigenvalue \(\mu\neq0\) satisfies
\begin{equation}\label{eq:window-kernel}
\boxed{\quad
\int_{J_N}|\varepsilon_\mu|^2w_H\,\dd\tau
\leqslant\frac{\mathfrak B_N}{\mu^2},
\qquad
|\langle\varepsilon_\mu,\mathcal V_N\rangle_{w_H}|^2
\leqslant\frac{Q_N\mathfrak B_N}{\mu^2}.\quad}
\end{equation}
\end{proposition}
\begin{proof}
The eigenvalue equation \eqref{eq:T-hat} and Cauchy--Schwarz give
\[
|\varepsilon_\mu(\xi)|^2
\leqslant\frac1{\mu^2w_H(\xi)^2}
\left|\int A_N(\tau,\xi)\varepsilon_\mu(\tau)\,\dd\tau\right|^2
\leqslant\frac{B_N(\xi)}{\mu^2w_H(\xi)^2},
\]
because \(\int|\varepsilon_\mu|^2w_H\,\dd\tau=1\). Multiply by \(w_H(\xi)\), integrate over \(J_N\), and then apply Cauchy--Schwarz as in Theorem \ref{thm:window-deloc}.
\end{proof}

The pointwise form of the same eigenvalue equation gives the requested supremum/\(L^2\) estimate on the arithmetic window. Define
\[
\mathfrak S_N:=\sup_{\xi\in J_N}\frac{B_N(\xi)^{1/2}}{w_H(\xi)},
\qquad
C_V:=\frac1{\sqrt{2\pi}}\int_0^\infty|V(u)|\,\frac{\dd u}{u}<\infty .
\]
Since \(B_N(\xi)/w_H(\xi)\leqslant\mathfrak C_N\) and \(w_H\) has a positive minimum on the compact window, \(\mathfrak S_N\) is finite.

\begin{theorem}[Supremum-window bound for arithmetic coefficients]\label{thm:sup-window}
Every normalized eigenfunction \(\varepsilon_\mu\) with \(\mu\neq0\) satisfies
\begin{equation}\label{eq:sup-window-eigenfunction}
\boxed{\quad
\|\varepsilon_\mu\|_{L^\infty(J_N)}
\leqslant\frac{\mathfrak S_N}{|\mu|}\quad}
\end{equation}
and
\begin{equation}\label{eq:sup-window-coefficient}
\boxed{\quad
\frac1{\sqrt{2\pi}}\left|
\int_{\mathbb R}\varepsilon_\mu(\tau)V(e^{-\tau}/N)\,\dd\tau
\right|
\leqslant\frac{C_V\mathfrak S_N}{|\mu|}.\quad}
\end{equation}
Consequently, the full eigenspace weight obeys
\[
W_N(\mu)\leqslant\frac{C_V^2\mathfrak S_N^2}{\mu^2},
\]
and for every \(\eta>0\),
\begin{equation}\label{eq:sup-window-split}
\rho_{N,\mathrm{full}}^{(2)}
\leqslant\frac{C_V^2\mathfrak S_N^2}{Q_N\eta^2}+q_N(\eta)^2,
\qquad
a_N\leqslant\frac{C_V^2\mathfrak S_N^2}{Q_N\eta^2}+q_N(\eta).
\end{equation}
\end{theorem}
\begin{proof}
The pointwise estimate in the proof of Proposition \ref{prop:window-kernel} gives
\[
|\varepsilon_\mu(\xi)|
\leqslant\frac{B_N(\xi)^{1/2}}{|\mu|w_H(\xi)}
\leqslant\frac{\mathfrak S_N}{|\mu|}
\qquad(\xi\in J_N),
\]
which is \eqref{eq:sup-window-eigenfunction}. Outside \(J_N\), the density \(V(e^{-\tau}/N)\) vanishes. Hence \eqref{eq:W-integral} and the substitution \(u=e^{-\tau}/N\) give
\[
|\langle\varepsilon_\mu,\mathcal V_N\rangle_{w_H}|
\leqslant\frac{\|\varepsilon_\mu\|_{L^\infty(J_N)}}{\sqrt{2\pi}}
\int_{J_N}|V(e^{-\tau}/N)|\,\dd\tau
\leqslant\frac{C_V\mathfrak S_N}{|\mu|}.
\]
This proves \eqref{eq:sup-window-coefficient}. Applying the argument to all
unit vectors in a degenerate eigenspace gives the weight bound by the
eigenspace variational formula. The splitting at \(\eta\) in Theorem
\ref{thm:energy-weight} now yields \eqref{eq:sup-window-split}.
\end{proof}

The pointwise row quantity can be reduced exactly to an average energy and a derivative energy. For a compact interval \(I\subseteq J_N\), define
\[
F_N(\xi):=\frac{B_N(\xi)^{1/2}}{w_H(\xi)},\qquad
B_{1,N}(\xi):=\int_{\mathbb R}
\frac{|\partial_\xi A_N(\tau,\xi)|^2}{w_H(\tau)}\,\dd\tau ,
\]
and
\[
\mathfrak B_N(I):=\int_I\frac{B_N(\xi)}{w_H(\xi)}\,\dd\xi,
\qquad
\mathfrak B_{1,N}(I):=\int_I\frac{B_{1,N}(\xi)}{w_H(\xi)}\,\dd\xi,
\qquad
\kappa_{H,N}(I):=\sup_{\xi\in I}\frac{|w_H'(\xi)|}{w_H(\xi)} .
\]
The fixed-\(N\) kernel majorant makes these quantities finite.

\begin{proposition}[Supremum-to-average reduction with a derivative row kernel]\label{prop:sup-to-average}
For every compact interval \(I\subseteq J_N\) of positive length,
\begin{equation}\label{eq:sup-to-average}
\boxed{\quad
\sup_{\xi\in I}F_N(\xi)
\leqslant |I|^{-1/2}\mathfrak B_N(I)^{1/2}
+|I|^{1/2}\left(\mathfrak B_{1,N}(I)^{1/2}
+\kappa_{H,N}(I)\mathfrak B_N(I)^{1/2}\right).\quad}
\end{equation}
In particular, if \(J_N\) is an interval, this bounds \(\mathfrak S_N\) entirely by integrated row-kernel quantities; for a general compact window one may apply it on the intervals of a finite cover.
\end{proposition}
\begin{proof}
For \(\varepsilon>0\), put \(F_{N,\varepsilon}:=(B_N+\varepsilon)^{1/2}/w_H\). The one-dimensional inequality
\[
f(\xi)\leqslant f(\eta)+\int_I|f'|
\]
holds for every absolutely continuous \(f\geqslant0\) and every \(\xi,\eta\in I\). Averaging in \(\eta\) and applying Cauchy--Schwarz give
\begin{equation}\label{eq:one-d-sup-average}
\sup_I f\leqslant |I|^{-1/2}\|f\|_{L^2(I)}
+|I|^{1/2}\|f'\|_{L^2(I)} .
\end{equation}
Differentiation of \(B_N\) and Cauchy--Schwarz in \(\tau\) give
\[
|B_N'(\xi)|
\leqslant2B_N(\xi)^{1/2}B_{1,N}(\xi)^{1/2}.
\]
Consequently, at every point,
\[
|F_{N,\varepsilon}'|
\leqslant\frac{B_{1,N}^{1/2}}{w_H}
+\frac{|w_H'|}{w_H}F_{N,\varepsilon}.
\]
Apply \eqref{eq:one-d-sup-average} to \(F_{N,\varepsilon}\), then use
\(\|F_{N,\varepsilon}'\|_2\leqslant\mathfrak B_{1,N}(I)^{1/2}
+\kappa_{H,N}(I)\|F_{N,\varepsilon}\|_2\). Finally let
\(\varepsilon\downarrow0\); monotone convergence on the compact interval proves \eqref{eq:sup-to-average}.
\end{proof}

Theorem \ref{thm:sup-window} is the direct supremum/\(L^2\) counterpart of the integrated window estimate, and Proposition \ref{prop:sup-to-average} makes the passage from its pointwise input to integrated inputs explicit. The new quantity \(\mathfrak B_{1,N}(I)\), however, is the energy of the differentiated full residual row kernel, not a quantity bounded by the original Hilbert--Schmidt norm. No uniform smallness of either integrated term is proved here. Thus estimating \(\mathfrak S_N\) still requires arithmetic cancellation in \(A_N^{(P)}-A_N^{(D)}-A_N^{(K)}\), rather than a global Hilbert--Schmidt majorant alone. The arithmetic-energy estimate \eqref{eq:energy-atom} is an alternative that instead uses the vector-specific residual energy \(m_{N,2}\).

Proposition \ref{prop:window-kernel} joins the two remaining problems explicitly: delocalization can be deduced from a bound on the arithmetic Laplace kernel together with lower control of \(|\mu|\) on every mode carrying arithmetic weight. Lemma \ref{lem:B-finite} proves both finiteness and the uniform envelope \eqref{eq:B-uniform}, but that envelope is far from the smallness required below, and it does not provide a lower spectral bound.

The pointwise eigenvalue requirement can nevertheless be relaxed. Only the total arithmetic mass near zero is needed, while all modes outside that neighbourhood are treated by the kernel estimate. Define
\begin{equation}\label{eq:low-mass}
q_N(\eta):=\frac1{Q_N}\sum_{|\mu|\leqslant\eta}W_N(\mu),
\qquad \eta>0,
\end{equation}
including any zero mode. The following two-scale bound is the main delocalization estimate of this section.

\begin{theorem}[Low-mass/kernel splitting for actual eigenbasis delocalization]\label{thm:low-mass-split}
For every \(\eta>0\),
\begin{equation}\label{eq:split-collision}
\boxed{\quad
\rho_{N,\mathrm{full}}^{(2)}
\leqslant \frac{\mathfrak B_N}{\eta^2}+q_N(\eta)^2,
\qquad
a_N\leqslant \frac{\mathfrak B_N}{\eta^2}+q_N(\eta).\quad}
\end{equation}
Moreover, if
\begin{equation}\label{eq:poisson-low}
\mathfrak L_N(\eta)
:=\frac{2\eta^2}{Q_N}
\left\langle(T_N^2+\eta^2I)^{-1}v_N,v_N\right\rangle
=-\frac{2\eta}{Q_N}\Impart\mathcal R_N(i\eta),
\end{equation}
then \(q_N(\eta)\leqslant\mathfrak L_N(\eta)\), and consequently
\begin{equation}\label{eq:resolvent-split}
\rho_{N,\mathrm{full}}^{(2)}
\leqslant\frac{\mathfrak B_N}{\eta^2}+\mathfrak L_N(\eta)^2,
\qquad
a_N\leqslant\frac{\mathfrak B_N}{\eta^2}+\mathfrak L_N(\eta).
\end{equation}
Thus a single value of \(\eta\) for which
\(\mathfrak B_N\eta^{-2}+\mathfrak L_N(\eta)^2
<\rho_{\mathrm{req}}(N)\) proves the full pointwise coherence condition.
\end{theorem}
\begin{proof}
Normalize the spectral atoms by \(z_\mu=W_N(\mu)/Q_N\). For \(|\mu|>\eta\), Proposition \ref{prop:window-kernel}, applied through the eigenspace variational formula used in Theorem \ref{thm:window-deloc}, gives
\(z_\mu\leqslant\mathfrak B_N/\mu^2\leqslant\mathfrak B_N/\eta^2\).
Therefore
\[
\sum_{|\mu|>\eta}z_\mu^2
\leqslant\frac{\mathfrak B_N}{\eta^2}
\sum_{|\mu|>\eta}z_\mu
\leqslant\frac{\mathfrak B_N}{\eta^2}.
\]
For \(|\mu|\leqslant\eta\), each atom is at most \(q_N(\eta)\), and
\(\sum_{|\mu|\leqslant\eta}z_\mu^2\leqslant q_N(\eta)^2\). The largest atom is at most the maximum of \(\mathfrak B_N/\eta^2\) and \(q_N(\eta)\), which proves \eqref{eq:split-collision}.

For the resolvent bound, use
\[
\mathbf 1_{|x|\leqslant\eta}
\leqslant\frac{2\eta^2}{x^2+\eta^2}.
\]
Integration against the spectral measure of \(v_N\) gives
\(q_N(\eta)\leqslant\mathfrak L_N(\eta)\). The resolvent identity follows by writing
\((i\eta-x)^{-1}=(-x-i\eta)/(x^2+\eta^2)\). Substitution into
\eqref{eq:split-collision} proves \eqref{eq:resolvent-split} and the stated threshold.
\end{proof}

This removes the need for a uniform lower bound on every individual nonzero eigenvalue: many small eigenvalues are harmless when their total arithmetic mass is small. The remaining analytic task is to bound the two explicit quantities \(\mathfrak B_N\eta^{-2}\) and \(\mathfrak L_N(\eta)\), with an admissible scale \(\eta=\eta_N\), rather than to diagnose each near-zero mode separately.

\begin{remark}[The scale obstruction in the Hilbert--Schmidt envelope]
The estimate \eqref{eq:B-uniform} alone cannot close the splitting argument. Since
\(\rho_{\mathrm{req}}(N)\asymp(\log N)^{-4}\), making
\(\mathfrak B_N\eta^{-2}\) smaller than the threshold by using only
\(\mathfrak B_N=O((\log N)^4)\) would require \(\eta\) to grow faster than
\((\log N)^4\). But \(\|T_N\|=O((\log N)^2)\), so at such a scale all spectral mass lies in \([-\eta,\eta]\), and the low-mass term is not small. A successful application must therefore exploit localization on \(J_N\) to improve \(\mathfrak B_N\) substantially, or control the optimized eigenbasis collision directly. This is a genuine obstruction to closure from Hilbert--Schmidt data alone, not merely a missing choice of \(\eta\).
\end{remark}

\subsection{Scaling limits, the degenerate Hilbert--Schmidt scale, and generic obstructions}
For any positive scale \(R_N\), define the arithmetic spectral probability measure
\[
\nu_N^{(R)}:=\frac1{Q_N}\sum_\mu W_N(\mu)\,\delta_{\mu/R_N}.
\]
Its moments are exactly
\begin{equation}\label{eq:scaled-arithmetic-moments}
\int_{\mathbb R}x^k\,\dd\nu_N^{(R)}(x)
=\frac{m_{N,k}}{Q_NR_N^k}
\qquad(k\geqslant0).
\end{equation}
If \(R_N\geqslant\|T_N\|\), then \(\supp\nu_N^{(R)}\subseteq[-1,1]\). For a probability measure \(\nu\) on \(\mathbb R\), define its interval modulus by
\[
\omega_\nu(\delta):=\sup_{x\in\mathbb R}\nu([x-\delta,x+\delta]),
\qquad \delta>0.
\]
It tends to zero as \(\delta\downarrow0\) precisely when \(\nu\) has no atoms.

\begin{theorem}[Quantitative atomless-scaling criterion]\label{thm:atomless-scaling}
Suppose that \(\nu_N^{(R)}\) converges weakly to an atomless probability measure \(\nu\), and let \(d_{\mathrm L}(\nu_N^{(R)},\nu)\leqslant\varepsilon_N\), where \(d_{\mathrm L}\) is the L\'evy metric. Then
\begin{equation}\label{eq:levy-atom-bound}
\boxed{\quad
\inf_{\mathcal B}\rho_{N,\mathcal B}^{(2)}
\leqslant\rho_{N,\mathrm{full}}^{(2)}
\leqslant a_N
\leqslant\omega_\nu(4\varepsilon_N)+2\varepsilon_N .\quad}
\end{equation}
In particular, weak convergence to an atomless limit implies \(a_N\to0\) and hence \(\rho_{N,\mathrm{full}}^{(2)}\to0\). The pointwise coherence condition follows if the right side of \eqref{eq:levy-atom-bound} is smaller than \(\rho_{\mathrm{req}}(N)\).
\end{theorem}
\begin{proof}
Write \(F_N\) and \(F\) for the distribution functions of \(\nu_N^{(R)}\) and \(\nu\). The L\'evy bound gives
\[
F(x-\varepsilon_N)-\varepsilon_N
\leqslant F_N(x)
\leqslant F(x+\varepsilon_N)+\varepsilon_N .
\]
For every interval \((a,b]\), subtraction yields
\[
\nu_N^{(R)}((a,b])\leqslant\nu((a-\varepsilon_N,b+\varepsilon_N])+2\varepsilon_N .
\]
Apply this to intervals shrinking to \([x-\delta,x+\delta]\), and then set \(\delta=\varepsilon_N\). An atom of \(\nu_N^{(R)}\) at \(x\) therefore has mass at most \(\omega_\nu(4\varepsilon_N)+2\varepsilon_N\). Since \(a_N\) is the largest such atom, \eqref{eq:atom-collision} and Theorem \ref{thm:basis-optimization} prove \eqref{eq:levy-atom-bound}.

Weak convergence on \(\mathbb R\) implies \(d_{\mathrm L}(\nu_N^{(R)},\nu)\to0\). An atomless measure has \(\omega_\nu(\delta)\to0\); otherwise a subsequence of interval centers would have a convergent subsequence, or escape to infinity, and tightness of the single probability measure \(\nu\) would again force a point of positive mass. This proves the asymptotic assertion. The final assertion is the definition of the coherence threshold.
\end{proof}

The scale must nevertheless carry nondegenerate arithmetic second-moment mass. The natural scale supplied by the standing Hilbert--Schmidt estimate does not.

\begin{proposition}[Forced degeneracy at the Hilbert--Schmidt scale]\label{prop:HS-scale-degeneracy}
Put
\[
R_{\HS}(N):=C_{\HS}(\log N)^2,
\qquad \nu_N:=\nu_N^{(R_{\HS})}.
\]
Then \(\supp\nu_N\subseteq[-1,1]\), but
\begin{equation}\label{eq:HS-second-moment-degeneracy}
\boxed{\quad
\int_{[-1,1]}x^2\,\dd\nu_N(x)
=\frac{m_{N,2}}{Q_NR_{\HS}(N)^2}
=O_\varphi((\log N)^{-1})\longrightarrow0.\quad}
\end{equation}
Consequently \(\nu_N\) converges weakly to \(\delta_0\). More generally, every weakly convergent subsequence has limit \(\delta_0\), so no subsequence can satisfy the atomless-limit hypothesis of Theorem \ref{thm:atomless-scaling} at this scale.
\end{proposition}
\begin{proof}
The support assertion follows from \(\|T_N\|\leqslant R_{\HS}(N)\). Formula \eqref{eq:scaled-arithmetic-moments}, Proposition \ref{prop:coarse-second-energy}, and \(Q_N\to Q_\infty>0\) give \eqref{eq:HS-second-moment-degeneracy}. For every \(\varepsilon>0\), Chebyshev's inequality yields
\[
\nu_N(|x|\geqslant\varepsilon)
\leqslant\varepsilon^{-2}\int x^2\,\dd\nu_N(x)\longrightarrow0.
\]
Since \(\nu_N\) is a probability measure, this proves weak convergence to \(\delta_0\) and the subsequence assertion.
\end{proof}

Thus the atomless-limit hypothesis of Theorem \ref{thm:atomless-scaling} cannot be used at the scale \(R_{\HS}(N)\). More generally, if \(R_N\geqslant\|T_N\|\) and the compactly supported measures \(\nu_N^{(R)}\) converge weakly to an atomless \(\nu\), then uniform support in \([-1,1]\) gives convergence of the second moments. Since an atomless probability measure has positive second moment, necessarily
\begin{equation}\label{eq:nondegenerate-scale}
\liminf_{N\to\infty}\frac{m_{N,2}}{Q_NR_N^2}
=\int x^2\,\dd\nu(x)>0
\end{equation}
along that convergent sequence. A nondegenerate fixed-compact scaling therefore requires the arithmetic second energy to be comparable to \(Q_NR_N^2\), not merely to be bounded above by it. Whether the actual residual operator has such a scale and an atomless limit remains open.

A weak atomless limit gives only \(o(1)\). It does not give the required logarithmic rate in \(\rho_{\mathrm{req}}(N)\). One must also estimate the L\'evy discrepancy, or another interval discrepancy, accurately enough to make the right side of \eqref{eq:levy-atom-bound} small. The required moments and rates are exactly those in \eqref{eq:scaled-arithmetic-moments}. Proposition \ref{prop:HS-scale-degeneracy} rules out the easiest scale.

The next construction shows why this residual-specific arithmetic input cannot be replaced by smallness of the operator norm or by the general kernel inequalities above. It uses the actual Riesz vector but a test operator, not the Li--Liu residual operator.

\begin{proposition}[Rank-one saturation of the general spectral estimates]\label{prop:rank-one-sharp}
For every real \(c\neq0\), define on \(H_N\)
\[
S_{N,c}x:=\frac{c}{Q_N}\langle x,v_N\rangle_{H_N}\,v_N .
\]
Then \(S_{N,c}\) is self-adjoint and Hilbert--Schmidt, with
\begin{equation}\label{eq:rank-one-data}
S_{N,c}v_N=cv_N,\qquad
\|S_{N,c}\|=\|S_{N,c}\|_{\HS}=|c|,
\qquad
\langle S_{N,c}v_N,v_N\rangle=cQ_N .
\end{equation}
Its optimized collision quantity for \(v_N\) is \(1\), and its window mass is \(\vartheta_N[S_{N,c}]=1\). Moreover, the kernel constant defined by the same formula on the same window satisfies
\begin{equation}\label{eq:rank-one-B}
\mathfrak B_N[S_{N,c}]=c^2 .
\end{equation}
Consequently, even \(\|S_{N,c}\|\to0\) and \(\langle S_{N,c}v_N,v_N\rangle\to0\) do not imply spectral delocalization.
\end{proposition}
\begin{proof}
The identities in \eqref{eq:rank-one-data} follow immediately from \(\|v_N\|^2=Q_N\). The only nonzero eigenvalue is \(c\), it is simple, and \(v_N\) is its eigenvector. Hence the optimized collision quantity is \(1\). The normalized eigenfunction in Fourier--Laplace coordinates is \(Q_N^{-1/2}\mathcal V_N\), which is supported on \(J_N\); therefore its window mass is \(1\).

For any test operator, the Hilbert--Schmidt identity gives \(\mathfrak B_N\leqslant\|S_{N,c}\|_{\HS}^2=c^2\). Conversely, Proposition \ref{prop:window-kernel} applied to the sole nonzero mode gives
\[
Q_N\leqslant\frac{Q_N\mathfrak B_N[S_{N,c}]}{c^2},
\]
so \(\mathfrak B_N[S_{N,c}]\geqslant c^2\), proving \eqref{eq:rank-one-B}. Finally, \(Q_N\) is bounded, so choosing \(c=c_N\to0\) makes both the operator norm and the quadratic form tend to zero while the collision quantity remains \(1\).
\end{proof}

The same example also saturates the low-mass splitting: for \(\eta<|c|\), the high-mode term is \(c^2/\eta^2>1\); for \(\eta\geqslant|c|\), all arithmetic mass lies in the low interval. Thus no theorem using only \(Q_N\), operator or Hilbert--Schmidt norms, the Riesz support \(J_N\), and the general kernel estimates can close the core problem. Any further progress must distinguish the residual kernel \(P_N-D_N-K_N\) from this rank-one kernel, for example through the scaled arithmetic moments in \eqref{eq:scaled-arithmetic-moments} or through a genuinely residual-specific fourth-order estimate.

\subsection{What the odd-character Gram matrix does and does not identify}
Finally, we separate the visible finite-rank data from the full spectral problem. For \(\chi\in\cX\), let
\[
f_\chi(s)=\frac1{\sqrt M}\frac{g_\chi(s)}{1+s},
\qquad g_\chi(s)=\frac{L'}{L}(\tfrac12+s,\chi),
\]
and let \(\Pi_N\) be the orthogonal projection onto \(\operatorname{span}\{f_\chi\}\). If \(G_N\) is the Gram matrix of the \(f_\chi\) and \(G_N^+\) is its Moore--Penrose inverse, the bridge identity \(\ell_N(f_\chi)=-P_\chi/\sqrt M\) gives
\begin{equation}\label{eq:visible-mass}
\|\Pi_Nv_N\|^2
=\frac1M\,\mathsf p_N^*G_N^+\mathsf p_N,\qquad
\|(I-\Pi_N)v_N\|^2
=Q_N-\frac1M\,\mathsf p_N^*G_N^+\mathsf p_N ,
\qquad \mathsf p_N:=(P_\chi)_{\chi\in\cX}.
\end{equation}
More generally, for every spectral projection \(E_N(\mu)\) of the full residual operator,
\begin{equation}\label{eq:visible-hidden}
W_N(\mu)=
\left\|E_N(\mu)\Pi_Nv_N
+E_N(\mu)(I-\Pi_N)v_N\right\|^2 .
\end{equation}

\begin{proposition}[Limitation of the correlation Gram basis]\label{prop:gram-limit}
The odd-character vector and Gram matrix determine the visible projection \(\Pi_Nv_N\) through \eqref{eq:visible-mass}. They do not, by themselves, determine the hidden projection \((I-\Pi_N)v_N\), the full spectral projections \(E_N(\mu)\), or the cross terms in \eqref{eq:visible-hidden}. In particular, an eigenbasis of the positive correlation operator need not be an eigenbasis of \(T_N=P_N-D_N-K_N\).
\end{proposition}
\begin{proof}
The coordinates of \(\Pi_Nv_N\) in the correlation span are determined by the inner products \(\langle f_\chi,v_N\rangle=-P_\chi/\sqrt M\) and by \(G_N\). Formula \eqref{eq:visible-mass} is the corresponding Gram-normal form. The residual operator contains the additional diagonal and Beta-model kernels, so its spectral projections depend on those kernels as well. Formula \eqref{eq:visible-hidden} shows exactly which visible, hidden, and cross terms enter a full spectral weight.
\end{proof}

Theorem \ref{thm:full-identification} supplies the missing full-kernel identification, while Theorem \ref{thm:window-deloc} and \eqref{eq:scalar-resolvent} give two exact routes to the actual eigenbasis estimate. Proposition \ref{prop:gram-limit} does not leave a structural ambiguity in the full problem: the cyclic reduction in Proposition \ref{prop:cyclic-reduction} retains the entire hidden component relevant to \(v_N\), and Theorem \ref{thm:moment-reconstruction} reconstructs all its spectral atoms. A Gram realization based only on the odd-character correlation span, however, must still account for the hidden component; if it retains the original vector, it must also include the zero-mode term \eqref{eq:zero-mode} or apply Proposition \ref{prop:range-reduction}.

\section{Quantitative criteria beyond GRH}\label{sec:beyond}
This section isolates what can be proved about the two remaining factors without assuming new arithmetic estimates. The results are general finite-dimensional criteria. Their application to the full Goldbach operator uses the explicit operator identification in Section \ref{sec:operator-id}, together with the actual spectral weights, range reduction, and an explicit choice of eigenbasis in degenerate eigenspaces.

\subsection{The two stages of basis rotation}
In the \((A1')\) interface, \(R_N=U_N^*F_N\), where \(F_N\) is a unitary discrete Fourier matrix and \(U_N\) comes from the Gram eigenbasis. These two stages have different content and should be estimated separately.

\begin{proposition}[Two-stage rotation factorization]\label{prop:two-stage}
Let \(P\in\mathbb C^M\) be nonzero, and let \(F,U\) be unitary. Define
\[
A_F=\frac{\IPR(FP)}{\IPR(P)},\qquad
A_U=\frac{\IPR(U^*FP)}{\IPR(FP)},\qquad
A=\frac{\IPR(U^*FP)}{\IPR(P)}.
\]
Then
\[
\boxed{\quad A=A_FA_U,\qquad M^{-1}\leqslant A_F,A_U\leqslant M.\quad}
\]
In particular, delocalization after the Fourier stage does not by itself imply delocalization after the Gram-eigenbasis stage.
\end{proposition}
\begin{proof}
Unitarity preserves \(\ell^2\)-norms, so all denominators are nonzero. Multiplication of the two definitions gives the identity. The bounds follow from \(M^{-1}\leqslant\IPR(x)\leqslant1\) for every nonzero \(x\in\mathbb C^M\).
\end{proof}

The Gram stage also has a direct arithmetic-energy estimate. It attacks the matrix elements of \(U_N\) without identifying them with eigenfunctions of the full residual operator.

\begin{proposition}[Gram-energy bounds for the second rotation stage]\label{prop:gram-energy}
Let \(G\) be an \(M\times M\) positive-definite Hermitian matrix, let \(U\) diagonalize it with eigenvalues \(\lambda_j>0\), and let \(y\in\mathbb C^M\) be nonzero. Put \(q=U^*y\) and define
\[
\mathcal E_{G,k}(y):=\frac{\|G^ky\|_2^2}{\|y\|_2^2}
=\frac{y^*G^{2k}y}{y^*y},
\qquad
q_{G,y}(\eta):=\frac1{\|y\|_2^2}
\sum_{\lambda_j\leqslant\eta}|\langle y,u_j\rangle|^2 .
\]
For every integer \(k\geqslant1\) and every \(\eta>0\),
\begin{equation}\label{eq:gram-energy-ipr}
\boxed{\quad
\IPR(q)\leqslant
\frac{\mathcal E_{G,k}(y)}{\eta^{2k}}+q_{G,y}(\eta)^2,
\qquad
\frac{\|q\|_\infty^2}{\|y\|_2^2}
\leqslant\frac{\mathcal E_{G,k}(y)}{\eta^{2k}}+q_{G,y}(\eta).\quad}
\end{equation}
In particular, for the Gram stage \(y=F_NP_N\), the first input is the explicit arithmetic quantity \(y^*G_N^2y/y^*y\); all higher inputs are finite Gram moments of the same kind.
\end{proposition}
\begin{proof}
For an eigenvector \(u_j\), the eigenvalue equation gives
\[
|\langle y,u_j\rangle|
=\lambda_j^{-k}|\langle G^ky,u_j\rangle|
\leqslant\lambda_j^{-k}\|G^ky\|_2 .
\]
Thus the normalized squared coefficient \(z_j=|\langle y,u_j\rangle|^2/\|y\|_2^2\) satisfies \(z_j\leqslant\mathcal E_{G,k}(y)\lambda_j^{-2k}\). For \(\lambda_j>\eta\), this is at most \(\mathcal E_{G,k}(y)\eta^{-2k}\), and the corresponding collision sum is bounded by that maximum times \(\sum_{\lambda_j>\eta}z_j\leqslant1\). For \(\lambda_j\leqslant\eta\), each \(z_j\) is at most \(q_{G,y}(\eta)\), and their collision sum is at most \(q_{G,y}(\eta)^2\). This proves the IPR bound; the supremum bound follows by taking the larger of the two possible coefficient bounds and then weakening the maximum to a sum.
\end{proof}

Proposition \ref{prop:gram-energy} separates the bulk matrix-element problem from isolated small-eigenvalue spikes. It does not estimate \(y^*G_N^2y\) or the low-mode mass; those are the remaining arithmetic inputs. Combining it with Proposition \ref{prop:sup-route} shows that, for every \(k\) and \(\eta\), the sufficient supremum-norm threshold is implied by
\[
M\kappa_\lambda(N)
\left(\frac{\mathcal E_{G_N,k}(F_NP_N)}{\eta^{2k}}
+q_{G_N,F_NP_N}(\eta)\right)
<\Creq(N).
\]
This route uses the actual Gram matrix elements and preserves the \(2\to4\) content of the rotation problem; it is not an assertion about eigenvalue locations alone.

A useful quantitative comparison is obtained by measuring changes of bases in the \(2\to4\) norm rather than by rank.

\begin{lemma}[Two-sided stability under basis perturbation]\label{lem:rotation-stability}
Let \(x\in\mathbb C^M\) be nonzero, and let \(R,S\) be unitary matrices. Put
\[
A_R=\frac{\IPR(Rx)}{\IPR(x)},\qquad
A_S=\frac{\IPR(Sx)}{\IPR(x)},\qquad
\varepsilon=\|R-S\|_{2\to4}\frac{\|x\|_2}{\|x\|_4}.
\]
Then
\[
\boxed{\quad
\bigl(A_S^{1/4}-\varepsilon\bigr)_+^4
\leqslant A_R\leqslant
\bigl(A_S^{1/4}+\varepsilon\bigr)^4,\quad}
\]
where \(t_+=\max(t,0)\). In particular, when \(S=I\),
\[
(1-\varepsilon)_+^4\leqslant A_R\leqslant(1+\varepsilon)^4.
\]
\end{lemma}
\begin{proof}
Unitarity gives \(\|Rx\|_2=\|Sx\|_2=\|x\|_2\). By the triangle inequality and the definition of the induced norm,
\[
\left|\|Rx\|_4-\|Sx\|_4\right|
\leqslant\|(R-S)x\|_4
\leqslant\|R-S\|_{2\to4}\|x\|_2
=\varepsilon\|x\|_4.
\]
Since \(A_R^{1/4}=\|Rx\|_4/\|x\|_4\) and \(A_S^{1/4}=\|Sx\|_4/\|x\|_4\), this is exactly
\(|A_R^{1/4}-A_S^{1/4}|\leqslant\varepsilon\). Taking fourth powers proves both bounds.
\end{proof}

Lemma \ref{lem:rotation-stability} applies directly to the second stage by taking \(x=F_NP_N\), \(S=U_N^*\), and \(R\) to be a model unitary, or vice versa. It shows what a spectral approximation must preserve: not merely eigenvalue locations, but the \(2\to4\) action of the eigenbasis on the arithmetic vector.

\subsection{The inverse-spectrum factor as a reweighted norm ratio}
We next give an exact formula for \(\kappa_\lambda\) that makes the effect of nearly zero eigenvalues explicit. Let \(q=(q_j)\) be nonzero, \(\lambda_j>0\), and define
\[
Q=\sum_j|q_j|^2,\qquad z_j=\frac{|q_j|^2}{Q},\qquad
w_j=\lambda_j^{-1},\qquad y_j=z_jw_j .
\]
Only indices with \(z_j>0\) need to be retained.

\begin{proposition}[Exact reweighted \texorpdfstring{$\ell^1/\ell^2$}{l1/l2} formula]\label{prop:kappa-norm}
With the notation above,
\[
\IPR(q)=\|z\|_2^2,\qquad
\rho^{(2)}=\frac{\|y\|_2^2}{\|y\|_1^2},
\]
and hence
\[
\boxed{\quad
\kappa_\lambda
=\frac{\|y\|_2^2}{\|y\|_1^2\,\|z\|_2^2}.\quad}
\]
If \(w_{\min}\leqslant w_j\leqslant w_{\max}\) on \(\supp z\), and \(B=w_{\max}/w_{\min}\), then
\[
B^{-2}\leqslant\kappa_\lambda\leqslant B^2 .
\]
\end{proposition}
\begin{proof}
Substitution of \(z,w\) into the definitions gives
\[
\rho^{(2)}
=\frac{\sum_jz_j^2w_j^2}{(\sum_jz_jw_j)^2}
=\frac{\|y\|_2^2}{\|y\|_1^2},
\qquad \IPR(q)=\sum_jz_j^2=\|z\|_2^2.
\]
For the spectral-range bound, use
\[
\|y\|_2^2\leqslant w_{\max}^2\|z\|_2^2,
\qquad \|y\|_1\geqslant w_{\min}
\]
for the upper bound, and reverse these two comparisons for the lower bound.
\end{proof}

The ratio \(B\) is a convenient sufficient control, but it is not necessary: regularly decaying spectra can have a large global ratio and still have bounded \(\kappa_\lambda\), as the exponential-kernel theorem below shows. The next lemma localizes the precise bulk and tail quantities that matter.

\begin{lemma}[Bulk--tail criterion]\label{lem:bulk-tail}
Let \(I=\|z\|_2^2\). For any set \(S\) of indices, define
\[
a_S=\sum_{j\in S}z_j^2w_j^2,\qquad
b_S=\sum_{j\in S}z_jw_j,\qquad
\kappa_{S;I}=\frac{a_S}{I b_S^2},
\]
and let \(T\) be the complementary set. Suppose \(b_S>0\). If
\[
a_T\leqslant\varepsilon a_S,\qquad b_T\leqslant\varepsilon b_S
\]
for some \(0\leqslant\varepsilon<1\), then
\[
(1+\varepsilon)^{-2}\kappa_{S;I}
\leqslant\kappa_\lambda
\leqslant(1+\varepsilon)\kappa_{S;I}.
\]
The upper bound already follows from \(a_T\leqslant\varepsilon a_S\) alone.
\end{lemma}
\begin{proof}
The exact formula gives
\[
\kappa_\lambda=\frac{a_S+a_T}{I(b_S+b_T)^2}.
\]
For the upper bound, use \(a_T\leqslant\varepsilon a_S\) and \(b_T\geqslant0\). For the lower bound, discard \(a_T\) and use \(b_T\leqslant\varepsilon b_S\).
\end{proof}

Thus a tail of nearly zero eigenvalues is harmless only when both its weighted collision term \(a_T\) and its first inverse-spectral moment \(b_T\) are controlled. This is sharper than an assertion about the number of tail eigenvalues or the rank of a perturbation.

\subsection{Stability under relative spectral approximation}
The following estimate explains why absolute bulk eigenvalue bounds, such as Weyl inequalities, are insufficient for inverse moments unless they are supplemented by relative control near zero.

\begin{lemma}[Relative-spectrum stability]\label{lem:relative-spectrum}
Fix \(z\), and let \(w_j,\widetilde w_j>0\) satisfy
\[
(1-\delta)w_j\leqslant\widetilde w_j\leqslant(1+\delta)w_j
\qquad(j\in\supp z)
\]
for some \(0\leqslant\delta<1\). Define \(\kappa\) and \(\widetilde\kappa\) using \(w\) and \(\widetilde w\), respectively. Then
\[
\boxed{\quad
\left(\frac{1-\delta}{1+\delta}\right)^2\kappa
\leqslant\widetilde\kappa
\leqslant\left(\frac{1+\delta}{1-\delta}\right)^2\kappa .\quad}
\]
\end{lemma}
\begin{proof}
Write \(a=\sum_jz_j^2w_j^2\), \(b=\sum_jz_jw_j\), and similarly \(\widetilde a,\widetilde b\). Then
\[
(1-\delta)^2a\leqslant\widetilde a\leqslant(1+\delta)^2a,
\qquad
(1-\delta)b\leqslant\widetilde b\leqslant(1+\delta)b.
\]
Substitute these bounds into \(\kappa=a/(Ib^2)\) and \(\widetilde\kappa=\widetilde a/(I\widetilde b^2)\).
\end{proof}

For \(\lambda_j=\mu_j^2\), one has \(w_j=\mu_j^{-2}\). Therefore the hypothesis of Lemma \ref{lem:relative-spectrum} is a uniform relative condition on every spectral weight supporting the arithmetic vector. It is exactly the kind of information that an isolated near-zero eigenvalue can violate even when all bulk eigenvalues satisfy an absolute Weyl bound.

\subsection{A supremum-norm route to the coherence threshold}
Finally, the fourth-power rotation factor can be avoided altogether if one directly controls the largest eigenbasis coefficient.

\begin{proposition}[Supremum-norm coherence criterion]\label{prop:sup-route}
For every nonzero \(P\in\mathbb C^M\) and unitary \(R\),
\[
C_H(N)=M\IPR(\sqrt M\,RP)
\leqslant M\frac{\|RP\|_\infty^2}{\|P\|_2^2}.
\]
Consequently,
\[
M\rho_N^{(2)}
\leqslant M\frac{\|R_NP_N\|_\infty^2}{\|P_N\|_2^2}\,
\kappa_\lambda(N).
\]
In particular, the sufficient condition
\[
\boxed{\quad
M\frac{\|R_NP_N\|_\infty^2}{\|P_N\|_2^2}\,
\kappa_\lambda(N)<\Creq(N)\quad}
\]
implies the pointwise condition \((A4)\).
\end{proposition}
\begin{proof}
For any vector \(x\),
\[
\|x\|_4^4=\sum_j|x_j|^4
\leqslant\|x\|_\infty^2\|x\|_2^2,
\qquad
\IPR(x)\leqslant\frac{\|x\|_\infty^2}{\|x\|_2^2}.
\]
Apply this to \(x=\sqrt M\,RP\). The factor \(\sqrt M\) cancels in the ratio, and unitarity gives \(\|RP\|_2=\|P\|_2\). Multiply by \(\kappa_\lambda\) and use Theorem \ref{thm:factor}.
\end{proof}

Proposition \ref{prop:sup-route} replaces a fourth-order tensor estimate by a uniform bound on eigenbasis matrix elements against the arithmetic vector. It does not make that bound automatic: the Householder example in Proposition \ref{prop:rotation-example} shows that the supremum can be as large as the full \(\ell^2\)-norm. Its value is to identify a precise alternative target for the actual Gram eigenbasis.
\section{Exact spectrum and moments of an exponential convolution kernel}\label{sec:exponential}
We study the fixed model associated with the Fourier symbol \((c^2+\xi^2)^{-1}\); classical background on convolution operators can be found in \cite{Widom1974}. Every result in this section is proved within the model itself. Any application to the full arithmetic operator requires an additional operator-identification and perturbation argument.

\subsection{Robin--Sturm--Liouville diagonalization}
Fix \(c>0,w>0\), and define on \(L^2(0,w)\)
\[
(\mathcal K_cf)(x)=\int_0^we^{-c|x-y|}f(y)\,\dd y .
\]
Its Fourier transform is
\[
\int_{\mathbb R}e^{-c|t|}e^{-i\xi t}\,\dd t
=\frac{2c}{c^2+\xi^2}.
\]
Thus \(e^{-c|x-y|}\) is a positive-definite kernel, and continuity of the kernel ensures that \(\mathcal K_c\) is compact and self-adjoint.

\begin{theorem}[Exact eigenvalues and eigenfunctions]\label{thm:SL}
The positive eigenvalues of \(\mathcal K_c\), arranged in decreasing order, can be written
\[
\boxed{\quad \mu_k=\frac{2c}{c^2+\omega_k^2},\qquad k\geqslant1,\quad}
\]
where the \(\omega_k>0\) are the successive positive roots of
\begin{equation}\label{eq:root}
G(\omega):=(c^2-\omega^2)\sin(\omega w)+2c\omega\cos(\omega w)=0,
\end{equation}
excluding the spurious root \(\omega=0\). The corresponding eigenfunctions are
\[
u_k(x)=A_k\left(\cos(\omega_kx)+\frac c{\omega_k}\sin(\omega_kx)\right),
\]
and satisfy the Robin boundary conditions
\[
u_k'(0)=c u_k(0),\qquad u_k'(w)=-c u_k(w).
\]
Moreover,
\begin{equation}\label{eq:root-asymptotic}
\omega_k=\frac{(k-1)\pi}{w}+O_{c,w}(1)
\qquad(k\to\infty).
\end{equation}
\end{theorem}
\begin{proof}
Suppose \(\mathcal K_cf=\mu f\) with \(\mu\neq0\), and put \(u=\mathcal K_cf=\mu f\). The distributional identity
\[
(-\partial_x^2+c^2)e^{-c|x-y|}=2c\delta(x-y)
\]
gives
\[
u''=-2cf+c^2u=\left(c^2-\frac{2c}{\mu}\right)u.
\]
We first exclude \(2c/\mu-c^2\leqslant0\). If \(2c/\mu-c^2=-\Omega^2<0\), then \(u''-\Omega^2u=0\). Substituting \(u=A\cosh(\Omega x)+B\sinh(\Omega x)\) into the two Robin conditions gives \(\Omega B=cA\) from the first, while the second reduces to
\[
(\Omega^2+c^2)\sinh(\Omega w)+2c\Omega\cosh(\Omega w)=0.
\]
The left side is strictly positive, so this is impossible. When \(\Omega=0\), the two boundary conditions likewise exclude every nonzero linear solution. Hence \(\omega^2:=2c/\mu-c^2>0\), so \(u''+\omega^2u=0\) and \(\mu=2c/(c^2+\omega^2)\).

On the other hand, differentiating the integral directly gives
\[
u'(x)=-c\int_0^xe^{-c(x-y)}f(y)\,\dd y
+c\int_x^we^{-c(y-x)}f(y)\,\dd y,
\]
and therefore \(u'(0)=cu(0)\) and \(u'(w)=-cu(w)\). Substitution of \(u=A\cos(\omega x)+B\sin(\omega x)\) into the first boundary condition gives \(B=cA/\omega\); substitution into the second, followed by multiplication by \(\omega\), gives precisely \eqref{eq:root}. Conversely, every positive root yields an eigenfunction. At \(\omega=0\), the linear solution and the two boundary conditions force \(u\equiv0\), so this root is spurious. Regular Sturm--Liouville theory supplies completeness, simplicity, and ordering.

Finally, for \(\omega>c\), the root equation can be written
\[
\tan(\omega w)=\frac{2c\omega}{\omega^2-c^2}>0.
\]
On every interval \((j\pi/w,(j+\tfrac12)\pi/w)\), the left side increases from zero to \(+\infty\), while the right side is positive and decreasing for all sufficiently large \(\omega\). There is consequently a unique intersection. On the adjacent left half-branches, \(\tan(\omega w)\leqslant0\), so no intersection is possible. This enumerates all large roots and proves \eqref{eq:root-asymptotic}.
\end{proof}

\begin{corollary}[Two-sided power law]\label{cor:power-law}
For \(k\geqslant2\),
\[
\omega_k\asymp_{c,w}k,\qquad
\mu_k\asymp_{c,w}k^{-2},\qquad
\mu_k^{-2}=\frac{(c^2+\omega_k^2)^2}{4c^2}.
\]
\end{corollary}

\subsection{The inverse-spectral moment constant}
For the squared spectrum \(\lambda_k=\mu_k^2\), define the finite inverse spectral moment by
\[
\kappa_n:=n\frac{\sum_{k=1}^n\lambda_k^{-2}}
{(\sum_{k=1}^n\lambda_k^{-1})^2}
=n\frac{\sum_{k=1}^n\mu_k^{-4}}
{(\sum_{k=1}^n\mu_k^{-2})^2}.
\]
It is also \(n\) times the inverse participation ratio of the normalized weights \(b_k=\lambda_k^{-1}/\sum_{\ell}\lambda_\ell^{-1}\), so \(1\leqslant\kappa_n\leqslant n\).

\begin{theorem}[Exact moment limit]\label{thm:moment}
For fixed \(c,w\),
\[
\boxed{\quad \kappa_n=\frac{25}{9}+O_{c,w}\!\left(\frac1n\right).\quad}
\]
\end{theorem}
\begin{proof}
Theorem \ref{thm:SL} gives
\[
\mu_k^{-2}=\frac{\omega_k^4}{4c^2}+\frac{c\omega_k^2}{2}+\frac{c^2}{4},
\qquad
\mu_k^{-4}=\frac{(c^2+\omega_k^2)^4}{16c^4}.
\]
Equation \eqref{eq:root-asymptotic} and power-sum formulas yield
\[
\sum_{k=1}^n\omega_k^4
=\frac{\pi^4}{5w^4}n^5+O(n^4),
\qquad
\sum_{k=1}^n\omega_k^8
=\frac{\pi^8}{9w^8}n^9+O(n^8).
\]
Lower powers affect only subsequent orders. Hence
\[
\sum_{k=1}^n\mu_k^{-2}
=\frac{\pi^4}{20c^2w^4}n^5+O(n^4),
\]
and
\[
\sum_{k=1}^n\mu_k^{-4}
=\frac{\pi^8}{144c^4w^8}n^9+O(n^8).
\]
Substitution into the definition of \(\kappa_n\) cancels \(c,w\) from the leading terms:
\[
\kappa_n
=n\frac{\frac{\pi^8}{144c^4w^8}n^9+O(n^8)}
{\left(\frac{\pi^4}{20c^2w^4}n^5+O(n^4)\right)^2}
=\frac{400}{144}+O(n^{-1})
=\frac{25}{9}+O(n^{-1}).
\]
\end{proof}

\subsection{Rank-two decomposition of translated kernels}
To use the translation formula uniformly for every \(m\geqslant3\) below, we take \(0<w<\log3\) in this subsection. The following algebraic identity turns an off-diagonal translate into a rank-two kernel. Let \(\ell>w\), and define
\[
K_{c,\ell}(x,y):=\frac12\left(e^{-c|x-y-\ell|}
+e^{-c|x-y+\ell|}\right),\qquad x,y\in[0,w].
\]
Since \(\ell>|x-y|\), the absolute values can be removed, giving
\begin{equation}\label{eq:rank-two}
K_{c,\ell}(x,y)
=e^{-c\ell}\cosh(c(x-y))
=\frac{e^{-c\ell}}2
\left(e^{cx}e^{-cy}+e^{-cx}e^{cy}\right).
\end{equation}
Thus \(K_{c,\ell}\) has rank at most two on \(L^2(0,w)\), and Cauchy--Schwarz gives
\begin{equation}\label{eq:translate-norm}
\|K_{c,\ell}\|\leqslant2e^{cw-c\ell}.
\end{equation}

Now let \(\alpha\geqslant0\), and let \(b_m\geqslant0\) be defined on odd squarefree integers \(m\) coprime to \(N\). Consider the formal kernel series
\[
K=K_c+\sum_{\substack{m\geqslant3\\(m,N)=1}}
b_m m^{-2\alpha}K_{c,\log m}.
\]
This is the kernel-side expansion associated with the formal symbol
\[
\frac{2c}{c^2+\xi^2}
\left(1+\sum_{m\geqslant3}b_mm^{-2\alpha}\cos(\xi\log m)\right).
\]
For such models we have the following uniform truncation result.

\begin{proposition}[Finite-rank truncation independent of matrix dimension]\label{prop:rank-truncation}
Let \(c>1\), \(0\leqslant\alpha\leqslant\alpha_0\), and
\[
b_m=\prod_{p\mid m}(p-2)^{-1}.
\]
Then the kernel series converges absolutely in operator norm, and
\[
\sum_{m\geqslant3}\|b_mm^{-2\alpha}K_{c,\log m}\|
\leqslant2e^{cw}\left[
\prod_{p>2}\left(1+\frac{p^{-c}}{p-2}\right)-1\right] .
\]
In particular, for every \(\varepsilon>0\), there is a \(Y\), depending only on \(c,w,\varepsilon,\alpha_0\), such that
\[
K=K_c+F_R+E_\varepsilon,
\qquad \rank F_R\leqslant R:=2\#\{3\leqslant m\leqslant Y\},
\qquad \|E_\varepsilon\|\leqslant\varepsilon .
\]
Here \(R\) is independent of the discretization dimension, and deleting primes dividing \(N\) only decreases the upper bound.
\end{proposition}
\begin{proof}
By \eqref{eq:rank-two}--\eqref{eq:translate-norm}, the \(m\)-th term has norm at most \(2e^{cw}b_mm^{-2\alpha-c}\). Expanding an Euler product over squarefree \(m\), and using \(\alpha\geqslant0\) and \(c>1\), gives
\[
\sum_{(m,N)=1}b_mm^{-2\alpha-c}
\leqslant\prod_{p>2}\left(1+\frac{p^{-c}}{p-2}\right)<\infty .
\]
Truncate at \(m\leqslant Y\). Every retained term has rank at most two, and absolute convergence makes the tail norm smaller than any prescribed \(\varepsilon\).
\end{proof}

The corresponding finite-dimensional self-adjoint perturbation tool is the standard rank-aware Weyl inequality. If \(B,F,E\) are Hermitian \(n\times n\) matrices, \(\rank F\leqslant R\), and \(\|E\|\leqslant\varepsilon\), then the eigenvalues in increasing order satisfy
\begin{equation}\label{eq:weyl-rank}
\nu_{j-R}(B)-\varepsilon
\leqslant\nu_j(B+F+E)
\leqslant\nu_{j+R}(B)+\varepsilon
\qquad(R<j\leqslant n-R),
\end{equation}
with out-of-range indices omitted in the usual way. This follows from the Courant--Fischer principle by restricting to a subspace on which the rank-\(R\) perturbation vanishes.

Equation \eqref{eq:weyl-rank} controls the locations of the bulk eigenvalues, but Proposition \ref{prop:outlier-example} shows that it cannot by itself bound inverse spectral moments. Similarly, the rank-two decomposition describes the operator kernel and does not imply that the eigenbasis rotation acts only on the same low-dimensional subspace. To apply the model moment theorem to Theorem \ref{thm:factor}, one must still prove near-zero spectral control for the full operator and delocalization in its actual eigenbasis. Lemmas \ref{lem:bulk-tail} and \ref{lem:relative-spectrum} formulate the required spectral input precisely.
\section{Conclusion}
This paper separates the arithmetic fourth-order quantities from the spectral quantities in a conditional Goldbach framework. Without any zero hypothesis, the second moment satisfies \(P(N)=c_\varphi\log N+O_\varphi(\log\log N)\), and the fourth moment satisfies an exact multiplicative convolution identity. Under \(\GRH(N)\), the smoothed explicit formula further gives \(\CHI(N)\ll_\varphi\log N\). The short-support model unconditionally produces the constant \(2\), while the exponential convolution model has exact eigenvalues and inverse spectral moment limit \(25/9\).

For the full framework, the exact closure condition is
\[
M\rho_N^{(2)}=A_N\CHI(N)\kappa_\lambda(N)<\Creq(N).
\]
The new results in Section \ref{sec:beyond} refine the two inputs not supplied by GRH. The rotation factor is a product \(A_N=A_{F,N}A_{U,N}\) of Fourier and Gram-eigenbasis stages, with two-sided stability under \(2\to4\) perturbations. Proposition \ref{prop:gram-energy} attacks the second stage directly: bulk Gram matrix elements are controlled by \(\mathcal E_{G_N,k}(F_NP_N)=y^*G_N^{2k}y/y^*y\), while small-eigenvalue mass is isolated separately. The inverse-spectrum factor is exactly
\(\|y\|_2^2/(\|y\|_1^2\|z\|_2^2)\) for the reweighted distribution \(y_j=z_j\lambda_j^{-1}\), and its tail must be controlled through both weighted collision and first inverse-spectral moments. Relative spectral approximation gives a quantitative stability estimate, while the supremum-norm criterion provides an alternative threshold based on the largest eigenbasis coefficient.

Section \ref{sec:operator-id} fixes the arithmetic objects themselves. The full residual kernel becomes an explicit weighted operator on \(L^2(w_H)\), the Riesz density is \(V(e^{-\tau}/N)/(\sqrt{2\pi}w_H(\tau))\), and \(Q_N\) has the explicit nonzero limit \(Q_\infty\). Actual eigenbasis delocalization is therefore equivalent to controlling the atoms of the scalar resolvent \eqref{eq:scalar-resolvent}. The frequency-window criterion reduces a sufficient estimate to eigenfunction mass on \(J_N\), while Proposition \ref{prop:window-kernel} relates that mass directly to the arithmetic Laplace kernel and the size of the corresponding eigenvalue. Theorem \ref{thm:sup-window} gives the pointwise analogue \(\|\varepsilon_\mu\|_{L^\infty(J_N)}\leqslant\mathfrak S_N/|\mu|\) and bounds the arithmetic coefficient integral by \(C_V\mathfrak S_N/|\mu|\). Thus the supremum/\(L^2\) problem is reduced to pointwise row cancellation of the full residual kernel on \(J_N\).

The range reduction \eqref{eq:range-reduction} removes the zero mode without changing \(r(N)\) or the Hilbert--Schmidt norm. Theorem \ref{thm:basis-optimization} then computes the exact infimum of the collision quantity over all orthonormal eigenbases: a finite eigenspace of dimension \(d_{N,\mu}\) contributes \(W_N(\mu)^2/d_{N,\mu}\), and an infinite-dimensional zero eigenspace can be made arbitrarily harmless by basis spreading. The cyclic reduction resolves the structural issue of hidden components: every eigenspace becomes at most simple, and the scalar moments \(m_{N,k}=\langle T_N^kv_N,v_N\rangle\) retain the full arithmetic spectral measure, reconstruct every atom by \eqref{eq:moment-atom}, and reduce the zero-mode test for the original vector to \eqref{eq:moment-zero}. Formula \eqref{eq:polynomial-atom} turns an individual atom into a polynomial optimization problem, while \eqref{eq:resolvent-collision} expresses the full collision quantity through a boundary integral of the scalar resolvent. Theorem \ref{thm:energy-weight} gives the fixed-moment bound \(W_N(\mu)\leqslant m_{N,2k}|\mu|^{-2k}\). The first case is controlled by the exact residual energy integral \eqref{eq:m2-residual}, whose expansion \eqref{eq:m2-cross} isolates \(J_{PD}\), \(J_{PK}\), and \(J_{DK}\) rather than discarding them through a triangle inequality. Proposition \ref{prop:one-step-hardy} evaluates the three one-step vectors directly in the Hardy space and gives \(J_{PP}=\mathsf p_N^*G_N\mathsf p_N/M\). Theorem \ref{thm:arithmetic-diagonal-cancellation} gives the stronger arithmetic square completion \eqref{eq:PD-square}: the character-minus-diagonal row is exactly the off-diagonal prime-pair series \(\mathcal O_N\), and the complete second energy is exactly \eqref{eq:m2-off-diagonal}. Its prime-pair discrepancy form \eqref{eq:pair-discrepancy-row} uses the actual measures \(\Delta_{k,N}^{\pm}\), without assuming their smallness. Thus the positive diagonal energy is cancelled by an algebraic identity rather than by an unproved zero correlation. Theorem \ref{thm:adjacent-complement} retains the signs between adjacent blocks: pairing the \(j\)-th difference family with the \((j+1)\)-st sum family leaves only the Goldbach Dirichlet polynomial and a complementary long-variable row with the antisymmetric short-variable kernel \eqref{eq:short-complement-kernel}. Its averaged form \eqref{eq:antisymmetric-long-row} separates complementary-prime fluctuations from a smooth finite difference of Dirichlet weights. Every long variable is strictly larger than \(N\), so the continued row is orthogonal to \(v_N\), and the second energy has the additional exact form \eqref{eq:long-row-energy}. This identifies a concrete signed mechanism in \(v_N^\perp\), distinct from the earlier fixed-block decomposition, but supplies no uniform bound for the complementary-prime fluctuation and therefore no improvement of \(m_{N,2}=O_\varphi(L^3)\). Proposition \ref{prop:long-diagonal} closes the first diagonal calculation on this route without any arithmetic-progression asymptotic: every finite same-long-variable Gram diagonal is \(O_\varphi(L^4/N)\). The proof uses only uniqueness of \(n=jN+r\), the explicit monomial kernel, and Chebyshev's estimate. Hence the hoped-for \(O(1)\) tail cannot be obtained as a positive same-prime diagonal main term. Its remaining analytic content is the signed distinct-long-variable Gram form \eqref{eq:long-finite-gram}, together with a separate proof that finite truncations converge on the Hardy boundary; neither is inferred from the diagonal estimate. Corollary \ref{cor:cross-residue-cancellation} sharpens the sign obstruction: the same-residue, distinct-long-variable energy \eqref{eq:same-residue-energy} is nonnegative, so if it diverges while total energy remains bounded, the cross-residue part must equal its negative up to \(O(1)\), with normalized ratio tending to \(-1\). Individual arithmetic-progression estimates therefore cannot finish the argument internally. Proposition \ref{prop:residue-cutoff} quantifies the cutoff problem by \eqref{eq:residue-cutoff-bound}, using \(\sum_ru_r^2=2P(N)\), and shows that the arithmetic-free double scale sum diverges by \eqref{eq:residue-critical-divergence}. Proposition \ref{prop:prime-supported-residue} then inserts the square-root sparsity of higher prime powers into the complete positive Hardy Gram form, including all mixed terms, and proves the uniform prime-supported reduction \eqref{eq:prime-residue-reduction} with error \(O_\varphi(L^3N^{-1/2})\). Consequently, any growing same-residue contribution must come from actual prime pairs in a fixed residue class, and bounded total energy again forces the normalized cross-residue correlation in \eqref{eq:prime-forced-correlation} to tend to \(-1\). Corollary \ref{cor:prime-short-normalization} gives the complementary short-kernel approximation \eqref{eq:prime-short-approximation} and the prime-supported second moment \(2c_\varphi L+O_\varphi(\log\log N)\). Hence taking \(J\to\infty\) requires genuine prime-pair distribution or signed cross-residue cancellation; neither prime-power perturbations nor oddness of \(u\) resolves the sign problem. For the completed vectors, however, Lemma \ref{lem:full-character-residue} gives full-character orthogonalization, and Theorem \ref{thm:completed-same-residue} proves \(\mathsf S_N^{\mathrm{res}}=O_\varphi(L^4/N)\). Thus \(\mathsf C_N^{\mathrm{res}}=\|\mathsf u_N\|^2+O_\varphi(L^4/N)\) and \(\mathsf C_N^{\mathrm{res}}\geqslant-O_\varphi(L^4/N)\), so non-negligible negative completed cross-residue compensation does not occur. If the completed long-row norm grows, its normalized completed cross-residue contribution tends to \(1\), not \(-1\). This does not control sharp partial Dirichlet sums, whose norms need not be bounded by completed norms. Theorem \ref{thm:prime-hardy-truncation} separately proves absolute boundary convergence of the higher-prime-power row and \(\|\mathsf u_{N,\eta}\|^2=O_\varphi(L^6/N)\). Consequently, original and prime-supported truncations are strongly convergent for exactly the same exhaustions, up to the explicit limit \(\mathsf u_{N,\eta}\). Corollary \ref{cor:prime-fixed-log-scales} gives \eqref{eq:prime-second-energy} and the fixed-scale equivalence \eqref{eq:prime-fixed-log-equivalence}: for every \(A>0\), an \(O_\varphi(L^A)\) second-energy bound is exactly an \(O_\varphi(L^A)\) prime-supported nonscalar-energy bound. No such improvement, sharp-truncation convergence, or \(O(1)\) tail is asserted. Theorem \ref{thm:zero-one-step} separately replaces the character row by its explicit zero sum with one-step error \(O(N^{-1/2}(\log N)^3)\) and energy error \(O(N^{-1/2}(\log N)^5)\). Corollary \ref{cor:zero-pairings} then writes \(J_{PD}\) and \(J_{PK}\) as explicit zero--diagonal and zero--model pairings retaining every phase \(N^{-i\gamma_\chi}\). Theorem \ref{thm:two-zero-kernel} evaluates the diagonal pairing by residues: the paired Hadamard terms give the quadratic-decay kernel \eqref{eq:two-zero-kernel}, while the zero-free remainder stays as a separate boundary integral. Formula \eqref{eq:JPD-two-zero} is therefore an exact two-zero form, with an immediate split into equal-ordinate and distinct-ordinate contributions. Lemma \ref{lem:HD-PNT} and Theorem \ref{thm:smooth-double-zero} then reduce this form to the explicit smooth zero-spacing expression \eqref{eq:smooth-zero-spacing}, truncated at heights \(L\) and \(L^4\), with error \(O_\varphi(L^{-1})\). Its equal-ordinate terms are nonoscillatory, while its distinct-ordinate terms carry \(\exp(iL(\lambda_\chi-\gamma_\chi))\). Proposition \ref{prop:smooth-zero-factorization} factors this smooth main term exactly as \(\mathcal A_{\chi,N}(L)\mathcal B_{x,\chi,N}(L^4)\) and replaces \(\mathcal A_{\chi,N}(L)\) by \(-\overline{P_\chi}\) with a controllable error. Hence the apparent double-zero obstacle is algebraically a character average of one-zero products, not an unavoidable zero-pair correlation problem. The complete secondary inner zero sum is evaluated by \eqref{eq:secondary-zero-evaluation}, so the full secondary contribution \eqref{eq:secondary-single-zero} contains only one zero sum. For the Beta model, Theorem \ref{thm:beta-tail} gives the entire real-kernel representation \eqref{eq:bk-real}, the asymptotic \(b_k(s)\sim-(1+2s)c_{\varphi,1}k^{-3/2}\), and absolute convergence of the full row on both Hardy boundaries. The higher-row tail is generally nonzero, unlike the scalar residual, but \eqref{eq:k-coefficient-series} now inserts it term by term into \(\mathfrak k_\chi\) without any continuation ambiguity. Corollary \ref{cor:model-energy} further proves \(\mathcal H_{K,N}(x+it)\ll\mathfrak S(N)(1+|t|)^{1/2-x}\) on the Hardy boundaries and hence \(J_{KK}\ll(\log N)(\log\log N)^2\). Proposition \ref{prop:diagonal-model-energy} reduces \(J_{DD}\) to the explicit deterministic energy \(\mathcal D_N\) with error \(O(L^{-2})\), proves \(J_{DK}=O(\mathfrak S(N)L)\), and therefore reduces the second energy to \eqref{eq:m2-without-DK}: apart from \(O(\mathfrak S(N)^2L)\), only \(J_{PD}\) and \(J_{PK}\) retain oscillatory cross-term input. Proposition \ref{prop:inverse-resolvent} similarly writes the first two inverse spectral moments as positive resolvent integrals and detects zero-mode divergence. Finally, Theorem \ref{thm:low-mass-split} splits the spectrum at a free scale \(\eta\): high modes are controlled by \(\mathfrak B_N/\eta^2\), and all low modes, including zero, are controlled collectively by the Poisson-resolvent quantity \(\mathfrak L_N(\eta)\).

Theorem \ref{thm:atomless-scaling} gives a general scaling-limit criterion: at a positive scale \(R_N\), the largest spectral atom is bounded by \(\omega_\nu(4\varepsilon_N)+2\varepsilon_N\), where \(\varepsilon_N\) majorizes the L\'evy discrepancy from an atomless limit \(\nu\). Proposition \ref{prop:HS-scale-degeneracy}, however, rules out the natural normalization \(R_{\HS}(N)=C_{\HS}(\log N)^2\): the estimate \(m_{N,2}=O_\varphi((\log N)^3)\) makes the scaled second moment \(O_\varphi((\log N)^{-1})\), forcing every weak subsequential limit to be \(\delta_0\). A nondegenerate compactly supported scaling must instead satisfy \eqref{eq:nondegenerate-scale}. Proposition \ref{prop:sup-to-average} also reduces the pointwise row quantity \(\mathfrak S_N\) to integrated row energy and differentiated-row energy, but supplies no uniform bound for the latter. Proposition \ref{prop:rank-one-sharp} supplies the complementary sharpness statement: a rank-one operator with the same Riesz vector can have arbitrarily small norm, collision quantity \(1\), window mass \(1\), and \(\mathfrak B_N=c^2=\|S_{N,c}\|_{\HS}^2\). Hence residual-specific arithmetic estimates are necessary, not merely technically convenient.

These results supply exact scalar interfaces and quantitative sufficient conditions, but do not by themselves prove the required smallness uniformly in \(N\). After range reduction and basis optimization, the essential unclosed quantities are the nonzero-mode terms \(W_N(\mu)^2/d_{N,\mu}\), or a suitable upper envelope for them. The uniform estimate \(\mathfrak B_N=O((\log N)^4)\) is now available, but the scale obstruction shows that it cannot by itself yield \(\rho_{\mathrm{req}}(N)\asymp(\log N)^{-4}\) through the low-mass splitting argument. The rank-one saturation example proves that this obstruction persists even for the localized window inequalities and for arbitrarily small operator norms. A successful closure therefore requires residual-specific arithmetic input: a nondegenerate quantitative atomless scaling limit with sufficient rate, direct fourth-order control of the optimized eigenbasis coefficients, or an improved localized-kernel estimate using properties that distinguish \(P_N-D_N-K_N\) from a general Hermitian kernel. The most immediate bulk targets are now the second residual energy \(\mathcal E_N=m_{N,2}/Q_N\), the pointwise row quantity \(\mathfrak S_N\), and the Gram energy \(y^*G_N^2y/y^*y\), together with their respective low-mode masses; higher even moments provide the corresponding higher-order alternatives. For the second energy, the primary remaining calculation is now a uniform Hardy-space bound for the prime-pair discrepancy row in \eqref{eq:m2-off-diagonal}. Equivalently, one must bound the squared norm of \eqref{eq:pair-discrepancy-row} after analytic continuation to the two Hardy boundaries. This is a precise residual-specific arithmetic target, but the required uniform estimate is not proved here; in particular, no asymptotic for the signed measures \(\Delta_{k,N}^{\pm}\) has been assumed. Proposition \ref{prop:k1-block-energy} proves the uniform fixed-block envelopes \eqref{eq:fixed-arithmetic-block}--\eqref{eq:fixed-residual-block}: the arithmetic and residual energies have a \(k^{-1}\mathcal W_N(k)^2\) factor, while the model energy has \(k^{-2}\mathcal W_N(k)^2\). In particular, the \(k=1\) block has energy \(O_\varphi(\mathfrak S(N)^2)\), and an \(O(1)\) bound for the holomorphically continued higher-multiplicity tail \(\mathcal R_{\geqslant2,N}\) would imply \(m_{N,2}=O_\varphi(\mathfrak S(N)^2)\). Proposition \ref{prop:k1-forced-cancellation} sharpens the obstruction to an \(O(1)\) conclusion: the model part has energy \(\mathfrak S(N)^2(C_1(\varphi)+o(1))\) with \(C_1(\varphi)>0\), so whenever \(\mathfrak S(N)\to\infty\), an \(o(\mathfrak S(N)^2)\) residual block is equivalent to the two explicit limits in Proposition \ref{prop:k1-forced-cancellation} and forces normalized arithmetic--model correlation tending to \(1\). Theorem \ref{thm:scalar-block-projection} clarifies which mechanism is available. The scalar projections are \(\langle\mathsf r_{1,N},v_N\rangle=m_{N,1}\) and \(\langle\mathsf q_N,v_N\rangle=0\), yielding \(m_{N,2}=m_{N,1}^2/Q_N+\|(I-P_{v_N})\mathsf r_{1,N}+\mathsf q_N\|^2\). Cross-block cancellation therefore acts only in \(v_N^\perp\) and cannot cancel the scalar term. Corollary \ref{cor:scalar-polynomial-reduction} proves unconditionally that \(m_{N,1}=O_\varphi(\mathfrak S(N))=O_\varphi(\log\log N)\), and hence that \(m_{N,2}\) and the nonscalar energy \(Y_N\) have the same \(O((\log N)^A)\) bounds for every fixed \(A>0\). Thus polynomial-logarithmic improvements require no sharper scalar Goldbach asymptotic, although the \(o(\mathfrak S(N)^2)\) threshold still does. If \(m_{N,2}=o(\mathfrak S(N)^2)\), then necessarily \(G(N)=c_\varphi\mathfrak S(N)+o(\mathfrak S(N))\). Hence internal \(k=1\) model cancellation is at least as strong a preliminary conclusion as this scalar Goldbach asymptotic, not a way to avoid it. If the \(k=1\) block remains of size \(\mathfrak S(N)\), however, small total energy forces the tail to have the same size and the normalized real cross-block correlation to tend to \(-1\). This is the precise remaining nonscalar route. Theorem \ref{thm:cross-block-kernel} supplies the missing pairwise calculation: the Hardy pairing of two Dirichlet monomials is the explicit positive kernel \eqref{eq:monomial-hardy-kernel}, and every residual-block cross inner product is the finite signed discrepancy integral \eqref{eq:residual-cross-kernel}. Its uniform bound \eqref{eq:cross-block-scale-bound} contains the scale-ratio saving \(r_{k,\ell}^{1+\alpha_N}\), and the cross terms for each fixed \(k\) are absolutely summable in \(\ell\) by \eqref{eq:fixed-k-cross-sum}. The full double majorant still diverges, however, and no boundary convergence of the infinite block sum has been inferred. Thus a final tail estimate requires signed arithmetic cancellation in the accumulated high-high block Gram form, not another individual-block bound. Independently of these unresolved estimates, Proposition \ref{prop:coarse-second-energy} uses positivity to prove \(J_{PP}\leqslant P(N)\|T_{P,N}\|\) and \(m_{N,2}=O_\varphi((\log N)^3)\), improving the generic \(O((\log N)^4)\) operator-norm envelope. Proposition \ref{prop:P-spectral-mean} locates the remaining loss exactly: \(J_{PP}/P(N)\) is the arithmetic spectral mean in the actual Gram eigenbasis, and an \(O_\varphi(L^B)\) estimate for this mean gives \(m_{N,2}=O_\varphi(L^{B+1})\) for \(1\leqslant B\leqslant2\). Lemma \ref{lem:flat-character-orthogonality} proves the exact flat-direction orthogonality and sharpens the Rayleigh estimate to the flat-projected Gram compression \eqref{eq:flat-projected-JPP}. Proposition \ref{prop:flat-trace-slack} evaluates the compressed trace as the averaged character-row trace minus the squared Hardy norm of the difference between the complete \(+1\) and \(-1\) residue rows. This gives the explicit trace-slack bound \eqref{eq:flat-trace-JPP}: a fixed-power improvement follows if the residue-row difference exhausts the averaged trace up to \(O_\varphi(L^B)\) with \(B<2\), but no such asymptotic exhaustion is currently proved. Proposition \ref{prop:support-localized-Gram} now makes the same slack exactly equal to the squared completed-residue differences on \(H\setminus\{\pm1\}\). Theorem \ref{thm:prime-support-compression} goes further by projecting away every direction outside the exact support of \(u_r\): the resulting Gram compression has rank \(O(N/L)\), incorporates flat orthogonality, and satisfies the supported-trace bound \eqref{eq:prime-support-trace}. This is a proved logarithmic rank reduction, not a proved logarithmic energy reduction; the remaining target is the localized completed-residue second moment. Theorem \ref{thm:prime-trace-diagonal-split} makes that target diagonal--off-diagonal exact: the same-character part is \(O(L\log\log N)\), while every larger contribution must come from positive off-diagonal correlation. Its arithmetic dual \eqref{eq:prime-trace-even-dual} involves prime-support sums of nontrivial even characters paired with Hardy--Gram entries. Closing \eqref{eq:prime-off-diagonal-target} would imply \(m_{N,2}=O_\varphi(L^2\log\log N)\), but no such bilinear cancellation has been proved. Proposition \ref{prop:prime-character-Goldbach-overlap} gives its coefficients the exact prime-sum/Goldbach-overlap form \eqref{eq:prime-character-overlap}; the overlap has the unconditional cardinality bound \eqref{eq:Goldbach-overlap-count}, but its paired Gram contribution is not discarded. Corollary \ref{cor:GRH-supported-character-coefficient} then proves the uniform coefficient-wise bound \eqref{eq:GRH-supported-character-coefficient} under \(\GRH(N)\), using the prime number theorem in arithmetic progressions for every nonprincipal primitive conductor dividing \(N\). This arithmetic cancellation does not yet control \(R_{N,\Lambda}\): a joint signed estimate in \(\psi\) and \(\chi\) is still required, and no improvement of \(m_{N,2}=O_\varphi(L^3)\) is inferred. Proposition \ref{prop:even-mean-square-improvement} makes the required joint input precise through the exact identity \(\sum_{\psi(-1)=1}|\mathcal K_{N,\Lambda}(\psi)|^2=\varphi(N)|\mathcal S_{N,\Lambda}|\). If the nonprincipal even-character Gram-diagonal sums have total mean square at most \(\varphi(N)^2L^{2A}\), then \(m_{N,2}=O_\varphi(L^{A+1/2}(\log\log N)^{1/2}+L^2\log\log N)\). Thus \(A=2\) would already lower the formal exponent to \(5/2\), up to a square-root double-logarithm, but the necessary square-root mean-square gain is not currently proved. Proposition \ref{prop:completed-row-fourth-duality} gives the exact completed-row identity \(\mathcal B_{N,*}^2=(M A_N^{\mathrm{odd}})^2(\mathcal D_N-1)\). Consequently, the uniform \(A_N^{\mathrm{odd}}=O(L^2)\) input and bounded completed-row delocalization \(\mathcal D_N=O_\varphi(1)\) imply the conditional \(A=2\) result, whereas reaching \(A=3/2\) by this route requires the quantitatively stronger \(\mathcal D_N=1+O_\varphi(L^{-1})\). The two rotation stages must also be distinguished: \(\CHI(N)=O(1)\) and \(A_U=O(1)\) without control of \(A_F\) do not formally imply completed-row delocalization. Theorem \ref{thm:equal-coordinate-sieve-closure} sharpens that remaining problem. The equal-coordinate joint contribution is proved unconditionally to be \(O(L\log\log N)\), and GRH justifies the symmetric Hardy truncation used to isolate it. Both the supported trace and \(R_{N,\Lambda}\) are therefore reduced to the signed unequal-coordinate limit \(X_{N,\Lambda}^{\neq}\), up to the same error. Closing \(X_{N,\Lambda}^{\neq}=O(L\log\log N)\) would imply \(m_{N,2}=O(L^2\log\log N)\), but this unequal-coordinate estimate remains unproved. Proposition \ref{prop:unequal-sign-and-large-sieve} gives a one-sided sign closure and a critical localized large-sieve criterion; it also proves that the required \(N/L\) gain cannot hold for arbitrary odd-character coefficients on the same sparse support, so the completed Dirichlet vectors themselves must be used. Theorem \ref{thm:high-Gram-residue-fourth} then replaces the auxiliary character eigenbasis by the explicit residue-pairing kernel \(H_{N,\Lambda}\), with \(J_{PP}=u^*H_{N,\Lambda}u/2\). Its second spectral moment is exactly \(\mathcal D_{N,\Lambda}^{\mathrm{pair}}+\mathcal R_{N,\Lambda}^{\neq}\), where \(\mathcal R_{N,\Lambda}^{\neq}\) is the symmetric-truncation limit after deleting the exact same-pair sector. Two-by-two positivity of the monomial pairing kernel proves \(0\leqslant\mathcal D_{N,\Lambda}^{\mathrm{pair}}\leqslant(E_{N,\Lambda}^{=})^2\), including all positive same-pair terms with distinct coordinates. Thus high-eigenvalue counts and high Gram peaks are controlled by the unequal-pair quadruple correlation, while the entire same-pair sector is already \(O(L^2(\log\log N)^2)\); no improved uniform bound for the unequal-pair remainder is currently proved. Proposition \ref{prop:P-Rayleigh-saturation}, however, proves that even normalized coordinate fourth-order coherence \(1\), together with the same flat orthogonality, is compatible with complete concentration on the highest compressed Gram eigenvalue. Thus neither the present \(\CHI(N)=O_\varphi(L)\) bound, a hypothetical \(O(1)\) improvement, nor flat projection alone can lower the second-energy exponent. A flat-spike argument must prove that this direction exhausts the high arithmetic spectrum and separately bound the compressed bulk by \(O_\varphi(L^B)\) with \(B<2\). More generally, the required new input is spectral in the actual Gram basis, or else must come from signed cancellation after square completion. No uniform improvement of \(m_{N,2}=O_\varphi(L^3)\) is claimed. Proposition \ref{prop:diagonal-model-energy} and the subsequent zero calculations remain useful alternative parametrizations: the boundary form \eqref{eq:diagonal-boundary-pairing} is evaluated as the smooth-plus-two-zero identity \eqref{eq:smooth-two-zero}, reduced to \eqref{eq:smooth-zero-spacing}, and factored into one-zero products by Proposition \ref{prop:smooth-zero-factorization}. Proposition \ref{prop:B-arithmetic-dual} further expands the second one-zero factor into an explicit prime sum, a pole term, and a left-contour term. After averaging against \(\overline{P_\chi}\), the prime sum becomes the signed additive congruence form \eqref{eq:prime-congruence-form}, supported on \(n\equiv\pm m\pmod N\), with truncation error \(O_{\varphi,r}(P(N)^{1/2}L^2U^{1-r})\). Corollary \ref{cor:smooth-main-arithmetic} combines these terms into \(J_{PD}^{\mathrm{zz,main,M}}(L,L^4)=2\pi\sum_xN^{-2x}(\mathfrak C_{x,N}-\mathfrak D_{x,N})+O_\varphi(L^{-2})\). Proposition \ref{prop:JPDzz-improved} proves the uniform envelope \(J_{PD}^{\mathrm{zz}}=O_\varphi(L^{5/2})\), improving the earlier \(O(L^3)\) double-zero majorant by averaging the outer one-zero factor over characters. Proposition \ref{prop:cross-energy-character-average} extends the coarse control to the complete pairings: \(J_{PD}=O_\varphi(L^{5/2})\) and \(J_{PK}=O_\varphi(\mathfrak S(N)L^2)\). Sharper bounds for the congruence form \(\mathfrak C_{x,N}\) and pole average \(\mathfrak D_{x,N}\), together with cancellation inside the Hardy coefficients, remain unproved. Theorem \ref{thm:arithmetic-diagonal-cancellation} shows that these zero estimates are not logically necessary for the algebraic cancellation of \(J_{PP}+J_{DD}-2\Repart J_{PD}\). The analytic convergence of the Beta tail itself is closed by Theorem \ref{thm:beta-tail}. Effective control of \(\kappa_\lambda(N)\) is also needed if the finite Gram interface is used. The exponential model and finite-rank truncation furnish precise model calculations, but their spectral conclusions cannot be transferred to the full Goldbach operator without additional estimates for the explicit kernel \(A_N\). Accordingly, the results presented here strengthen the conditional reduction without claiming an unconditional proof, or a proof from GRH alone, of the binary Goldbach conjecture.

\end{document}